\documentclass[11pt]{amsart}
\usepackage[margin=1.15in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{url}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Rigidity of compact Fuchsian manifolds with convex boundary for general dual metrics},pdfauthor={Tejasvi Singh Tomar}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\newtheorem*{theoremone}{Theorem 1}
\newtheorem*{theoremtwo}{Theorem 2}
\makeatletter
\newcommand{\headlabel}[2]{\phantomsection\def\@currentlabel{#1}\label{#2}}
\makeatother
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Hy}{\mathbb{H}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\D}{\mathbb{D}}
\newcommand{\dS}{\mathrm{dS}}

\newcommand{\sysess}{\mathrm{sys}_{\mathrm{ess}}}
\newcommand{\sysc}{\mathrm{sys}_c}
\newcommand{\Haus}{\mathcal{H}^2}
\newcommand{\eps}{\varepsilon}
\newcommand{\CH}{\mathrm{CH}}
\newcommand{\ch}{\mathrm{ch}}
\newcommand{\Isom}{\mathrm{Isom}}
\newcommand{\CAT}{\mathrm{CAT}}
\newcommand{\CBB}{\mathrm{CBB}}
\newcommand{\III}{\mathrm{III}}

\DeclareMathOperator{\Area}{Area}
\DeclareMathOperator{\sArea}{sArea}
\DeclareMathOperator{\Vol}{Vol}
\DeclareMathOperator{\Perim}{Perim}
\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\conv}{conv}
\DeclareMathOperator{\ext}{ext}
\DeclareMathOperator{\Exp}{exp}
\DeclareMathOperator{\cone}{cone}
\DeclareMathOperator{\Hess}{Hess}
\DeclareMathOperator{\Vor}{Vor}
\DeclareMathOperator{\Span}{span}
\DeclareMathOperator{\Int}{int}
\DeclareMathOperator{\arccosh}{arccosh}
\DeclareMathOperator{\arcsinh}{arcsinh}
\DeclareMathOperator{\argmin}{arg\,min}

\title[Dual-metric rigidity of compact Fuchsian manifolds]{Rigidity of compact Fuchsian manifolds with convex boundary for general dual metrics}
\author{Tejasvi Singh Tomar}
\date{}

\numberwithin{equation}{section}
\begin{document}

\begin{abstract}
Let $S_g$ be a closed oriented surface of genus $g\ge 2$, and let $d$ be a $\CAT(1)$ length metric on $S_g$ whose contractible closed local geodesics all have length greater than $2\pi$. In Theorem~1, we prove that a compact Fuchsian hyperbolic $3$-manifold with convex boundary is uniquely determined up to isometry by its dual metric $(S_g,d)$. Along the way, we establish global negative definiteness of the Hessian of the hyperbolic Schl\"afli functional on generalized Fuchsian dual cone-manifolds (Theorem~2), giving a direct variational proof of Fillastre's realization and uniqueness theorem for convex Fuchsian polyhedra and answering a question of Fillastre--Izmestiev and Prosanov. Passing from polyhedral stability to general $\CAT(1)$ metrics via the Volkov--Prosanov method requires overcoming two obstructions absent in the induced-metric setting: negative signed Klein face areas and the failure of inward sweeps of triangles.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

\subsection{Background and main theorems}\label{sec:intro-results}
Let $S_g$ be a closed oriented surface of genus $g\ge 2$. A \emph{compact Fuchsian hyperbolic $3$-manifold with convex boundary} is a quotient $M=(K\cap\overline{H^+_{P_0}})/\Gamma$, equivalently specified by the pair $(K,\Gamma)$ up to isometry. Here $\Gamma\subset\Isom^+(\Hy^3)$ is a cocompact Fuchsian group preserving a totally geodesic plane $P_0\subset\Hy^3$ and each of its open half-spaces, and $K\subset\Hy^3$ is a $\Gamma$-invariant closed convex set containing $P_0$ and the closed lower half-space $H^-_{P_0}$ with $N_\eps(P_0)\cap H^+_{P_0}\subset K\cap H^+_{P_0}\subset N_H(P_0)\cap H^+_{P_0}$ for some $0<\eps\le H<\infty$. Thus $M$ is a compact hyperbolic $3$-manifold with two boundary components: a totally geodesic lower boundary $\partial^\downarrow M=P_0/\Gamma$ and a convex upper boundary $\partial^\uparrow M=\partial^+K/\Gamma$, where $\partial^+K:=\partial K\cap H^+_{P_0}$. A \emph{marking} of $M$ is an isomorphism $\pi_1(S_g)\xrightarrow{\sim}\Gamma$ up to inner automorphism; equivalently, it specifies an isotopy class of orientation-preserving homeomorphisms $S_g\to\Sigma^+(K)/\Gamma$ (see Section~\ref{sec:prelim-gb}).

Associated to $\partial^+K$ is its \emph{dual surface} $\Sigma^+(K)\subset\dS^3$, consisting of all outward-oriented supporting planes of $K$ touching $\partial^+K$, endowed with the intrinsic path metric $d_{\Sigma^+(K)}$ induced from de Sitter space $\dS^3$. The quotient $(S_g,d):=(\Sigma^+(K),d_{\Sigma^+(K)})/\Gamma$ is the \emph{dual metric} of $\partial^\uparrow M$; when $\partial^\uparrow M$ is smooth and strictly convex, the Gauss map identifies $d$ with the length metric induced by its third fundamental form $\III$. For any compact Fuchsian convex set, $(S_g,d)$ is a length metric of curvature at most~$1$ in the sense of Alexandrov ($\CAT(1)$) whose contractible closed local geodesics all have length greater than $2\pi$ (written $\sysc(d)>2\pi$). Conversely, every such metric is realized as the dual metric of a compact Fuchsian hyperbolic $3$-manifold with convex boundary. The smooth case is due to Labourie and Schlenker~\cite{LS00}, the strictly polyhedral case is due to Schlenker~\cite{Sch01,Sch02} and Fillastre~\cite{Fil11}, with a generalization to arbitrary admissible compact hyperbolic $3$-manifolds by Prosanov~\cite{Pro25}, and the general $\CAT(1)$ existence theorem is proved in~\cite[Theorem~9.1]{PaperH} (see also~\cite{PaperQ}).

For the \emph{induced} metric (curvature at least $-1$, $\CBB(-1)$), uniqueness of compact Fuchsian hyperbolic $3$-manifolds with general non-smooth convex boundary was established by Prosanov~\cite{Pro23} using a two-scale Volkov-type polyhedral stability method~\cite{Vol68}. For \emph{general dual metrics}, uniqueness remained open (see~\cite[\S1.2]{Pro25}). Our first main result settles this problem.

\begin{theoremone}\headlabel{1}{thm:main}
Let $S_g$ be a closed oriented surface of genus $g\ge 2$, and let $d$ be a length metric on $S_g$ of curvature at most~$1$ in the sense of Alexandrov ($\CAT(1)$) whose contractible closed local geodesics all have length greater than $2\pi$. Let $M_1=(K_1\cap\overline{H^+_{P_0}})/\Gamma_1$ and $M_2=(K_2\cap\overline{H^+_{P_0}})/\Gamma_2$ be two marked compact Fuchsian hyperbolic $3$-manifolds with convex boundary whose dual metrics are isometric to $(S_g,d)$ via orientation-preserving isometries in the marking class, that is, inducing the given markings $\pi_1(S_g)\xrightarrow{\sim}\Gamma_i$. Then there is an orientation-preserving isometry $M_1\to M_2$ respecting the markings; equivalently, there is an orientation-preserving isometry of $\Hy^3$ preserving $P_0$ and $H^+_{P_0}$, conjugating $\Gamma_1$ to $\Gamma_2$ compatibly with the markings, and mapping $K_1$ onto $K_2$.
\end{theoremone}

Any unmarked isometry $f\colon (\Sigma^+(K_1)/\Gamma_1,d_{K_1})\to (\Sigma^+(K_2)/\Gamma_2,d_{K_2})$ between the dual metrics of two compact Fuchsian manifolds pulls back the marking of $M_2$ to a marking of $M_1$, after composing with an orientation-reversing isometry of $\Hy^3$ if $f$ reverses orientation. Thus the marked and unmarked uniqueness statements are equivalent: every isometry between the dual metrics of $\partial^\uparrow M_1$ and $\partial^\uparrow M_2$ extends to an isometry $M_1\to M_2$.

A central ingredient in our proof is a global concavity analysis of the hyperbolic Schl\"afli functional
\[
F(d,h):=\sum_{i\in V} h_i\kappa_i - 2\Vol\bigl(P(d,V,h)\bigr)
\]
on the admissible space $\mathcal{H}(d)$ of generalized Fuchsian dual cone-manifolds over a concave large spherical cone-metric $d$ on $S_g$ (Section~\ref{sec:var}). In support-height coordinates $u_i:=\cosh h_i\in(1,\infty)$, $\mathcal{H}(d)$ maps diffeomorphically onto a full-dimensional convex polyhedron $\mathcal{U}(d)\subset(1,\infty)^V$ with no hyperideal degeneracy boundary, $F(d,\cdot)\in C^2(\mathcal{H}(d))$ across weighted-Delaunay edge flips, and the Hessian $M=\partial\kappa/\partial h$ is globally negative definite on $\Int\mathcal{H}(d)$. As an immediate consequence of Section~\ref{sec:var}, we obtain a direct variational proof of Fillastre's $K=+1$ polyhedral realization and uniqueness theorem~\cite[Theorem~B]{Fil11}, originally proved by the continuity method in~\cite{Sch01,Sch02,Fil11}. This answers the higher-genus variational question raised by Fillastre and Izmestiev~\cite[\S7.2]{FI11}, who treated the genus-$1$ hyperbolic cusp case, and reiterated in~\cite[\S1.2]{Pro25}. For the flat/Minkowski ($K=0$) counterpart of Fillastre's theorem, a Volkov-style variational proof was given by Brunswic~\cite{Bru25}; variational proofs for ideal Fuchsian polyhedra (induced metric) and for polyhedral surfaces in flat $(2+1)$-spacetimes appear in Prosanov~\cite{Pro20} and Fillastre--Prosanov~\cite{FP25}.

\begin{theoremtwo}\headlabel{2}{thm:var}
Let $S_g$ be a closed oriented surface of genus $g\ge 2$, and let $d\in D_{sc}(V)$ be a strictly concave spherical cone-metric on $(S_g,V)$ with cone angles $\theta_i=2\pi+A^*_i>2\pi$ at $i\in V$ whose contractible closed local geodesics all have length greater than $2\pi$ (Section~\ref{sec:prelim-gb}). Then the hyperbolic Schl\"afli functional $F(d,h)=\sum_{i\in V} h_i\kappa_i - 2\Vol(P(d,V,h))$ on the admissible height space $\mathcal{H}(d)$ of generalized Fuchsian dual cone-manifolds (Section~\ref{sec:var}) is $C^2$, has globally negative-definite Hessian $M=\partial\kappa/\partial h$ on $\Int\mathcal{H}(d)$, and admits a feasible strict ascent direction at every boundary point $h\in\partial\mathcal{H}(d)$ and outside a compact truncation $X_{\eps_0,D}\subset\mathcal{H}(d)$. In particular, $F(d,\cdot)$ has no critical points or local maxima on $\partial\mathcal{H}(d)$ or as $\min_V h\to 0^+$ or $\max_V h\to\infty$, and it attains a unique global maximum $h^1\in\Int\mathcal{H}(d)$ characterized by vanishing vertical cone curvatures $\kappa(h^1)=0$. The resulting cone-manifold $P(d,V,h^1)$ is the unique (up to isometry) compact convex Fuchsian polyhedron in $\Hy^3$ with dual metric $(S_g,d)$.
\end{theoremtwo}

\subsection{Method and organization}\label{sec:intro-method}
The proof of Theorem~\ref{thm:main} follows the Volkov--Prosanov mixed-object scheme~\cite{Vol68,Pro23}. After reducing uniqueness to equality of support heights $h_1=h_2$ on the support $\supp(\mu_d)$ of the dual curvature-excess measure $\mu_d=|\cdot|_d-\omega_d$ (Section~\ref{sec:heights}), suppose that $h_2(x_0)<h_1(x_0)$ at some $x_0\in\supp(\mu_d)$. We approximate $K_1,K_2$ by convex Fuchsian polyhedra $P^1,P^2$ realizing dual metrics $\widetilde{d}^1_m,\widetilde{d}^2_m\to d$, and deform $(P^2,\widetilde{d}^2_m)$ to $(P^{12},\widetilde{d}^1_m)$ and $(P^1,\widetilde{d}^1_m)$ to $(P^{21},\widetilde{d}^2_m)$ so that each deformation decreases $F$ by less than $2\eps$ while maintaining $h^{12}_{x_0}\le h^2_m(x_0)$. The mixed identity
\[
\bigl(F(P^2)-F(P^{12})\bigr)+\bigl(F(P^1)-F(P^{21})\bigr)
=\bigl(F(P^2)-F(P^{21})\bigr)+\bigl(F(P^1)-F(P^{12})\bigr)
\]
then contradicts the global optimality $F(P^2)\ge F(P^{21})$ from Theorem~\ref{thm:var} combined with the stability lower bound $F(P^1)-F(P^{12})>5\eps$ of Theorem~\ref{thm:stab}, which holds independently of the combinatorics.

Two phenomena distinguish the dual $\CAT(1)$ setting from the induced $\CBB(-1)$ setting of~\cite{Pro23} and require new arguments.

The first is the possible negativity of signed Klein face areas when the vertical cone curvature $\kappa_w>0$ is large (Sections~\ref{sec:var} and~\ref{sec:stab}). Evaluating $-M$ on the scaling velocity $x_i=\coth h_i$ yields $(-M\cdot\coth h)_i=\frac{2}{\sinh^2 h_i}\sArea_{\mathrm{Klein}}(F_i)$. Unlike central projection $S^2\to\E^2$ in~\cite[Lemma~5.1.1]{Pro23}, central projection $\Hy^2\to\D^2$ shrinks areas, and $\sArea_{\mathrm{Klein}}(F_w)$ can become strictly negative when the foot $p_w\notin F_w$ and $\kappa_w>0$ is large (Remark~\ref{rem:neg-klein}). Cutting the developed Klein boundary chain of $F_w$ at a farthest vertex $v_*$ produces a simple closed convex polygon $\widehat{F}_w\subset B_{\Hy^2}(p_w,R)$ and the lower bound $\sArea_{\mathrm{Klein}}(F_w)\ge\cosh^{-3}(R)A^*_w-\frac{1}{2}\kappa_w$ for $\kappa_w\in[0,\pi)$ (Lemma~\ref{lem:klein-cut}), which also establishes non-obstructiveness whenever $\kappa_w\ge 0$ (Lemma~\ref{lem:non-obs}). To bound $R$ independently of the combinatorics, an empty-disk radius bound $r_0(H_K)=\arccos(1/\cosh H_K)$ on $(\widetilde{S_g},\tilde d)$ yields a uniform $r_1$-net and a universal bound $\|\nabla_{S^2}u\|\le M_u$ on the gradient of the support function (Lemmas~\ref{lem:empty-disk} and~\ref{lem:net-grad}). Along the constrained maximization path $h(t)$ subject to $\cosh h_w\le e^{-t}\cosh h^1_w$ on $W$, every unconstrained vertex has $\kappa_v=0$, where $\sArea_{\mathrm{Klein}}(F_v)=\Area_{\mathrm{Klein}}(\widehat{F}_v)>0$, while on $W$ the differential inequality $\dot\kappa_w\ge C_1 A^*_w-\tilde C_2\kappa_w$ yields a strict ODE comparison barrier remaining below $\pi/2$, and hence below $\pi$ (Theorem~\ref{thm:stab}).

The second phenomenon is the failure of inward sweeps of triangles for $\CAT(1)$ metrics (Sections~\ref{sec:approx} and~\ref{sec:surgery}). In a $\CAT(1)$ triangle $T$, negative curvature rotates boundary holonomy clockwise and can move the composite rotation center outside $T$, so sweeping interior curvature inward~\cite{Pro23} fails in general. Instead, we push all interior curvature outward to the coarse vertices $V(\mathcal{T})$, deforming each triangle $T\in\mathcal{T}$ to the model $S^2$ triangle $T_0$ with the same side lengths, by a \emph{truncated tripod-boomerang surgery} (Section~\ref{sec:surgery}) that avoids splitting vertices and orders interior cone points by distance $\argmin\dist(\cdot,\partial T)$ to the boundary. By Lemma~\ref{lem:two-leg}, two of the three spokes always reach boundary corners $A_2,A_3$ without meeting any other interior cone point. This eliminates vertex splitting, so the surgery terminates in $|V_{\mathrm{int}}(T)|$ steps and bounds the decrease in $F$ in both directions by $O(\Delta\cdot A^*(S_g,d))$ independently of $|V|$ (Theorem~\ref{thm:boomerang}). To treat cone points that $\CAT(1)$ shortest paths pull onto open edges of $\mathcal{T}$, we construct $\mathcal{T}$ with $\mu_d(\Int(e))=0$ for every edge $e$ (Proposition~\ref{prop:triang}), adjust the sequential shaving so that the cone excess at vertices of $\mathcal{T}$ is preserved in the limit (Proposition~\ref{prop:shaving} and Corollary~\ref{cor:edge-excess}), and prepend a two-phase surgery that removes cone points from open edges of $\mathcal{T}$ (Proposition~\ref{prop:edge-clear}). Since the resulting coarse metrics $\overline{d}_1,\overline{d}_2$ have no interior cone points, coarse transport reduces to an explicit three-segment scaling path in $D_{sc}(V(\mathcal{T}),\mathcal{T})$ (Lemma~\ref{lem:scale-mono} and Proposition~\ref{prop:coarse}).

The paper is organized as follows. Section~\ref{sec:prelim} collects preliminaries on Fuchsian convex sets, dome charts, dual metrics, and convergence, and Section~\ref{sec:heights} reduces Theorem~\ref{thm:main} to equality of support heights on $\supp(\mu_d)$. Section~\ref{sec:var} develops the geometry of generalized Fuchsian dual cone-manifolds, proves global negative definiteness of $M$ and boundary repulsion, and proves Theorem~\ref{thm:var}. Section~\ref{sec:stab} proves the stability estimate (Theorem~\ref{thm:stab}). Section~\ref{sec:approx} constructs circumscribed approximations with sequential shaving and coarse triangulations with no curvature excess on open edges, and establishes the polyhedral transport lemmas. Section~\ref{sec:surgery} carries out the spherical boomerang surgeries, removal of cone points from coarse edges, and coarse transport, and Section~\ref{sec:assembly} completes the proof of Theorem~\ref{thm:main}.

\section{Preliminaries}\label{sec:prelim}

\subsection{Fuchsian convex sets and dome charts}\label{sec:prelim-dome}
Let $\R^{1,3}$ denote Minkowski $4$-space with the bilinear form $\langle x,y\rangle = -x_0y_0 + x_1y_1 + x_2y_2 + x_3y_3$, hyperbolic $3$-space $\Hy^3 = \{x\in\R^{1,3}:\langle x,x\rangle=-1,\ x_0>0\}$, and de Sitter space $\dS^3 = \{y\in\R^{1,3}:\langle y,y\rangle=1\}$. A point $N\in\dS^3$ represents the co-oriented hyperbolic plane $\pi = N^\perp\cap\Hy^3$ with closed interior half-space $H^-_\pi = \{x\in\Hy^3:\langle x,N\rangle\le 0\}$ and open exterior half-space $U_\pi = \{x\in\Hy^3:\langle x,N\rangle>0\}$. A \emph{supporting plane} of a closed convex set $K\subsetneq\Hy^3$ is a plane $\pi\in\dS^3$ such that $K\subset H^-_\pi$ and $T(\pi):=K\cap\pi\ne\emptyset$.

Fix a totally geodesic plane $P_0\subset\Hy^3$ with upward unit normal $n_0\in\dS^3$; in coordinates we take $P_0=\{x_3=0\}$ and $n_0=(0,0,0,1)$, so that the open upper half-space is $H^+_{P_0}=\{x_3>0\}$ and the closed lower half-space is $H^-_{P_0}=\{x_3\le 0\}$. Let $\Gamma\subset\Isom^+(\Hy^3)$ be a cocompact Fuchsian group preserving $P_0$ and each of its half-spaces, so $P_0/\Gamma\cong S_g$ ($g\ge 2$). A \emph{Fuchsian convex set} for $\Gamma$ is a $\Gamma$-invariant closed convex set $K\subset\Hy^3$ containing $H^-_{P_0}$ such that its upper boundary $\partial^+K := \partial K\cap H^+_{P_0}$ satisfies
\[
N_\eps(P_0)\cap H^+_{P_0} \subset K\cap H^+_{P_0} \subset N_H(P_0)\cap H^+_{P_0}
\]
for some constants $0<\eps\le H<\infty$, where $N_r(A)$ denotes the closed $r$-neighborhood of $A$ in $\Hy^3$. Let $\Sigma^+(K)\subset\dS^3$ denote the set of supporting planes of $K$ touching $\partial^+K$.

To apply the quasi-Fuchsian structural results of~\cite[\S2.5]{PaperQ} directly, let $\sigma_{P_0}\in\Isom(\Hy^3)$ be reflection across $P_0$ and form the \emph{reflected double}
\[
K_{\mathrm{dbl}} := K \cap \sigma_{P_0}(K).
\]
Then $K_{\mathrm{dbl}}$ is a $\Gamma$-invariant symmetric quasi-Fuchsian convex set with convex hull $\CH(\Lambda)=P_0$, satisfying $N_\eps(P_0)\subset K_{\mathrm{dbl}}\subset N_H(P_0)$, with identical upper boundary $\partial^+K_{\mathrm{dbl}}=\partial^+K$ and identical upper dual surface $\Sigma^+(K_{\mathrm{dbl}})=\Sigma^+(K)$. Applying the normal-foot parameterization and dome-chart lemmas of~\cite[\S2.5]{PaperQ} to $K_{\mathrm{dbl}}$ yields the following proposition.

\begin{proposition}[{\cite[\S2.5]{PaperQ}}]\label{prop:dome}
Let $K$ be a Fuchsian convex set for $\Gamma$ with slab constants $0<\eps\le H<\infty$.
\begin{enumerate}[label=(\arabic*)]
\item For each $q\in P_0$ there is a unique support height $h_K(q)\in[\eps,H]$ such that the plane $\pi_K(q)$ orthogonal to the upward normal ray from $q$ at distance $h_K(q)$---with outward unit normal $N_K(q)=\cosh(h_K(q))\,n_0+\sinh(h_K(q))\,q\in\dS^3$---belongs to $\Sigma^+(K)$. The map $q\mapsto\pi_K(q)$ is a $\Gamma$-equivariant homeomorphism $P_0\to\Sigma^+(K)$ whose inverse $\pi\mapsto q_K(\pi)$ sends $\pi$ to its unique nearest point on $P_0$, and $h_K(q_K(\pi))=\dist_{\Hy^3}(\pi,P_0)\in[\eps,H]$.
\item Every supporting plane $\pi$ of $K$ touching a point of $\partial^+K$ is disjoint from $P_0$ with $\dist_{\Hy^3}(\pi,P_0)\in[\eps,H]$, lies in the image of $q\mapsto\pi_K(q)$ (i.e., belongs to $\Sigma^+(K)$), and coincides with the corresponding upper supporting plane of $K_{\mathrm{dbl}}$.
\item In the upper half-space model $\{(x,t)\in\R^2\times(0,\infty)\}$ of $\Hy^3$, write $D(c,r):=\{(x,t)\in\R^2\times(0,\infty):|x-c|^2+t^2<r^2\}$ for open Euclidean hemispheres and $B(c,r):=\{x\in\R^2:|x-c|<r\}$ for Euclidean disks in $\partial_\infty\Hy^3\setminus\{\infty\}$. Let $\pi\in\Sigma^+(K)$ and let $\varphi\in\Isom^+(\Hy^3)$ map $\pi$ to the dome $\partial D(0,1)$ with $U_{\varphi\pi}=D(0,1)$. Let $\eta\in(0,\frac{1}{8}]$ satisfy $\overline{B}(0,1+4\eta)\subset\varphi\Omega^+$ (where $\Omega^+=\partial_\infty H^+_{P_0}$), and set $t_1:=\min(\eta,\eta/(2\sinh H))$ and $\hat\rho(c):=\dist_E((c,0),\varphi K)$. Then:
\begin{itemize}[leftmargin=*]
\item $(\varphi K,B(0,\eta),t_1)$ is a dome chart with $1-\eta\le\hat\rho\le 1+\eta$ on $\overline{B}(0,\eta)$;
\item $\ch(c):=\varphi^{-1}\partial D(c,\hat\rho(c))$ is a homeomorphism of $B(0,\eta)$ onto an open neighborhood of $\pi$ in $\Sigma^+(K)$ with $\ch(0)=\pi$;
\item on $\overline{B}(0,\eta)$, $\hat\rho$ is $1$-Lipschitz and semiconcave, every supergradient satisfies $|\nabla\hat\rho|^2\le 1-(t_1/\hat\rho)^2$, and the chart length element $\hat\rho^{-1}\sqrt{|\dot c|^2-((\hat\rho\circ c)')^2}$ lies between $\frac{t_1}{4}|\dot c|$ and $2|\dot c|$;
\item for $c,c'\in B(0,\eta/4)$ with $|c-c'|<t_1\eta/32$, $d_{\Sigma^+(K)}(\ch(c),\ch(c'))=\delta_{\ch}(c,c')$, where $\delta_{\ch}$ is the chart metric on $B(0,\eta/2)$.
\end{itemize}
\end{enumerate}
\end{proposition}

\subsection{Dual metrics and Gauss--Bonnet}\label{sec:prelim-gb}
Any two supporting planes $N,N'\in\Sigma^+(K)$ satisfy $\langle N,N'\rangle\le 1$, so any Lipschitz curve $N(s)$ in $\Sigma^+(K)$ is spacelike almost everywhere with length $\int\langle\dot N(s),\dot N(s)\rangle^{1/2}\,ds$. The intrinsic metric $d_{\Sigma^+(K)}$ is locally bi-Lipschitz to dome coordinates, invariant under the free cocompact action of $\Gamma$, and descends to the \emph{dual metric} $d$ on $S_g\cong\Sigma^+(K)/\Gamma$. The marking of $M=(K\cap\overline{H^+_{P_0}})/\Gamma$ is an isomorphism $\pi_1(S_g)\xrightarrow{\sim}\Gamma$ (up to inner automorphism), which determines an isotopy class of orientation-preserving homeomorphisms $S_g\to\Sigma^+(K)/\Gamma$ and lifts $d$ to $\tilde d=d_{\Sigma^+(K)}$ on $\widetilde{S_g}\cong\Sigma^+(K)$.

For a length metric $d$ on $S_g$, we write $|\cdot|_d$ for $2$-dimensional Hausdorff measure $\Haus_d$, $\sysc(d)$ for the infimum of lengths of non-constant contractible closed local geodesics in $(S_g,d)$, and $\sysess(d)$ for the \emph{essential systole}, that is, the length of a shortest non-contractible closed curve in $(S_g,d)$. By~\cite[Lemma~3.1 and Theorem~9.1]{PaperH} and~\cite[Theorems~1.1 and~1.5]{CHRT25}, $(S_g,d)$ is a locally $\CAT(1)$ length metric of bounded curvature in the sense of Alexandrov with no cusp points and $\sysc(d)>2\pi$. In particular, its universal cover $(\widetilde{S_g},\tilde d)$ is \emph{globally $\CAT(1)$}: every two points at distance less than $\pi$ are joined by a unique minimizing geodesic, and every local geodesic of length less than $\pi$ is globally minimizing~\cite[Ch.~II.5]{BH99}. Let $\omega_d$ denote the Alexandrov intrinsic curvature measure of $(S_g,d)$, a signed Radon measure satisfying Gauss--Bonnet $\omega_d(S_g)=2\pi\chi(S_g)=4\pi(1-g)$. Define the non-negative \emph{dual curvature-excess measure}
\[
\mu_d := |\cdot|_d - \omega_d.
\]
By the local dual Gauss--Bonnet identity~\cite[Theorem~5(i)]{PaperQ}, for every Borel set $B\subset\Sigma^+(K)$ with compact closure,
\[
\mu_d(B) = \Area_{\Hy^3}\bigl(T(B)\bigr) \ge 0,
\]
where $T(B):=\bigcup_{\pi\in B}(K\cap\pi)\subset\partial^+K$ is the touching set of $B$. Consequently:
\begin{itemize}[leftmargin=*]
\item $\omega_d^+\le |\cdot|_d$ everywhere on $S_g$ (so positive curvature has no atoms);
\item $\mu_d(S_g)=|S_g|_d+4\pi(g-1)=\Area_{\Hy^3}(\partial^+K/\Gamma)<\infty$;
\item at every point $p\in S_g$, the total cone angle $\theta_p(d)=2\pi-\omega_d(\{p\})$ satisfies $\theta_p(d)=2\pi+A^*_p(d)\ge 2\pi$, where $A^*_p(d):=\mu_d(\{p\})=\Area_{\Hy^3}(K\cap\pi(p))\ge 0$.
\end{itemize}

For a finite nonempty subset $V\subset S_g$, let $D_c(V)$ denote the space of marked spherical cone-metrics $d$ on $(S_g,V)$ with cone angles $\theta_i\ge 2\pi$ at all $i\in V$, constant curvature $+1$ on $S_g\setminus V$, and $\sysc(d)>2\pi$; let $D_{sc}(V)\subset D_c(V)$ denote the strictly concave subset where $\theta_i=2\pi+A^*_i>2\pi$ for every $i\in V$. Given a geodesic triangulation $\mathcal{T}$ of $S_g$ with vertex set $V$ and all edge lengths less than $\pi$, let $D_{sc}(V,\mathcal{T})\subset D_{sc}(V)$ denote the open subset of metrics realizing $\mathcal{T}$ as a geodesic triangulation with all edge lengths in $(0,\pi)$, parameterized by the edge-length vector $\vec\alpha\in(0,\pi)^{E(\mathcal{T})}$. When $K$ is a convex Fuchsian polyhedron, its dual metric belongs to $D_{sc}(V(K))$, where $V(K)$ corresponds to the $2$-dimensional faces $F_i$ of $\partial^+K/\Gamma$ and $A^*_i=\Area_{\Hy^2}(F_i)>0$.

\subsection{Convergence of dual metrics}\label{sec:prelim-conv}
The following convergence lemma applies to circumscribed, shaved, and inscribed Fuchsian approximations and will be used in Sections~\ref{sec:heights}, \ref{sec:stab}, and~\ref{sec:approx}.

\begin{lemma}\label{lem:conv}
Let $\Gamma$ be a cocompact Fuchsian group preserving $P_0$, and let $\{K_m\}_{m\ge 1}$ be a sequence of $\Gamma$-invariant Fuchsian convex sets with uniform slab bounds $N_{\eps_1}(P_0)\cap H^+_{P_0}\subset K_m\cap H^+_{P_0}\subset N_{H_1}(P_0)\cap H^+_{P_0}$ ($0<\eps_1\le H_1<\infty$) converging in Hausdorff distance on compact subsets of $\Hy^3$ to a Fuchsian convex set $K$. Let $\Phi_m:=q_{K_m}^{-1}\circ q_K\colon\Sigma^+(K)\to\Sigma^+(K_m)$ be the $\Gamma$-equivariant foot-matching homeomorphism from Proposition~\ref{prop:dome}(1), and let $d_m^{\mathrm{pull}}:=\Phi_m^* d_{K_m}$ be the pulled-back intrinsic metric on $S_g=\Sigma^+(K)/\Gamma$. Then:
\begin{enumerate}[label=(\arabic*)]
\item $h_{K_m}\circ\Phi_m\to h_K$ uniformly on $S_g$, and $\Phi_m$ converges uniformly to the identity in every dome chart of Proposition~\ref{prop:dome}(3).
\item $d_m^{\mathrm{pull}}\to d_K$ uniformly on $S_g\times S_g$, and $\tilde d_m^{\mathrm{pull}}\to\tilde d_K$ uniformly on compact subsets of $\widetilde{S_g}\times\widetilde{S_g}$.
\item The Hausdorff area measures $|\cdot|_{d_m^{\mathrm{pull}}}\rightharpoonup |\cdot|_{d_K}$, intrinsic curvature measures $\omega_{d_m^{\mathrm{pull}}}\rightharpoonup\omega_{d_K}$, and dual excess measures $\mu_{d_m^{\mathrm{pull}}}\rightharpoonup\mu_{d_K}$ converge weakly on $S_g$.
\item $\liminf_{m\to\infty}\sysc(d_m^{\mathrm{pull}})\ge\sysc(d_K)>2\pi$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) For each $q\in P_0$, the support height $h_K(q)$ is the unique zero of the $1$-decreasing continuous function $F_K(q,s):=\sup_{x\in K}\langle x,\cosh(s)\,n_0+\sinh(s)\,q\rangle$, whose supremum is attained inside a uniform compact ball $B_{\Hy^3}(q,R_0)$ depending only on $\eps_1,H_1$. Because $K_m\to K$ in Hausdorff distance on compact sets, $F_{K_m}(q,s)\to F_K(q,s)$ uniformly on $\mathcal{F}\times[\eps_1,H_1]$ for any compact fundamental domain $\mathcal{F}\subset P_0$, hence $h_{K_m}(q)\to h_K(q)$ uniformly on $P_0$. Thus the unit normal $N_{K_m}(q)=\cosh(h_{K_m}(q))\,n_0+\sinh(h_{K_m}(q))\,q$ converges uniformly on compact subsets of $P_0$ to $N_K(q)$, so $\Phi_m\to\mathrm{id}$ uniformly in every dome chart.

(2) Cover the compact surface $S_g$ by finitely many dome charts $(\varphi_\alpha K,B(0,\eta_\alpha),t_1)$ from Proposition~\ref{prop:dome}(3), centered at supporting planes $\pi_\alpha\in\Sigma^+(K)$, where $t_1:=\min(\eta_\alpha,\allowbreak\eta_\alpha/(2\sinh H_1))$ is independent of $m$ since $\Gamma$ and $\Omega^+$ are fixed. Choose smaller open balls $B_\alpha\Subset B_\alpha'\Subset B(0,\eta_\alpha/8)$ whose chart images $\ch_\alpha(B_\alpha)$ cover $S_g$. Since $\hat\rho_{K_m}\to\hat\rho_K$ uniformly on $\overline{B}(0,\eta_\alpha)$ with $\hat\rho_K(0)=1$ and each $\hat\rho_{K_m}$ is $1$-Lipschitz, for all sufficiently large $m$ we have $1-\eta_\alpha\le\hat\rho_{K_m}\le 1+\eta_\alpha$ on $\overline{B}(0,\eta_\alpha/2)$. Hence $(\varphi_\alpha K_m,B(0,\eta_\alpha/2),t_1)$ is a dome chart for $K_m$ whose chart metric $\delta_{m,\alpha}$ satisfies $\frac{t_1}{4}|c-c'|\le\delta_{m,\alpha}(c,c')\le 2|c-c'|$ uniformly in $m$. By~\cite[Lemma~6.3]{PaperH} (recalled in~\cite[\S2.4]{PaperQ}), on each chart we have (a) $\limsup_{m\to\infty}\delta_{m,\alpha}\le\delta_\alpha$ and (b) $|A|_{\delta_{m,\alpha}}\to|A|_{\delta_\alpha}$ for every Borel set $A\Subset B(0,\eta_\alpha/4)$.

Since $\Phi_m\to\mathrm{id}$ uniformly in dome coordinates and the pulled-back metrics $d_m^{\mathrm{pull}}$ are uniformly equi-Lipschitz on each chart (hence equicontinuous on compact $S_g$), by Arzel\`a--Ascoli every subsequence of $\{d_m^{\mathrm{pull}}\}$ has a further subsequence converging uniformly on $S_g\times S_g$ to a length metric $d_*$ on $S_g$. In each dome chart, the local chart metric $\delta_{*,\alpha}$ of $d_*$ satisfies $\delta_{*,\alpha}\le\delta_\alpha$ and $\frac{t_1}{4}|c-c'|\le\delta_{*,\alpha}(c,c')\le 2|c-c'|$. Because each $(S_g,d_m^{\mathrm{pull}})$ is locally $\CAT(1)$ with a uniform local $\CAT(1)$ scale (by the finite dome-chart cover and~\cite[Lemma~9.3]{PaperH}), the uniform limit $(S_g,d_*)$ is also locally $\CAT(1)$~\cite[Theorem~II.3.9]{BH99}.

To identify $d_*=d_K$, we verify the hypotheses of Alexandrov--Zalgaller's weak convergence theorems~\cite[Ch.~VII, Theorem~7 and Ch.~VIII, Theorem~9]{AZ67} (see also~\cite[Theorem~8.1.9]{Res93}) for the uniformly converging intrinsic metrics $d_m^{\mathrm{pull}}\to d_*$ on $S_g$. For a uniform bound on the total absolute curvature,~\cite[Theorem~5(i)]{PaperQ} gives $\omega_{d_m^{\mathrm{pull}}}=|\cdot|_{d_m^{\mathrm{pull}}}-\mu_{d_m^{\mathrm{pull}}}$ with $\mu_{d_m^{\mathrm{pull}}}\ge 0$, so
\[
|\omega_{d_m^{\mathrm{pull}}}|(S_g) \le |S_g|_{d_m^{\mathrm{pull}}} + \mu_{d_m^{\mathrm{pull}}}(S_g) = 2|S_g|_{d_m^{\mathrm{pull}}} + 4\pi(g-1).
\]
Since $\Phi_m\to\mathrm{id}$ uniformly and the open sets $\ch_\alpha(B_\alpha)$ cover the compact surface $S_g$ with $\overline{B_\alpha}\subset B_\alpha'\Subset B(0,\eta_\alpha/8)$, the images $\ch_{\alpha,m}(B_\alpha')$ cover $\Sigma^+(K_m)/\Gamma$ for all sufficiently large $m$. Subadditivity and~\cite[Lemma~6.3(b)]{PaperH} then give $\limsup_{m\to\infty}|S_g|_{d_m^{\mathrm{pull}}}\le\sum_\alpha\lim_{m\to\infty}|B_\alpha'|_{\delta_{m,\alpha}}=\sum_\alpha|B_\alpha'|_{\delta_\alpha}<\infty$, so $\sup_m|\omega_{d_m^{\mathrm{pull}}}|(S_g)<\infty$. Furthermore, positive curvature does not concentrate: since $0\le\omega_{d_m^{\mathrm{pull}}}^+\le|\cdot|_{d_m^{\mathrm{pull}}}$ and in every dome chart the area density $(1-|\nabla\hat\rho_{K_m}|^2)^{1/2}\hat\rho_{K_m}^{-2}\,dc\allowbreak\le(1-\eta_\alpha)^{-2}\,dc$ is uniformly bounded in $L^\infty$, we have $\limsup_{m\to\infty}\omega_{d_m^{\mathrm{pull}}}^+(B_{d_m^{\mathrm{pull}}}(x,r))\allowbreak\le Cr^2\to 0$ as $r\to 0$, uniformly in $x\in S_g$.

By~\cite[Ch.~VII, Theorem~7 and Ch.~VIII, Theorem~9]{AZ67}, along the subsequence we obtain weak convergence $\omega_{d_m^{\mathrm{pull}}}\rightharpoonup\omega_{d_*}$ and $|\cdot|_{d_m^{\mathrm{pull}}}\rightharpoonup|\cdot|_{d_*}$. In every dome chart, comparing $|\cdot|_{d_m^{\mathrm{pull}}}\rightharpoonup|\cdot|_{d_*}$ with~\cite[Lemma~6.3(b)]{PaperH} and using $\Phi_m\to\mathrm{id}$ uniformly gives $\Haus_{\delta_{*,\alpha}}=\Haus_{\delta_\alpha}$ on Borel sets. By the rigidity lemma~\cite[Lemma~6.1 and Remark~7.11]{PaperH} applied to $\delta_{*,\alpha}\le\delta_\alpha$, we obtain $\delta_{*,\alpha}=\delta_\alpha$ locally on every chart. Since both $d_*$ and $d_K$ are length metrics on $S_g$, $d_*=d_K$ globally. By uniqueness of the subsequential limit, the full sequence satisfies $d_m^{\mathrm{pull}}\to d_K$ uniformly on $S_g\times S_g$, and lifting via~\cite[Lemma~9.3]{PaperH} gives $\tilde d_m^{\mathrm{pull}}\to\tilde d_K$ uniformly on compact subsets of $\widetilde{S_g}\times\widetilde{S_g}$.

(3) Weak convergence $|\cdot|_{d_m^{\mathrm{pull}}}\rightharpoonup|\cdot|_{d_K}$ and $\omega_{d_m^{\mathrm{pull}}}\rightharpoonup\omega_{d_K}$ now holds for the full sequence, and hence $\mu_{d_m^{\mathrm{pull}}}=|\cdot|_{d_m^{\mathrm{pull}}}-\omega_{d_m^{\mathrm{pull}}}\rightharpoonup\mu_{d_K}$ weakly as well.

(4) Suppose for contradiction that $\liminf_{m\to\infty}\sysc(d_m^{\mathrm{pull}})<\sysc(d_K)$. Passing to a subsequence, there exist non-constant contractible closed local geodesics $\gamma_m$ in $(S_g,d_m^{\mathrm{pull}})$ of lengths $L_m\to L_\infty<\sysc(d_K)$. Because every $K_m$ is a Fuchsian convex set, $\sysc(d_m^{\mathrm{pull}})>2\pi$ holds for every $m$ by Section~\ref{sec:prelim-gb}, or directly by~\cite[Lemma~2.7]{FI11} and~\cite[Lemma~3.1]{PaperH} when $K_m$ is polyhedral; hence $L_\infty\ge 2\pi>0$. In fact, for any sequence of locally $\CAT(1)$ metrics with uniformly bounded local area, $L_\infty=0$ is ruled out directly by Gauss--Bonnet. Indeed, a simple subloop of a lift $\tilde\gamma_m$ inside a small topological disk $U\subset\widetilde{S_g}$ with $|U|<1$ bounds an embedded disk $D_m\subset U$ with at most one corner $p$ of interior angle $\alpha\ge 0$ and non-positive interior turning $\tau_{\mathrm{int}}(\partial D_m\setminus\{p\})\le 0$ along the local geodesic boundary. Applying Gauss--Bonnet gives $\omega(\Int D_m)+(\pi-\alpha)+\tau_{\mathrm{int}}(\partial D_m\setminus\{p\})=2\pi$, so $|D_m|=\pi+\alpha+\mu(\Int D_m)-\tau_{\mathrm{int}}(\partial D_m\setminus\{p\})\ge\pi>1$, a contradiction.

Lift $\gamma_m$ to closed local geodesics $\tilde\gamma_m$ in $(\widetilde{S_g},\tilde d_m^{\mathrm{pull}})$ with basepoints in a compact fundamental domain. Since $L_\infty>0$, Arzel\`a--Ascoli yields a subsequence of $\tilde\gamma_m$ (parameterized proportionally to arclength) converging uniformly to a closed curve $\tilde\gamma_\infty$ in $(\widetilde{S_g},\tilde d_K)$ of length $L_\infty>0$. Because each universal cover $(\widetilde{S_g},\tilde d_m^{\mathrm{pull}})$ is globally $\CAT(1)$, every subarc of $\tilde\gamma_m$ of length less than $\pi$ is globally minimizing in $(\widetilde{S_g},\tilde d_m^{\mathrm{pull}})$. Since $\tilde d_m^{\mathrm{pull}}\to\tilde d_K$ uniformly on compact sets, every subarc of $\tilde\gamma_\infty$ of length less than $\pi$ is minimizing in $(\widetilde{S_g},\tilde d_K)$. Hence $\tilde\gamma_\infty$ projects to a non-constant contractible closed local geodesic in $(S_g,d_K)$ of length $L_\infty<\sysc(d_K)$, a contradiction.
\end{proof}
\section{Reduction to Support Heights}\label{sec:heights}

Let $M_1=(K_1\cap\overline{H^+_{P_0}})/\Gamma_1$ and $M_2=(K_2\cap\overline{H^+_{P_0}})/\Gamma_2$ be two marked compact Fuchsian hyperbolic $3$-manifolds with convex boundary realizing the same dual metric $(S_g,d)$ via marking-preserving isometries $\psi_i\colon(\Sigma^+(K_i)/\Gamma_i,d_{K_i})\to(S_g,d)$. Without loss of generality, both $\Gamma_1$ and $\Gamma_2$ preserve the base plane $P_0=\{x_3=0\}$ and its upper half-space $H^+_{P_0}$. Denote by $h_i:=h_{K_i}\circ\psi_i^{-1}\colon S_g\to[\eps,H]$ the induced support height functions on $S_g$, and set $u_i:=\cosh h_i\colon S_g\to[\cosh\eps,\cosh H]$. In this section we reduce Theorem~\ref{thm:main} to proving $h_1=h_2$ on $\supp(\mu_d)$ (the dual counterparts of~\cite[Lemmas~3.1.1 and~3.2.1]{Pro23}).

\subsection{Equality of support heights implies isometry}\label{sec:heights-iso}

\begin{proposition}\label{prop:height-det}
If $h_1(x)=h_2(x)$ for all $x\in S_g$, then there is an orientation-preserving isometry $F\in\Isom^+(\Hy^3)$ preserving $P_0$ and $H^+_{P_0}$ such that $F\Gamma_1 F^{-1}=\Gamma_2$ (respecting the markings) and $F(K_1)=K_2$.
\end{proposition}

\begin{proof}
Let $f\colon(\Sigma^+(K_1),\tilde d_1)\to(\Sigma^+(K_2),\tilde d_2)$ be the lifted marking-equivariant isometry; by hypothesis, $h_{K_2}(f(\pi))=h_{K_1}(\pi)$ for all $\pi\in\Sigma^+(K_1)$. Using the $\Gamma_i$-equivariant foot homeomorphisms $q_i:=q_{K_i}\colon\Sigma^+(K_i)\to P_0$ from Proposition~\ref{prop:dome}(1), define the equivariant homeomorphism $f_\downarrow:=q_2\circ f\circ q_1^{-1}\colon P_0\to P_0$.

Consider any $q,q'\in P_0$. Their corresponding planes $N=\cosh(h(q))\,n_0+\sinh(h(q))\,q$ and $N'=\cosh(h(q'))\,n_0+\sinh(h(q'))\,q'$ in $\Sigma^+(K_1)$ satisfy $\langle N,N'\rangle\le 1$, that is,
\[
\cosh h(q)\cosh h(q') - \sinh h(q)\sinh h(q')\cosh d_{P_0}(q,q') \le 1.
\]
Rearranging gives
\[
2\sinh^2\!\left(\frac{h(q)-h(q')}{2}\right) = \cosh\bigl(h(q)-h(q')\bigr)-1 \le 2\sinh h(q)\sinh h(q')\sinh^2\!\left(\frac{d_{P_0}(q,q')}{2}\right).
\]
Since $h(q),h(q')\in[\eps,H]$, taking square roots yields $\limsup_{q'\to q}\frac{|h(q)-h(q')|}{d_{P_0}(q,q')}\le\sinh H$. Integrating along minimizing geodesics in $P_0=\Hy^2$ shows that $q\mapsto h_{K_1}(q)$ is globally $(\sinh H)$-Lipschitz on $P_0$. Consequently, $q\mapsto N_{K_1}(q)=\cosh(h_{K_1}(q))\,n_0+\sinh(h_{K_1}(q))\,q$ is locally Lipschitz into $\dS^3$. In any dome chart of Proposition~\ref{prop:dome}(3), the dome center $c$ is a smooth function of the outward unit normal $N\in\dS^3$, and $\tilde d_1$ is locally bi-Lipschitz to Euclidean dome coordinates; hence $q_1^{-1}\colon P_0\to(\Sigma^+(K_1),\tilde d_1)$ is locally Lipschitz.

Let $\alpha_1\colon[0,\tau]\to P_0$ be any Lipschitz curve. Since $q_1^{-1}$ is locally Lipschitz, $\sigma_1:=q_1^{-1}\circ\alpha_1$ is $\tilde d_1$-Lipschitz, so $\sigma_2:=f\circ\sigma_1$ is $\tilde d_2$-Lipschitz with metric speeds $\dot s_{\tilde d_2}(t)=\dot s_{\tilde d_1}(t)$ for almost every $t\in[0,\tau]$. Working in dome charts covering $\sigma_i([0,\tau])$, Proposition~\ref{prop:dome}(3) implies that the dome coordinate curves $c_i(t)$ are Euclidean Lipschitz, hence $N_i(t):=N(\sigma_i(t))$ is Lipschitz in $\R^{1,3}$. By Rademacher's theorem and semiconcavity of $\hat\rho$~\cite[\S2.3]{PaperQ}, we have $\dot s_{\tilde d_i}(t)=\langle\dot N_i(t),\dot N_i(t)\rangle^{1/2}$ almost everywhere. Because $h_i=\arccosh\langle N_i,n_0\rangle$ and $q_i=(N_i-\cosh(h_i)\,n_0)/\sinh h_i$ are smooth functions of $N_i$ on $\{h\ge\eps\}$, both $h_i(t):=h_{K_i}(\sigma_i(t))$ and $\alpha_i(t):=q_i(\sigma_i(t))$ are Lipschitz, with $\alpha_2=f_\downarrow\circ\alpha_1$. Differentiating $N_i(t)=\cosh(h_i(t))\,n_0+\sinh(h_i(t))\,\alpha_i(t)$ almost everywhere using $\langle\alpha_i,n_0\rangle=0$, $\langle\alpha_i,\alpha_i\rangle=-1$, $\langle\dot\alpha_i,\alpha_i\rangle=0$, and $\langle\dot\alpha_i,n_0\rangle=0$ yields
\[
\dot s_{\tilde d_i}(t)^2 = \langle\dot N_i(t),\dot N_i(t)\rangle = \sinh^2(h_i(t))\,\langle\dot\alpha_i(t),\dot\alpha_i(t)\rangle - \dot h_i(t)^2 \quad \text{a.e.}
\]
Since $h_2(t)=h_1(t)$ identically and $\dot s_{\tilde d_2}=\dot s_{\tilde d_1}$ almost everywhere,
\[
\langle\dot\alpha_2(t),\dot\alpha_2(t)\rangle = \frac{\dot s_{\tilde d_2}(t)^2+\dot h_2(t)^2}{\sinh^2 h_2(t)} = \frac{\dot s_{\tilde d_1}(t)^2+\dot h_1(t)^2}{\sinh^2 h_1(t)} = \langle\dot\alpha_1(t),\dot\alpha_1(t)\rangle \quad \text{a.e.}
\]
Integrating over $[0,\tau]$ shows that $f_\downarrow$ does not increase lengths of Lipschitz curves; by symmetry $f_\downarrow^{-1}$ does not increase lengths either, so $f_\downarrow\colon P_0\to P_0$ is a global isometry of $P_0\cong\Hy^2$.

Because $f_\downarrow$ respects the markings of the oriented surface $S_g$, it is orientation-preserving on $P_0$ and extends uniquely to $F\in\Isom^+(\Hy^3)$ preserving $P_0$ and $H^+_{P_0}$ with $F\Gamma_1 F^{-1}=\Gamma_2$. For every $q\in P_0$, $F$ carries the plane $\pi_{K_1}(q)$ at distance $h_{K_1}(q)$ above $q$ to the plane at distance $h_{K_1}(q)=h_{K_2}(f_\downarrow(q))$ above $f_\downarrow(q)$, namely $\pi_{K_2}(f_\downarrow(q))$. Thus $F(\Sigma^+(K_1))=\Sigma^+(K_2)$. Moreover, every Fuchsian convex set satisfies $K_i=\bigcap_{\pi\in\Sigma^+(K_i)} H^-_\pi$. Indeed, any $x\in\Hy^3\setminus K_i$ lies in $H^+_{P_0}$, its nearest point $z\in K_i$ lies in $\partial^+K_i$, and the plane through $z$ orthogonal to $[z,x]$ supports $K_i$ at $z$, hence belongs to $\Sigma^+(K_i)$ by Proposition~\ref{prop:dome}(2), and strictly separates $x$ from $K_i$. Therefore $F(K_1)=K_2$.
\end{proof}

\subsection{Equality on non-flat points implies global equality}\label{sec:heights-flat}
A point $x\in(S_g,d)$ is called \emph{non-flat} if $x\in\supp(\mu_d)$, meaning that every open neighborhood of $x$ has positive dual curvature-excess measure $\mu_d$.

\begin{proposition}\label{prop:flat-uniq}
If $h_1(x)=h_2(x)$ for every $x\in\supp(\mu_d)$, then $h_1(x)=h_2(x)$ for all $x\in S_g$.
\end{proposition}

\begin{proof}
Work in Minkowski coordinates with $P_0=\{x_3=0\}$, $n_0=(0,0,0,1)$, and $\partial^+K_1\subset\{x_3>0\}$. Project $\Hy^3$ to the open Klein ball $B^3=\{p=(x_1/x_0,x_2/x_0,x_3/x_0)\in\R^3:\|p\|<1\}$, in which $P_0=\{p_3=0\}\cap B^3$. Let $\overline{K}_{1,\mathrm{Klein}}\subset\overline{B}^3$ be the Euclidean closure of the Klein image of $K_1$.

\emph{Step 1.} Construct the compact Klein polar body $\mathcal{B}_1^*$. In $B^3$, the $\eps$-neighborhood $N_\eps(P_0)$ is the ellipsoid $\{p_1^2+p_2^2+p_3^2/\tanh^2\eps\le 1\}$, since $\sinh d_{\Hy^3}((1,p),P_0)=|p_3|/\sqrt{1-\|p\|^2}$. Because $K_1$ contains both $H^-_{P_0}$ and $N_\eps(P_0)\cap H^+_{P_0}$, the closure $\overline{K}_{1,\mathrm{Klein}}$ contains the lower half-ball $\{p\in\overline{B}^3:p_3\le 0\}$ and the upper half of that ellipsoid. Hence $0\in\Int(\overline{K}_{1,\mathrm{Klein}})$, and its Euclidean polar body
\[
\mathcal{B}_1^* := \{y\in\R^3 : p\cdot y\le 1 \ \text{for all } p\in\overline{K}_{1,\mathrm{Klein}}\}
\]
is a compact convex body in $\R^3$ containing $0$ in its interior, with bipolar $(\mathcal{B}_1^*)^\circ=\overline{K}_{1,\mathrm{Klein}}$. Every upper supporting plane $\pi\in\Sigma^+(K_1)$ has outward unit normal $N_\pi=\cosh(h)\,n_0+\sinh(h)\,q$ with $N_0=\sinh(h)\,q_0\ge\sinh\eps>0$. The projective map $\Psi_1(N):=(N_1/N_0,N_2/N_0,N_3/N_0)$ satisfies $\langle X,N\rangle\le 0$ if and only if $p\cdot\Psi_1(N)\le 1$, so $\Psi_1$ embeds $\Sigma^+(K_1)$ homeomorphically into $\partial\mathcal{B}_1^*\cap\{y_3>0\}$.

\emph{Step 2.} We show that $\partial^+\mathcal{B}_1^*:=\partial\mathcal{B}_1^*\cap\{y_3>0\}$ coincides with $\Psi_1(\Sigma^+(K_1))$. For any $y\in\partial^+\mathcal{B}_1^*$, the supporting plane $H_y=\{p\in\R^3:p\cdot y=1\}$ touches $\overline{K}_{1,\mathrm{Klein}}$ at some $p_*$. The point $p_*$ cannot lie on the open upper hemisphere $S^2_+=\{p\in\partial B^3:p_3>0\}$, because $K_1\cap H^+_{P_0}\subset N_H(P_0)$ places $\overline{K}_{1,\mathrm{Klein}}\cap\{p_3\ge 0\}$ inside the ellipsoid $\{p_1^2+p_2^2+p_3^2/\tanh^2 H\le 1\}$, which meets $\partial B^3$ only along $\Lambda$. Neither can $p_*$ lie on the ideal circle $\Lambda=\{p_1^2+p_2^2=1,\ p_3=0\}$: if $p_*=(\cos\theta,\sin\theta,0)$, then the curve $p(\phi)=(\cos\theta\cos\phi,\sin\theta\cos\phi,\tanh\eps\sin\phi)\in\partial N_\eps(P_0)\cap\overline{K}_{1,\mathrm{Klein}}$ satisfies $p(\phi)\cdot y=1+(y_3\tanh\eps)\phi+O(\phi^2)>1$ for small $\phi>0$, contradicting $y\in\mathcal{B}_1^*$. On the lower hemisphere $S^2_-=\{p\in\partial B^3:p_3<0\}$, small $\delta>0$ gives $p_*+\delta e_3\in\overline{K}_{1,\mathrm{Klein}}$ yet $(p_*+\delta e_3)\cdot y=1+\delta y_3>1$, ruling out $p_*\in S^2_-$. Nor can $p_*\in B^3$ lie in $\{p_3\le 0\}$, because $B^3\cap\{p_3\le 0\}\subset\Int(\overline{K}_{1,\mathrm{Klein}})$ as $\overline{K}_{1,\mathrm{Klein}}$ contains both the closed lower half-ball and the upper half of the $\eps$-ellipsoid.

Therefore $H_y$ touches $\overline{K}_{1,\mathrm{Klein}}$ inside $B^3$ at points of $\partial^+K_1$, so $H_y\cap\Hy^3\in\Sigma^+(K_1)$ by Proposition~\ref{prop:dome}(2) and $y\in\Psi_1(\Sigma^+(K_1))$. Moreover, since $p_*\in B^3$ has $\|p_*\|<1$, the relation $1=p_*\cdot y\le\|p_*\|\|y\|<\|y\|$ forces $\|y\|>1$ everywhere on $\partial^+\mathcal{B}_1^*$, so $\Psi_1^{-1}(y)=(1,y)/\sqrt{\|y\|^2-1}$ is continuous. Thus $\partial^+\mathcal{B}_1^*=\Psi_1(\Sigma^+(K_1))$ is an open subset of $\partial\mathcal{B}_1^*$ and $\Psi_1\colon\Sigma^+(K_1)\to\partial^+\mathcal{B}_1^*$ is a homeomorphism.

\emph{Step 3.} Every exposed point of $\mathcal{B}_1^*$ lying in $\partial^+\mathcal{B}_1^*$ belongs to $\Psi_1(\supp(\mu_d))$. Let $y=\Psi_1(N_{\pi_0})\in\Exp(\mathcal{B}_1^*)\cap\partial^+\mathcal{B}_1^*$ be exposed by a plane $P_{p_0}=\{z\in\R^3:p_0\cdot z=1\}$, so $P_{p_0}\cap\mathcal{B}_1^*=\{y\}$ and $p_0\in\partial\overline{K}_{1,\mathrm{Klein}}$ by bipolarity. Since $y\in\partial^+\mathcal{B}_1^*$, Step~2 gives $p_0\in\partial^+K_{1,\mathrm{Klein}}\subset B^3$. Let $r>0$ be arbitrary. Because $\Psi_1\colon\Sigma^+(K_1)\to\partial^+\mathcal{B}_1^*$ is a homeomorphism and $P_{p_0}\cap\mathcal{B}_1^*=\{y\}$ is a singleton in the compact set $\partial\mathcal{B}_1^*$, choosing $\epsilon>0$ sufficiently small ensures that the open exposed cap
\[
U_\epsilon := \{z\in\partial\mathcal{B}_1^* : p_0\cdot z > 1-\epsilon\}
\]
satisfies $\overline{U_\epsilon}\Subset\Psi_1(B_{\tilde d}(\pi_0,r))\subset\partial^+\mathcal{B}_1^*$. Every unit vector $v\in S^2$ sufficiently close to $p_0/\|p_0\|$ attains its maximum over $\mathcal{B}_1^*$ at some $z\in U_\epsilon$; the supporting plane $\{p\cdot z=1\}$ of $\mathcal{B}_1^*$ with outward unit normal $v$ has $p=\|p\|v\in T(\Psi_1^{-1}(z))\subset T(B_{\tilde d}(\pi_0,r))$. Since $\overline{U_\epsilon}$ is a compact subset of $\partial^+\mathcal{B}_1^*$, the touching set $T(\Psi_1^{-1}(\overline{U_\epsilon}))$ is a compact subset of $B^3\cap\partial^+K_{1,\mathrm{Klein}}$. Moreover, every $p\in\partial^+K_{1,\mathrm{Klein}}$ satisfies $\|p\|^2/\tanh^2\eps\ge p_1^2+p_2^2+p_3^2/\tanh^2\eps\ge 1$, so $\|p\|\ge\tanh\eps>0$. Because the radial Gauss map $\Phi(p)=p/\|p\|\in S^2$ and the Klein-to-$\Hy^3$ diffeomorphism are smooth on compact subsets of $B^3\setminus\{0\}$, the fact that $\Phi(T(B_{\tilde d}(\pi_0,r)))$ contains a nonempty open spherical cap around $p_0/\|p_0\|$ forces
\[
\mu_d\bigl(B_{\tilde d}(\pi_0,r)\bigr) = \Area_{\Hy^3}\bigl(T(B_{\tilde d}(\pi_0,r))\bigr) > 0
\]
by~\cite[Theorem~5(i)]{PaperQ}. As $r>0$ was arbitrary, $\pi_0\in\supp(\mu_d)$.

\emph{Step 4.} Fix any $x\in\widetilde{S_g}$ and choose a touching point $p_0\in\partial^+K_1$ of $\pi_1(x)$. Let $E_0:=P_{p_0}\cap\mathcal{B}_1^*$ be the compact convex exposed face of $\mathcal{B}_1^*$ dual to $p_0$, and set $\widetilde{E}_0:=\Psi_1^{-1}(E_0)$. By Proposition~\ref{prop:dome}(2), every supporting plane of $K_1$ through $p_0$ belongs to $\Sigma^+(K_1)$, so $E_0\subset\partial^+\mathcal{B}_1^*$ and $\widetilde{E}_0$ is a compact convex subset of the totally geodesic unit $2$-sphere $S^2_{p_0}:=p_0^\perp\cap\dS^3$.

Because $p_0\in\partial^+K_1$, its height satisfies $\langle p_0,n_0\rangle=\sinh h(p_0)\in[\sinh\eps,\sinh H]$. Its orthogonal projection $n_0^\top:=n_0+\langle p_0,n_0\rangle p_0\in p_0^\perp$ has norm $\langle n_0^\top,n_0^\top\rangle^{1/2}=\cosh h(p_0)\le\cosh H$. Setting $\hat n_0^\top:=n_0^\top/\cosh h(p_0)\in S^2_{p_0}$, every $N\in\widetilde{E}_0$ satisfies $\langle N,p_0\rangle=0$ and $\langle N,n_0\rangle=\cosh h(N)\ge\cosh\eps>1$, so
\[
\cos d_{S^2_{p_0}}(N,\hat n_0^\top) = \langle N,\hat n_0^\top\rangle = \frac{\cosh h(N)}{\cosh h(p_0)} \ge \frac{\cosh\eps}{\cosh H} > \frac{1}{\cosh H}.
\]
Setting $r_0(H):=\arccos(1/\cosh H)<\pi/2$, we obtain $\widetilde{E}_0\subset B_{S^2_{p_0}}(\hat n_0^\top,r_0(H))$, and therefore $\diam_{S^2_{p_0}}(\widetilde{E}_0)<2r_0(H)<\pi$.

We claim that $\widetilde{E}_0$ embeds isometrically into $(\widetilde{S_g},\tilde d)$. Choose finite sets $S_m\subset\partial^+K_1$ whose $\Gamma_1$-orbits become dense in $\partial^+K_1$, and form the inscribed $\Gamma_1$-invariant convex Fuchsian polyhedra $P_m:=\overline{\conv}(H^-_{P_0}\cup\Gamma_1\cdot(\{p_0\}\cup S_m))\subset K_1$. For large $m$, $P_m$ satisfies uniform slab bounds with constants $\eps/2,H$ and converges to $K_1$ in Hausdorff distance on compact subsets of $\Hy^3$. Since $p_0\in P_m\subset K_1$, every plane $N\in\widetilde{E}_0$ supports $P_m$ at $p_0\in\partial^+P_m$, giving $\widetilde{E}_0\subseteq\widetilde{E}_0(P_m)\subset\Sigma^+(P_m)$. Because $P_m$ is a convex Fuchsian polyhedron, $\widetilde{E}_0(P_m)$ is a compact convex spherical polygon, a geodesic segment, or a singleton in $\Sigma^+(P_m)$, according as $p_0$ is a vertex, an interior edge point, or an interior face point of $\partial^+P_m$. In all three cases, for any $N,N'\in\widetilde{E}_0$, the great-circle arc $[N,N']\subset\widetilde{E}_0(P_m)$ has length $d_{S^2_{p_0}}(N,N')<\pi$ and is a local geodesic in $(\Sigma^+(P_m),\tilde d_{P_m})$. Indeed, interior points and open boundary edges are locally smooth with $K\equiv +1$, and at any vertex of $\widetilde{E}_0(P_m)$ met in the interior of $[N,N']$, the interior angle in $\widetilde{E}_0(P_m)$ is $\pi$ while the exterior angle is $\theta-\pi>\pi$. Since $(\Sigma^+(P_m),\tilde d_{P_m})$ is globally $\CAT(1)$ (\cite[Lemma~2.7]{FI11}, \cite[Lemma~3.1]{PaperH}), every local geodesic of length less than $\pi$ is globally minimizing, so $\tilde d_{P_m}(N,N')=d_{S^2_{p_0}}(N,N')$ for every $m$. Moreover, because $N,N'\in\Sigma^+(P_m)\cap\Sigma^+(K_1)$ share the same feet $q_{P_m}(N)=q_{K_1}(N)$ and $q_{P_m}(N')=q_{K_1}(N')$ on $P_0$, the foot-matching homeomorphism $\Phi_m=q_{P_m}^{-1}\circ q_{K_1}$ fixes $N$ and $N'$. Letting $m\to\infty$ via Lemma~\ref{lem:conv}(2) gives $\tilde d_{K_1}(N,N')=\lim_{m\to\infty}\tilde d_{P_m}(N,N')=d_{S^2_{p_0}}(N,N')$. Hence $\widetilde{E}_0$ embeds isometrically into $(\widetilde{S_g},\tilde d)$.

Every extreme point of the exposed face $E_0$ is an extreme point of $\mathcal{B}_1^*$, hence by Straszewicz's theorem~\cite[Theorem~18.6]{Roc70} is a limit of exposed points of $\mathcal{B}_1^*$. Since $E_0\subset\partial^+\mathcal{B}_1^*$ and $\partial^+\mathcal{B}_1^*$ is open in $\partial\mathcal{B}_1^*$, the approximating exposed points lie in $\partial^+\mathcal{B}_1^*$, hence in $\Psi_1(\supp(\mu_d))$ by Step~3. Because $\supp(\mu_d)$ is closed, $\Psi_1^{-1}(\ext(E_0))\subset\supp(\mu_d)$. By Carath\'eodory's theorem on the planar convex set $E_0$, the point $x$ lies in a spherical triangle (or segment, or point) $\Delta_1=(a,b,c)\subset\widetilde{E}_0$ with vertices $a,b,c\in\supp(\mu_d)$ and weights $\lambda_a,\lambda_b,\lambda_c\ge 0$ such that $N_{\pi_1(x)}=\lambda_a N_{\pi_1(a)}+\lambda_b N_{\pi_1(b)}+\lambda_c N_{\pi_1(c)}$ in $p_0^\perp$. Taking $\langle\cdot,n_0\rangle$ yields
\[
u_1(x) = \lambda_a u_1(a) + \lambda_b u_1(b) + \lambda_c u_1(c).
\]

It remains to verify $1$-dimensional spherical convexity of $u_2$ along minimizing geodesics of length less than $\pi$ in $(\widetilde{S_g},\tilde d)$. Let $\gamma\colon[0,L]\to(\widetilde{S_g},\tilde d)$ be any minimizing geodesic of length $L<\pi$. Approximate $K_2$ by inscribed convex Fuchsian polyhedra $P_{2,m}\subset K_2$ as above, with foot-matching homeomorphisms $\Phi_{2,m}:=q_{P_{2,m}}^{-1}\circ q_{K_2}$, so $\tilde d_{2,m}^{\mathrm{pull}}\to\tilde d$ uniformly on compact sets and $u_{2,m}\circ\Phi_{2,m}\to u_2$ uniformly by Lemma~\ref{lem:conv}. For large $m$, $L_m:=\tilde d_{2,m}^{\mathrm{pull}}(\gamma(0),\gamma(L))<\pi$, and there is a unique minimizing $\tilde d_{2,m}^{\mathrm{pull}}$-geodesic $\gamma_m\colon[0,L_m]\to\widetilde{S_g}$ from $\gamma(0)$ to $\gamma(L)$. Then $\tilde\gamma_m:=\Phi_{2,m}\circ\gamma_m\colon[0,L_m]\to(\Sigma^+(P_{2,m}),\tilde d_{2,m})$ is a minimizing $\tilde d_{2,m}$-geodesic, and $f_m(t):=u_{2,m}(\Phi_{2,m}(\gamma_m(t)))=\langle\tilde\gamma_m(t),n_0\rangle$ is piecewise smooth on $[0,L_m]$. On each open subinterval inside a dual face $v^\perp\cap\dS^3$ or along a dual edge $v_1^\perp\cap v_2^\perp\cap\dS^3$, $\tilde\gamma_m$ is a unit-speed great circle in $\dS^3$, so $\tilde\gamma_m''+\tilde\gamma_m=0$ and hence $f_m''+f_m=0$. The compact segment $\tilde\gamma_m((0,L_m))$ has only finitely many transverse dual-edge crossings and cone-point passages, and we show that $f_m'(t_0^+)-f_m'(t_0^-)>0$ at each such time $t_0\in(0,L_m)$.

Suppose $\tilde\gamma_m$ crosses a dual edge $e^*$ transversely at $t_0$. Let $e=[v_1,v_2]\subset\partial^+P_{2,m}$ be the primal edge of length $\ell>0$ dual to $e^*$ (so $\langle v_1,v_2\rangle=-\cosh\ell$), and let $T\in\tilde\gamma_m(t_0)^\perp\cap v_1^\perp\cap v_2^\perp$ be a unit tangent vector to $e^*$. The unit normals to $e^*$ pointing into the dual faces $v_1^\perp\cap\dS^3$ and $v_2^\perp\cap\dS^3$ are $n_1=(\cosh(\ell)\,v_1-v_2)/\sinh\ell$ and $n_2=(\cosh(\ell)\,v_2-v_1)/\sinh\ell$, characterized by $\langle v_1,n_1\rangle=0$, $\langle v_2,n_1\rangle=-\sinh\ell<0$, and symmetrically for $n_2$. Crossing from $v_1^\perp$ to $v_2^\perp$ at angle $\alpha\in(0,\pi)$ gives $\dot{\tilde\gamma}_m(t_0^-)=\cos(\alpha)\,T-\sin(\alpha)\,n_1$ and $\dot{\tilde\gamma}_m(t_0^+)=\cos(\alpha)\,T+\sin(\alpha)\,n_2$, hence $\dot{\tilde\gamma}_m(t_0^+)-\dot{\tilde\gamma}_m(t_0^-)=\sin(\alpha)(n_1+n_2)=\sin(\alpha)\tanh(\ell/2)(v_1+v_2)$. Taking $\langle\cdot,n_0\rangle$ yields
\[
f_m'(t_0^+)-f_m'(t_0^-) = \sin(\alpha)\tanh\!\left(\frac{\ell}{2}\right)\bigl(\sinh h(v_1)+\sinh h(v_2)\bigr) > 0,
\]
which also agrees with~\eqref{eq:normal-jump} in Section~\ref{sec:var-bricks}.

Suppose instead that $\tilde\gamma_m$ passes through a cone point $i$ ($\theta_i>2\pi$) at $t_0$. Let $N_i=\tilde\gamma_m(t_0)\in\Sigma^+(P_{2,m})$ be dual to the $2$-dimensional convex polygon face $F_i=P_{2,m}\cap\Pi_i\subset\partial^+P_{2,m}$ in the hyperbolic plane $\Pi_i:=N_i^\perp\cap\Hy^3$, where $\Area_{\Hy^2}(F_i)>0$. Write $\dot{\tilde\gamma}_m(t_0^-)=-U_-$ and $\dot{\tilde\gamma}_m(t_0^+)=+U_+$, where $U_\pm\in N_i^\perp$ ($\langle U_\pm,U_\pm\rangle=1$) are the unit tangent vectors pointing away from $N_i$ along the outgoing and incoming arcs $\tilde\gamma_m(t_0\pm s)=\cos(s)\,N_i+\sin(s)\,U_\pm$ for small $s>0$. Because $\tilde\gamma_m(t_0\pm s)$ supports $P_{2,m}$ at a vertex $v_\pm\in\partial F_i$, we have $\langle x,U_\pm\rangle\le 0$ for all $x\in F_i$ with equality at $v_\pm$, so $L_\pm:=U_\pm^\perp\cap\Pi_i$ are supporting geodesics of $F_i$ in $\Pi_i$ with outward unit normals $U_\pm$. We claim that $L_-\cap L_+=\emptyset$. If $L_-=L_+$, then $U_-=U_+$ gives link angle $0<\pi$, while $U_-=-U_+$ forces $F_i\subset L_+$, contradicting $\Area_{\Hy^2}(F_i)>0$. If instead $L_-$ and $L_+$ intersect transversely at $q\in\Pi_i$, forming a wedge $W_q\supset F_i$ of angle $\beta\in(0,\pi)$, let $v_\pm'\in L_\pm\cap\partial F_i$ be the points closest to $q$. Either $q=v_-'=v_+'\in\partial F_i$, giving link distance $\pi-\beta<\pi$ between $U_-$ and $U_+$, or $q\notin F_i$, in which case hyperbolic Gauss--Bonnet on the simple polygon $Q\subset W_q\setminus\Int(F_i)$ bounded by $[q,v_-']$, $[q,v_+']$, and the $q$-facing arc of $\partial F_i$ gives link distance $\pi-\beta-\Area_{\Hy^2}(Q)<\pi$ on the $q$-facing side. Both cases contradict the fact that the minimizing geodesic $\tilde\gamma_m$ makes both angles at least $\pi$ at $N_i$. Hence $L_-$ and $L_+$ are disjoint (ultraparallel or asymptotic) in $\Pi_i$ with $F_i$ between them, so $\langle U_-,U_+\rangle\le -1$. Setting $W:=U_++U_-\in N_i^\perp$, we have $W\ne 0$ (as $L_-\ne L_+$), $\langle W,W\rangle=2+2\langle U_-,U_+\rangle\le 0$, and $\langle x,W\rangle<0$ for every $x\in\Int(F_i)\subset\Hy^3$. Thus $W$ is nonzero and future-directed causal (timelike or null), so $\langle W,p\rangle<0$ for every $p\in\Hy^3$. In particular, for the foot $p_i=\sinh(h_i)\,n_0+\cosh(h_i)\,q_i\in\Pi_i$ of $P_0$ on $\Pi_i$, whether or not $p_i\in F_i$, we have $n_0=\cosh(h_i)\,N_i-\sinh(h_i)\,p_i$ with $h_i\ge\eps/2>0$, so
\[
f_m'(t_0^+)-f_m'(t_0^-) = \langle W,n_0\rangle = -\sinh(h_i)\langle W,p_i\rangle > 0.
\]

Therefore $f_m''+f_m\ge 0$ distributionally on $(0,L_m)$. Integrating against the nonnegative spherical Green's function $G_{L_m}(t,s):=\frac{\sin(\min(t,s))\sin(L_m-\max(t,s))}{\sin L_m}$ on $[0,L_m]$ gives
\[
f_m(t) \le \frac{\sin(L_m-t)}{\sin L_m}\,f_m(0) + \frac{\sin t}{\sin L_m}\,f_m(L_m).
\]
By Arzel\`a--Ascoli and uniqueness of minimizing geodesics of length less than $\pi$ in globally $\CAT(1)$ $(\widetilde{S_g},\tilde d)$, we have $\gamma_m\to\gamma$ uniformly; passing to $m\to\infty$ gives the same $1$-dimensional spherical convexity inequality for $u_2$ along $\gamma$.

Now consider $x\in\Delta_1=(a,b,c)\subset\widetilde{E}_0$. If $x$ lies on an edge or equals a vertex, the $1$-dimensional inequality applies directly. Otherwise, shoot the spherical geodesic ray in $\Delta_1\subset S^2_{p_0}$ from $a$ through $x$, meeting the opposite side $[b,c]$ at $y\in[b,c]$. Since $\widetilde{E}_0$ embeds isometrically into $(\widetilde{S_g},\tilde d)$ with diameter less than $\pi$, both $[b,c]$ and $[a,y]$ are minimizing $\tilde d$-geodesics of length less than $\pi$. Writing $N_y=\mu N_b+\nu N_c$ ($\mu,\nu>0$) and $N_x=\alpha N_a+\beta N_y$ ($\alpha,\beta>0$), linear independence gives $\lambda_a=\alpha$, $\lambda_b=\beta\mu$, and $\lambda_c=\beta\nu$. Applying the $1$-dimensional spherical convexity of $u_2$ first on $[a,y]$ and then on $[b,c]$ yields
\[
u_2(x) \le \alpha u_2(a)+\beta u_2(y) \le \alpha u_2(a)+\beta\bigl(\mu u_2(b)+\nu u_2(c)\bigr) = \lambda_a u_2(a)+\lambda_b u_2(b)+\lambda_c u_2(c) = u_1(x),
\]
since $u_2=u_1$ at $a,b,c\in\supp(\mu_d)$. Swapping the roles of $K_1$ and $K_2$ gives $u_1(x)\le u_2(x)$, so $u_1\equiv u_2$ and hence $h_1\equiv h_2$ on $S_g$.
\end{proof}
\section{Generalized Fuchsian Dual Cone-Manifolds and Proof of Theorem~2}\label{sec:var}

\subsection{Hyperbolic bricks and the domain \texorpdfstring{$\mathcal{U}(d)$}{U(d)}}\label{sec:var-bricks}
Let $d\in D_c(V)$ be a concave large spherical cone-metric on $S_g$ ($g\ge 2$) with cone angles $\theta_i=2\pi+A^*_i\ge 2\pi$ ($A^*_i\ge 0$) at $i\in V$ and $\sysc(d)>2\pi$. By~\cite[Lemma~2.4]{Pro25} and~\cite[Lemmas~2.10 and~2.11]{FI11}, $(S_g,d)$ admits at least one (and at most finitely many) geodesic triangulations $\mathcal{T}$ with vertex set $V$ and all edge lengths $\alpha_e\in(0,\pi)$.

Fix a height vector $h=(h_i)_{i\in V}\in(0,\infty)^V$ and set $u_i:=\cosh h_i\in(1,\infty)$. Let $\Delta=(1,2,3)$ be a triangle of $\mathcal{T}$ with side lengths $\alpha_{12},\alpha_{23},\alpha_{31}\in(0,\pi)$ and angles $\gamma_{123},\gamma_{231},\gamma_{312}\in(0,\pi)$. Develop $\Delta$ to a non-degenerate spherical triangle with linearly independent unit vectors $w_1,w_2,w_3\in S^2\subset\R^3$ satisfying $w_i\cdot w_j=\cos\alpha_{ij}$. To construct the associated hyperbolic brick $B_{123}$ in $\R^{1,3}$, place the primal corner vertex at $v=(1,0,0,0)\in\Hy^3$ and the three outward face unit normals at $N_i=(0,w_i)\in\dS^3$, defining co-oriented hyperbolic planes $L_i=N_i^\perp\cap\Hy^3$ meeting at $v$ with exterior dihedral angles $\alpha_{ij}$ (interior dihedral angles $\pi-\alpha_{ij}$). The base plane $P_0\subset\Hy^3$ has upward unit normal $n_0=(c_0,c_{\mathrm{vec}})\in\dS^3$ uniquely determined by $\langle N_i,n_0\rangle=\cosh h_i=u_i$:
\[
w_i\cdot c_{\mathrm{vec}} = u_i \quad (i=1,2,3), \qquad c_0 = -\sqrt{\|c_{\mathrm{vec}}\|^2-1}.
\]

Since $\|w_i\|=1$ and $u_i>1$, Cauchy--Schwarz gives $\|c_{\mathrm{vec}}\|\ge\max_i u_i>1$, so $\|c_{\mathrm{vec}}\|^2-1\ge\max_i\sinh^2 h_i>0$ and $c_0$ is real and strictly negative for every $h\in(0,\infty)^3$; in particular, the primal vertex $v$ always lies in $\Hy^3$ and never becomes ideal or hyperideal. The height of the primal vertex $v$ above $P_0$ satisfies
\[
\sinh h(v) = \langle v,n_0\rangle = -c_0 = \sqrt{\|c_{\mathrm{vec}}\|^2-1} \ge \max_{i\in\{1,2,3\}}\sinh h_i > 0.
\]

Write $N_i=\cosh(h_i)\,n_0+\sinh(h_i)\,q_i$, where $q_i\in P_0=n_0^\perp\cap\Hy^3$ is the foot of the common perpendicular $q_i p_i$ of length $h_i$ between $P_0$ and $L_i$, with $p_i=\sinh(h_i)\,n_0+\cosh(h_i)\,q_i\in L_i$. Taking $\langle N_1,N_2\rangle=\cos\alpha_{12}$ yields the base distance $a_{12}:=d_{P_0}(q_1,q_2)$:
\[
\cosh a_{12} = \frac{\cosh h_1\cosh h_2-\cos\alpha_{12}}{\sinh h_1\sinh h_2} = 1 + \frac{\cosh(h_1-h_2)-\cos\alpha_{12}}{\sinh h_1\sinh h_2} > 1,
\]
so $a_{12}>0$. Moreover, since $c_0<0$ and $N_1,N_2,N_3$ span $\{x_0=0\}$, the feet $q_1,q_2,q_3$ are always linearly independent in $n_0^\perp$ and bound a non-degenerate hyperbolic base triangle $\triangle q_1 q_2 q_3\subset P_0$. The totally geodesic plane $H_{12}:=\Span(N_1,N_2,n_0)\cap\Hy^3$ is simultaneously orthogonal to $L_1$, $L_2$, $P_0$, and the edge line $\ell_{12}=L_1\cap L_2=\Span(v,(0,u_{12}))\cap\Hy^3$, where $u_{12}=\pm(w_1\times w_2)/\|w_1\times w_2\|$ is oriented so that $u_{12}\cdot w_3<0$, pointing from $v$ into the interior half-space $H^-_{L_3}$ along the primal brick edge away from $v$. The Lorentzian squared norm of the projection of $n_0$ onto $\Span(v,(0,u_{12}))$ is $-R_{12}^2$, where
\[
R_{12}^2 := \frac{u_1^2+u_2^2-2\cos\alpha_{12}\,u_1 u_2-\sin^2\alpha_{12}}{\sin^2\alpha_{12}} = \frac{(u_1-u_2\cos\alpha_{12})^2+\sin^2\alpha_{12}(u_2^2-1)}{\sin^2\alpha_{12}} > 0.
\]
Hence $\ell_{12}$ is ultraparallel to $P_0$ at height $h_e=\arcsinh(R_{12})>0$, with closest point $p_{12}=\frac{1}{R_{12}}(-c_0,-(c_{\mathrm{vec}}\cdot u_{12})u_{12})\in\ell_{12}$ and foot $q_{12}$ lying on the geodesic line $q_1 q_2\subset P_0$, though not necessarily on the segment $[q_1,q_2]$ when $h_{12}<0$ or $h_{21}<0$.

The outward unit normal to $\ell_{12}$ inside $L_1$ is $m_{12}=(N_2-\cos\alpha_{12}\,N_1)/\sin\alpha_{12}$, which gives the signed hyperbolic distance $h_{12}$ from $p_1$ to $p_{12}$ along $L_1$ and the signed distance $h_{123}$ from $p_{12}$ to $v$ along $\ell_{12}$:
\begin{align*}
\sinh h_{12} &= -\langle p_1,m_{12}\rangle = \frac{\cosh h_2-\cos\alpha_{12}\cosh h_1}{\sin\alpha_{12}\sinh h_1}, &
\cosh h_{12} &= \frac{R_{12}}{\sinh h_1}, \\
\sinh h_1\cosh h_{12} &= \sinh h_2\cosh h_{21} = R_{12}, &
\sinh h_{123} &= -\frac{c_{\mathrm{vec}}\cdot u_{12}}{R_{12}}, \\
\cosh h_{123} &= -\frac{c_0}{R_{12}}, &
\tanh h_{123} &= \frac{c_{\mathrm{vec}}\cdot u_{12}}{c_0}.
\end{align*}

On $\cone(\Delta)\subset\R^3$, the linear function $u(x):=c_{\mathrm{vec}}\cdot x$ takes values $u_i=\cosh h_i>1$ at $w_i$. Gluing the bricks $B_{ijk}$ across the vertical right-angled pentagons $H_{ij}$ produces a convex \emph{Fuchsian dual cone-manifold} $P=P(d,V,h)$ if and only if every primal edge length $\ell_{12}:=h_{123}+h_{124}$ is non-negative across each edge $e=(12)$ separating $\Delta_3=(123)$ and $\Delta_4=(124)$. Since $u_{12}^{(3)}=-u_{12}^{(4)}$ points from $\Delta_3$ into $\Delta_4$, the jump in normal derivative of $u$ across $\cone(e)$ satisfies
\begin{equation}\label{eq:normal-jump}
\left[\frac{\partial u}{\partial n_e}\right] := \bigl(c^{(4)}-c^{(3)}\bigr)\cdot u_{12}^{(3)} = R_{12}(\sinh h_{123}+\sinh h_{124}) = 2R_{12}\sinh\!\left(\frac{\ell_{12}}{2}\right)\cosh\!\left(\frac{h_{123}-h_{124}}{2}\right),
\end{equation}
so $\ell_{12}\ge 0$ if and only if $u$ is convex across $\cone(e)$, with strict convexity if and only if $\ell_{12}>0$. We say $\mathcal{T}$ is \emph{compatible} with $h$ if $\ell_e\ge 0$ for all $e\in E(\mathcal{T})$, and denote by $\mathcal{H}(d)\subset(0,\infty)^V$ the set of all $h$ admitting a compatible geodesic triangulation $\mathcal{T}$, and by $\mathcal{U}(d):=\cosh(\mathcal{H}(d))\subset(1,\infty)^V$ its image under $u_i=\cosh h_i$. Deleting all flat edges ($\ell_e=0$) from a compatible triangulation $\mathcal{T}$ yields the canonical \emph{dual cellulation} $\mathcal{R}(P)$ whose faces are convex spherical polygons; a vertex $i\in V$ is \emph{obstructive} if some face of $\mathcal{R}(P)$ has angle at least $\pi$ at $i$.

\begin{proposition}\label{prop:U-poly}
Let $d\in D_c(V)$. The map $h\mapsto u=\cosh h$ sends $\mathcal{H}(d)$ diffeomorphically onto the full-dimensional convex polyhedron (with boundary faces $\{u_i=1\}$ removed)
\[
\mathcal{U}(d) = \Bigl\{u\in(1,\infty)^V : u_i\le\widetilde{u}_{jkl}(i) \text{ for every developed spherical quadrilateral } ikjl \text{ without}
\]
\[
\text{interior cone points in } (S_g,d) \text{ contained in an open hemisphere with } \angle_i\ge\pi\Bigr\},
\]
cut out by finitely many linear inequalities. Here $\widetilde{u}_{jkl}$ is the linear function on $\cone(ikjl)$ agreeing with $u$ at $w_j,w_k,w_l$, and $i,k,j,l$ are vertices in the universal cover $(\widetilde{S_g},\tilde d)$ whose projections to $V\subset S_g$ need not be distinct, as occurs for loop edges when $|V|=1$. Moreover, $h\in\Int\mathcal{H}(d)$ if and only if $P(d,V,h)$ has no obstructive vertices, and radial scaling $u_i(t)=e^t u_i$ ($\dot h_i=\coth h_i$) preserves $\mathcal{U}(d)$ and $\mathcal{R}(P)$ whenever $e^t u_i>1$.
\end{proposition}

\begin{proof}
Since $(\widetilde{S_g},\tilde d)$ is globally $\CAT(1)$, there are only finitely many geodesic segments of length less than $\pi$ between vertices in $V$ without interior cone points (up to deck transformations, as in~\cite[Lemma~2.10]{FI11}), and hence only finitely many open-hemisphere spherical quadrilaterals $ikjl$ without interior cone points. We follow~\cite[Definition~4.14 and Propositions~4.8, 4.12, 4.15, and~4.17]{FI11}, replacing $e^{h_i}$ by $u_i=\cosh h_i$. To prove necessity of $u_i\le\widetilde{u}_{jkl}(i)$ on a non-convex quadrilateral $ikjl=\triangle ijk\cup\triangle ijl$, note that $\angle_i=\gamma_1+\gamma_2\ge\pi$ with $\gamma_1=\angle(k,i,j)\in(0,\pi)$ and $\gamma_2=\angle(j,i,l)\in(0,\pi)$. Extending the great-circle arc $[w_k,w_i]$ past $w_i$ enters $\triangle ijl$ at angle $\pi-\gamma_1\le\gamma_2$ and meets $[w_j,w_l]$ at a point $x_*\in[w_j,w_l]$. Applying $1$-dimensional spherical convexity of the piecewise-linear $1$-homogeneous support function $u$ on $\cone(S_g,d)$ first on $[w_k,x_*]\subset ikjl$ (at $w_i$) and then on $[w_j,w_l]\subset\triangle ijl$ (at $x_*$) gives $u_i\le\widetilde{u}_{jkl}(i)$.

Conversely, let $u\in\mathcal{U}(d)$ and start with any geodesic triangulation $\mathcal{T}_0$ of $(S_g,d)$ with all edge lengths less than $\pi$. For any edge $e=ij$ separating triangles $\triangle ijk$ and $\triangle ijl$, develop $ikjl$ to unit vectors $w_i,w_j,w_k,w_l\in S^2$ and write the unique (up to scaling) linear relation
\[
\alpha w_i + \beta w_j = \gamma w_k + \delta w_l \qquad (\gamma,\delta>0),
\]
where $\gamma,\delta>0$ because $w_k$ and $w_l$ lie on opposite sides of $\Span(w_i,w_j)$. Edge $ij$ is good, meaning $\ell_{ij}\ge 0$ or equivalently that $u$ is convex across $\cone(ij)$, if and only if $\alpha u_i+\beta u_j\le\gamma u_k+\delta u_l$. Consider the signs of $\alpha$ and $\beta$. If $\alpha>0$ and $\beta>0$, then the intersection ray $x_*=\alpha w_i+\beta w_j=\gamma w_k+\delta w_l$ lies inside both $\cone(ij)$ and $\cone(kl)$, so $ikjl$ is strictly convex with interior diagonal $kl$ of length less than $\pi$. If $ij$ is bad, so that $\alpha u_i+\beta u_j>\gamma u_k+\delta u_l$, flipping $ij\mapsto kl$ replaces $u_{\mathrm{old}}(x_*)=\alpha u_i+\beta u_j$ by $u_{\mathrm{new}}(x_*)=\gamma u_k+\delta u_l<u_{\mathrm{old}}(x_*)$, strictly decreasing the piecewise-linear function $u$ pointwise on $\cone(S_g,d)$. If $\alpha\le 0$ and $\beta\le 0$, then $u>0$ immediately gives $\alpha u_i+\beta u_j\le 0<\gamma u_k+\delta u_l$, so $ij$ is already good. In the remaining case $\alpha>0$ and $\beta\le 0$, or symmetrically $\alpha\le 0$ and $\beta>0$, the vectors $w_j,w_k,w_l$ are linearly independent; otherwise $\dim\Span(w_j,w_k,w_l)\le 2$ and $\alpha>0$ would force $w_i\in\Span(w_j,w_k,w_l)$, contradicting the linear independence of $w_i,w_j,w_k$. Let $n\in\R^3$ be the unique vector with $n\cdot w_j=n\cdot w_k=n\cdot w_l=1$, and write $w_i=\lambda_j w_j+\lambda_k w_k+\lambda_l w_l$ with $\lambda_j=-\beta/\alpha\ge 0$ and $\lambda_k=\gamma/\alpha>0$, $\lambda_l=\delta/\alpha>0$. Because $w_k,w_l$ are non-collinear in $\{x\cdot n>0\}$, we have $n\cdot w_i=\lambda_j+\lambda_k+\lambda_l>\|w_i\|=1>0$. Hence $w_i,w_j,w_k,w_l$ lie in the open hemisphere $\{x\cdot n>0\}$ with $w_i$ in the spherical convex hull of $w_j,w_k,w_l$, so $\angle_i\ge\pi$. Thus $ikjl$ is an open-hemisphere spherical quadrilateral without interior cone points and with $\angle_i\ge\pi$, and the defining inequality $u_i\le\widetilde{u}_{jkl}(i)=\lambda_j u_j+\lambda_k u_k+\lambda_l u_l$ of $\mathcal{U}(d)$ yields $\alpha u_i+\beta u_j\le\gamma u_k+\delta u_l$, so $ij$ is already good.

Because $(S_g,d)$ has only finitely many geodesic triangulations~\cite[Lemma~2.10]{FI11} and every flip strictly decreases $u$ pointwise, no triangulation repeats and the flip algorithm terminates at a compatible triangulation for $u$. For any constant height $u_i\equiv u_0>1$, every defining inequality satisfies $\widetilde{u}_{jkl}(i)=(\lambda_j+\lambda_k+\lambda_l)u_0>u_0$, so $\Int\mathcal{U}(d)\ne\emptyset$ is full-dimensional. The characterization of $\Int\mathcal{H}(d)$ by absence of obstructive vertices follows as in~\cite[Lemma~4.20]{FI11}, and homogeneity of the linear inequalities yields invariance under $u_i\mapsto e^t u_i$.
\end{proof}

\subsection{The Hessian and the Schl\"afli functional}\label{sec:var-hess}
In the top face $L_1\cong\Hy^2$ of a brick $B_{123}$, the $2$-corner $(p_1,p_{12},v,p_{13})$ is a compact hyperbolic kite with right angles at $p_{12},p_{13}$, fixed angle $\pi-\gamma_{123}$ at $v$, signed legs $h_{12},h_{13}$ from $p_1$, signed legs $h_{123},h_{132}$ from $v$, and vertical dihedral angle $\omega_{123}$ at $p_1$. For each vertex $i\in V$, let $\omega_i:=\sum_{\Delta\ni i}\omega_{ijk}$ be the cone angle around the vertical edge $q_i p_i$, which coincides with the cone angle at $q_i$ on the base hyperbolic cone-surface $P_0$, and define the vertical cone curvature
\[
\kappa_i := 2\pi - \omega_i.
\]
By hyperbolic Gauss--Bonnet on the hyperbolic cone-polygon face $F_i$ around $p_i$, whose exterior angles sum to $\theta_i=2\pi+A^*_i$, we have $\kappa_i=\Area_{\Hy^2}(F_i)-A^*_i$ whenever $F_i$ is embedded, and on the base surface $P_0$ Gauss--Bonnet gives $\sum_{i\in V}\kappa_i=\Area_{\Hy^2}(P_0)-4\pi(g-1)$.

\begin{proposition}\label{prop:hess}
Let $d\in D_c(V)$ and $h\in\mathcal{H}(d)$ with compatible triangulation $\mathcal{T}$. For each edge $e=(ij)\in E(\mathcal{T})$ separating triangles $(ijk)$ and $(ijl)$, define the edge weight
\[
w_e := \frac{\tanh h_{ijk}+\tanh h_{ijl}}{\sin\alpha_e\cosh h_{ij}\cosh h_{ji}} = \frac{\sinh\ell_e}{\sin\alpha_e\cosh h_{ij}\cosh h_{ji}\cosh h_{ijk}\cosh h_{ijl}} \ge 0,
\]
so that $w_e>0$ if and only if $\ell_e>0$, and $w_e=0$ if and only if $\ell_e=0$. Then the Hessian matrix $M_{ij}:=\frac{\partial\kappa_i}{\partial h_j}$ is symmetric and given by:
\begin{align*}
M_{ij} &= \sum_{e=(ij)} w_e \ge 0 \qquad (i\ne j), \\
M_{ii} &= -\sum_{\substack{e\ni i \\ \text{non-loop}}} \cosh(a_e)\,w_e - 2\sum_{\substack{e=(ii) \\ \text{loop}}} (\cosh a_e - 1)\,w_e \le 0.
\end{align*}
Consequently, for every $x\in\R^V$,
\[
x^T M x = -\sum_{e=(ij)\in E(\mathcal{T})} w_e\Bigl[(x_i-x_j)^2 + (\cosh a_e - 1)(x_i^2+x_j^2)\Bigr] \le 0,
\]
and the row sums satisfy $\sum_{j\in V} M_{ij} = -\sum_{e\ni i,\ \text{non-loop}}(\cosh a_e-1)\,w_e - 2\sum_{e=(ii),\ \text{loop}}(\cosh a_e-1)\,w_e\le 0$. Since $\cosh a_e-1>0$ globally on $(0,\infty)^V$, $M$ is negative semidefinite on all of $\mathcal{H}(d)$ and strictly negative definite at $h$ if and only if no vertex $i\in V$ is isolated in the strict-edge graph $\{\ell_e>0\}$. In particular, $M$ is strictly negative definite at every $h\in\Int\mathcal{H}(d)$, and when $d\in D_{sc}(V)$ it is also strictly negative definite at every $h\in\mathcal{H}(d)$ with $\kappa_i\ge 0$ for all $i\in V$.
\end{proposition}

\begin{proof}
Place $L_1\cong\Hy^2\subset\R^{1,2}$ with $p_1=(1,0,0)$ and outward edge normals $m_{12}=(\sinh h_{12},\cosh h_{12},0)$ and
\[
m_{13} = \bigl(\sinh h_{13},\,\cosh h_{13}\cos\omega_{123},\,\cosh h_{13}\sin\omega_{123}\bigr).
\]
From $\langle m_{12},m_{13}\rangle=\cos\gamma_{123}$ we obtain
\[
\cos\omega_{123} = \frac{\sinh h_{12}\sinh h_{13}+\cos\gamma_{123}}{\cosh h_{12}\cosh h_{13}}.
\]
Writing $v=\cosh(h_{123})\,p_{12}+\sinh(h_{123})\,(0,0,1)$ with $p_{12}=(\cosh h_{12},\sinh h_{12},0)$ and solving $\langle v,m_{13}\rangle=0$ yields
\[
\tanh h_{123} = \frac{\sinh h_{13}-\sinh h_{12}\cos\gamma_{123}}{\cosh h_{12}\cosh h_{13}\sin\omega_{123}}.
\]
Differentiating $\cos\omega_{123}$ with respect to $h_{12}$ at fixed $h_{13},\gamma_{123}$ gives the kite derivative (cf.~\cite[Lemma~A.1]{FI11}):
\[
\frac{\partial\omega_{123}}{\partial h_{12}} = -\frac{\sinh h_{13}-\sinh h_{12}\cos\gamma_{123}}{\cosh^2 h_{12}\cosh h_{13}\sin\omega_{123}} = -\frac{\tanh h_{123}}{\cosh h_{12}}, \qquad
\frac{\partial\omega_{123}}{\partial h_{13}} = -\frac{\tanh h_{132}}{\cosh h_{13}}.
\]
Next, differentiating the formula for $\sinh h_{12}$ and using the identities $\sinh h_1\cosh h_{12}=\sinh h_2\cosh h_{21}=R_{12}$ and $\cosh a_{12}=\frac{\cosh h_1\cosh h_2-\cos\alpha_{12}}{\sinh h_1\sinh h_2}$ yields
\begin{align*}
\frac{\partial h_{12}}{\partial h_2} &= \frac{\sinh h_2}{\sin\alpha_{12}\sinh h_1\cosh h_{12}} = \frac{1}{\sin\alpha_{12}\cosh h_{21}}, \\
\frac{\partial h_{12}}{\partial h_1} &= \frac{\cos\alpha_{12}-\cosh h_1\cosh h_2}{\sin\alpha_{12}\sinh^2 h_1\cosh h_{12}} = -\frac{\cosh a_{12}\sinh h_2}{\sin\alpha_{12}\sinh h_1\cosh h_{12}} = -\frac{\cosh a_{12}}{\sin\alpha_{12}\cosh h_{21}}.
\end{align*}
Summing $\kappa_i=2\pi-\sum_{\Delta\ni i}\omega_{ijk}$ over both bricks $(ijk)$ and $(ijl)$ incident to each edge $e=(ij)$, we find that for a non-loop edge $e=(ij)$ ($i\ne j$), $\frac{\partial\kappa_i}{\partial h_j}$ receives $(-\frac{\partial\omega_{ijk}}{\partial h_{ij}}-\frac{\partial\omega_{ijl}}{\partial h_{ij}})\frac{\partial h_{ij}}{\partial h_j}=+w_e$, while $\frac{\partial\kappa_i}{\partial h_i}$ receives $-\cosh(a_e)\,w_e$. For a loop edge $e=(ii)$, both endpoints lie at vertex $i$ ($dh_1=dh_2=dh_i$), so $\kappa_i$ receives both $(-\omega_{123}-\omega_{124})$ (via $h_{12}$) and $(-\omega_{213}-\omega_{214})$ (via $h_{21}$); differentiating with respect to both $h_1$ and $h_2$ yields $(-\cosh a_e+1)\,w_e$ from each endpoint, for a total contribution of $-2(\cosh a_e-1)\,w_e$ to $M_{ii}$.

Expanding $x^T M x=\sum_i M_{ii} x_i^2+\sum_{i\ne j} M_{ij} x_i x_j$ gives the displayed quadratic form, since at $j=i$ the bracket evaluates to $2(\cosh a_e-1)x_i^2$ and matches the loop-edge factor. Since $a_e>0$, we have $\cosh a_e-1>0$ globally, so $x^T M x=0$ if and only if $x_i=x_j=0$ for every strict edge $e=(ij)$; hence $M$ is strictly negative definite if and only if no vertex is isolated in the strict-edge graph. At any $h\in\Int\mathcal{H}(d)$, every face of $\mathcal{R}(P)$ is a strictly convex spherical polygon with all angles less than $\pi$~\cite[Lemma~4.20]{FI11}, so the strict-edge graph is connected and has no isolated vertices. This holds even when $|V|=1$: if all edges incident to $i$ were flat, all triangles around $i$ would merge into a single face of $\mathcal{R}(P)$ with angle $\theta_i\ge 2\pi>\pi$, making $i$ obstructive and contradicting $h\in\Int\mathcal{H}(d)$. Finally, if $d\in D_{sc}(V)$ and $\kappa_i\ge 0$ for all $i\in V$, Lemma~\ref{lem:non-obs} below implies $h\in\Int\mathcal{H}(d)$, so $M$ is strictly negative definite there as well.
\end{proof}

\begin{proposition}\label{prop:schlafli}
Set $\mathcal{H}(D_c(V)):=\{(d,h):d\in D_c(V),\ h\in\mathcal{H}(d)\}$, and define the hyperbolic Schl\"afli functional on generalized Fuchsian dual cone-manifolds $P=P(d,V,h)$ by
\[
F(d,h) := \sum_{i\in V} h_i\kappa_i - 2\Vol(P).
\]
Then $F\in C^1(\mathcal{H}(D_c(V)))$ with total differential
\[
dF = \sum_{i\in V} \kappa_i\,dh_i - \sum_{e\in E(\mathcal{T})} \ell_e\,d\alpha_e,
\]
and for each fixed $d\in D_c(V)$, $F(d,\cdot)\in C^2(\mathcal{H}(d))$ across weighted-Delaunay edge flips with $\Hess_h F(d,h)=M(d,h)$.
\end{proposition}

\begin{proof}
Each compact brick $B_{ijk}$ has $7$ faces: the bottom triangle $\triangle q_i q_j q_k\subset P_0$, three vertical pentagons $H_{ij},H_{jk},H_{ki}$, and three top kites on $L_i,L_j,L_k$. Among its $15$ edges, the $6$ bottom-side edges and $6$ side-top edges all have constant dihedral angle $\pi/2$ ($d\theta=0$). The $3$ vertical edges have lengths $h_i,h_j,h_k$ and interior dihedral angles $\omega_{ijk},\omega_{jik},\omega_{kij}$, while the $3$ primal half-edges have signed lengths $h_{ijk},h_{jki},h_{kij}$ and interior dihedral angles $\pi-\alpha_{ij},\pi-\alpha_{jk},\pi-\alpha_{ki}$. When some signed lengths $h_{ij}$ or $h_{ijk}$ are negative, $B_{ijk}$ is an algebraic signed union of $6$ signed hyperbolic orthoschemes whose Schl\"afli formula holds by real-analytic continuation from the embedded regime $h_{ij},h_{ijk}>0$. Applying the hyperbolic Schl\"afli formula $2\,d\Vol(B_{ijk})=-\sum\ell\,d\theta_{\mathrm{int}}$ and summing over all bricks of $\mathcal{T}$, using $\sum_{\Delta\ni i} d\omega_{ijk}=-d\kappa_i$ and $h_{ijk}+h_{ijl}=\ell_e$, gives
\[
2\,d\Vol(P) = \sum_{i\in V} h_i\,d\kappa_i + \sum_{e\in E(\mathcal{T})} \ell_e\,d\alpha_e.
\]
Hence $dF=\sum_i\kappa_i\,dh_i+\sum_i h_i\,d\kappa_i-2\,d\Vol(P)=\sum_i\kappa_i\,dh_i-\sum_e\ell_e\,d\alpha_e$. On any weighted-Delaunay flip wall $\mathcal{H}^{\mathcal{T}}(d)\cap\mathcal{H}^{\mathcal{T}'}(d)$, every flipped edge $e$ has $\ell_e=0$ and hence $w_e=0$, while shared edges have identical signed half-lengths $h_{ijk}$ on any common refinement of $\mathcal{R}(P)$. Thus both first derivatives and $h$-second derivatives agree continuously across flip walls, giving $F(d,\cdot)\in C^2(\mathcal{H}(d))$ (as in~\cite[Proposition~5.8]{FI11}) and $F\in C^1(\mathcal{H}(D_c(V)))$ (as in~\cite[Lemma~4.4.1]{Pro23}).
\end{proof}

\subsection{Klein polygon cuts and non-obstructiveness}\label{sec:var-klein}
Consider the developed face $F_w$ at a strictly conical vertex $w\in V$ ($\theta_w=2\pi+A^*_w>2\pi$) when $\kappa_w\ge 0$, even when $p_w\notin F_w$ and some signed distances $g_j:=h_{wj}$ are negative.

\begin{lemma}\label{lem:klein-cut}
Let $F_w$ be the hyperbolic cone-polygon face of a convex Fuchsian dual cone-manifold $P=P(d,V,h)$ at a strictly conical vertex $w\in V$ ($\theta_w=2\pi+A^*_w>2\pi$). Suppose $\kappa_w=2\pi-\omega_w\in[0,\pi)$ and all vertices $v_{j,j+1}$ of the developed boundary chain $\Gamma$ of $F_w$ lie in $B_{\Hy^2}(p_w,R)$. Develop $\Gamma$ into the Klein disk $\D^2\subset\R^2$ centered at $O=p_w$, cut at a vertex $v_*$ of maximal Euclidean norm $r_*:=\max_j\|v_{j,j+1}\|\in(0,1)$, and close with the Euclidean chord $[v_*',v_*]$ (empty when $\kappa_w=0$). Then:
\begin{enumerate}[label=(\arabic*)]
\item $r_*>0$, not all edge lengths $\ell_j$ vanish, and the closed polygonal curve $\widehat{\Gamma}:=\Gamma\cup[v_*',v_*]\subset\D^2$ has all strictly positive left turns in $(0,\pi)$ summing to $2\pi$, hence bounds a simple, closed, convex polygon $\widehat{F}_w\subset\overline{B}(O,r_*)\subset B_{\Hy^2}(O,R)$ oriented counterclockwise.
\item The signed Euclidean Klein area of $F_w$ satisfies
\[
\sArea_{\mathrm{Klein}}(F_w) := \frac{1}{2}\sum_{j=1}^n (\tanh g_{j,j-1}+\tanh g_{j,j+1})\frac{\sinh g_j}{\cosh^2 g_j} \;\ge\; \cosh^{-3}(R)\,A^*_w - \frac{1}{2}\kappa_w.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
In the Klein disk $\D^2$ centered at $O=p_w$, each co-oriented boundary line $e_j$ has Euclidean equation $x\cos\alpha_j+y\sin\alpha_j=\tanh g_j$, where the outward unit normal $\hat n_j=(\cos\alpha_j,\sin\alpha_j)$ advances counterclockwise by $\alpha_{j+1}-\alpha_j=\omega_{j,j+1}\in(0,\pi)$ at each $2$-corner. The point on $e_j$ at signed hyperbolic distance $b$ from the foot $p_j=(\tanh g_j)\hat n_j$ in direction $\hat t_j=(-\sin\alpha_j,\cos\alpha_j)$ is $P_j(b)=(\tanh g_j)\hat n_j+\frac{\tanh b}{\cosh g_j}\hat t_j$. Since $\ell_j=g_{j,j-1}+g_{j,j+1}\ge 0$, the edge displacement
\[
P_j(g_{j,j+1}) - P_j(-g_{j,j-1}) = \frac{\tanh g_{j,j+1}+\tanh g_{j,j-1}}{\cosh g_j}\,\hat t_j
\]
points in direction $+\hat t_j$ whenever $\ell_j>0$, regardless of the sign of $g_j$ or whether $p_j$ lies on $e_j$. Hence consecutive positive-length edges always turn left by the sum of the intervening $\omega_{j,j+1}>0$.

Suppose for contradiction that all $\ell_j=0$, so all vertices $v_{j,j+1}$ coincide at a single point $v_0\in\D^2$. The differential of the Klein projection at $v_0$ is an orientation-preserving linear isomorphism $T_{v_0}\Hy^2\to T_{v_0}\D^2$, inducing a degree-$1$ orientation-preserving homeomorphism of unit tangent circles. Since the hyperbolic directed rays of $e_1,\dots,e_n$ at $v_0$ advance monotonically counterclockwise by $\gamma_{j,j+1}\in(0,\pi)$ with total winding $\sum\gamma_{j,j+1}=\theta_w=2\pi+A^*_w>2\pi$, their Euclidean images in $\D^2$ must also wind strictly more than $2\pi$, giving $\omega_w>2\pi$ and contradicting $\kappa_w=2\pi-\omega_w\ge 0$. Thus $\Gamma$ has positive Euclidean length $L>0$, and in particular $r_*:=\max_j\|v_{j,j+1}\|>0$.

Choose a vertex $v_*$ of $\Gamma$ attaining $\|v_*\|=r_*\in(0,1)$, and rotate $\D^2$ around $O$ so that $v_*=(r_*,0)$. Parameterize $\Gamma(s)$ by Euclidean arclength $s\in[0,L]$ from $\Gamma(0)=v_*$, leaving along the outgoing positive-length edge $e_1$ at heading $\theta_{\mathrm{out}}$, to $\Gamma(L)=v_*'=(r_*\cos\kappa_w,-r_*\sin\kappa_w)$, arriving along the incoming positive-length edge $e_n$ at heading $\theta(L^-)$. Let $\omega_{v_*}>0$ and $\gamma_{\mathrm{orig}}(v_*)>0$ be the sums of $\omega_{j,j+1}$ and $\gamma_{j,j+1}$ merged at $v_*$. Because all vertices of $\Gamma$ lie in $\overline{B}(O,r_*)$, the outgoing edge from $(r_*,0)$ enters $\{x\le r_*\}$, so $\theta_{\mathrm{out}}\in[\frac{\pi}{2},\frac{3\pi}{2}]$. Likewise, the unrotated incoming heading $\theta_{\mathrm{in}}^{(0)}:=\theta_{\mathrm{out}}-\omega_{v_*}$ enters $(r_*,0)$ from $\overline{B}(O,r_*)$, so $\cos\theta_{\mathrm{in}}^{(0)}\ge 0$. We have $0<\omega_{v_*}\le\omega_w=2\pi-\kappa_w\le 2\pi$; when $\kappa_w=0$, the inequality $\omega_{v_*}<2\pi$ is strict because a closed curve of length $L>0$ has at least two distinct vertices. Hence $\theta_{\mathrm{in}}^{(0)}\in(-\frac{3\pi}{2},\frac{3\pi}{2})$, on which $\cos\theta_{\mathrm{in}}^{(0)}\ge 0$ forces $\theta_{\mathrm{in}}^{(0)}\in[-\frac{\pi}{2},\frac{\pi}{2}]$. Along $\Gamma$, the heading $\theta(s)$ increases monotonically from $\theta(0^+)=\theta_{\mathrm{out}}$ to $\theta(L^-)=\theta_{\mathrm{out}}+(\omega_w-\omega_{v_*})=\theta_{\mathrm{in}}^{(0)}+2\pi-\kappa_w$.

If $\kappa_w=0$, then $v_*'=v_*$ and $\widehat{\Gamma}=\Gamma$ is already closed with all positive left turns summing to $\omega_w=2\pi$. If $\kappa_w\in(0,\pi)$, the closing chord $v_*-v_*'=r_*(1-\cos\kappa_w,\sin\kappa_w)=2r_*\sin(\frac{\kappa_w}{2})(\sin\frac{\kappa_w}{2},\cos\frac{\kappa_w}{2})$ has heading $\frac{\pi}{2}-\frac{\kappa_w}{2}$, so the left turns at $v_*$ and $v_*'$ are
\begin{align*}
\tau(v_*) &= \theta_{\mathrm{out}}-\left(\frac{\pi}{2}-\frac{\kappa_w}{2}\right) \ge \frac{\kappa_w}{2} > 0, \\
\tau(v_*') &= \left(2\pi+\frac{\pi}{2}-\frac{\kappa_w}{2}\right)-\bigl(\theta_{\mathrm{in}}^{(0)}+2\pi-\kappa_w\bigr) = \left(\frac{\pi}{2}-\theta_{\mathrm{in}}^{(0)}\right)+\frac{\kappa_w}{2} \ge \frac{\kappa_w}{2} > 0.
\end{align*}
Their sum is $\tau(v_*)+\tau(v_*')=\theta_{\mathrm{out}}-\theta_{\mathrm{in}}^{(0)}+\kappa_w=\omega_{v_*}+\kappa_w$, so all turns around $\widehat{\Gamma}$ are strictly positive and sum to $(\omega_w-\omega_{v_*})+(\omega_{v_*}+\kappa_w)=2\pi$.

Assume first that $\kappa_w\in(0,\pi)$, let $\hat u:=(\cos\frac{\kappa_w}{2},-\sin\frac{\kappa_w}{2})$ be the outward unit normal to $[v_*',v_*]$, and set $h(s):=\Gamma(s)\cdot\hat u$. Then $h(0)=h(L)=r_*\cos\frac{\kappa_w}{2}$, and $h'(s)=\cos(\theta(s)+\frac{\kappa_w}{2})$ piecewise, where $\theta(s)+\frac{\kappa_w}{2}$ increases monotonically on $(0,L)$ from $\frac{\pi}{2}+\tau(v_*)$ to $\frac{5\pi}{2}-\tau(v_*')\le\frac{5\pi}{2}-\frac{\kappa_w}{2}<\frac{5\pi}{2}$. If $\tau(v_*)\ge\pi$, then $\theta(s)+\frac{\kappa_w}{2}\in[\frac{3\pi}{2},\frac{5\pi}{2})$ on $(0,L)$, so $h'(s)\ge 0$ everywhere. Since $h(L)=h(0)$, we must have $h'(s)\equiv 0$, i.e., $\theta(s)+\frac{\kappa_w}{2}\equiv\frac{3\pi}{2}$ identically on $(0,L)$. Thus $\Gamma$ consists of the single straight segment $[v_*,v_*']$, all corners of $F_w$ merge at $v_*$, and $\omega_{v_*}=\omega_w=2\pi-\kappa_w<2\pi$. Let $\alpha_{\mathrm{tri}}\in(0,\frac{\pi-\kappa_w}{2})$ be the hyperbolic base angle of the isosceles triangle $\triangle O v_*' v_*$, so that $2\alpha_{\mathrm{tri}}=\pi-\kappa_w-\Area_{\Hy^2}(\triangle O v_*' v_*)$. The outgoing hyperbolic unit tangent of $[v_*,v_*']$ at $v_*$ is $(-\cos\alpha_{\mathrm{tri}},-\sin\alpha_{\mathrm{tri}})$, and the incoming tangent at $v_*'$ rotated back to $v_*$ by $+\kappa_w$ is $(+\cos\alpha_{\mathrm{tri}},-\sin\alpha_{\mathrm{tri}})$. Their counterclockwise turn at $v_*$ is $\pi+2\alpha_{\mathrm{tri}}=2\pi-\kappa_w-\Area_{\Hy^2}(\triangle O v_*' v_*)<2\pi$, and no extra $2\pi$ winding can occur since $\omega_{v_*}<2\pi$. This gives $\theta_w=\gamma_{\mathrm{orig}}(v_*)<2\pi$, contradicting $\theta_w>2\pi$. Symmetrically, if $\tau(v_*')\ge\pi$, then $\theta(s)+\frac{\kappa_w}{2}\in(\frac{\pi}{2},\frac{3\pi}{2}]$ on $(0,L)$, so $h'(s)\le 0$ everywhere, forcing $h'(s)\equiv 0$ and the same contradiction.

Suppose now that for some $\kappa_w\in[0,\pi)$, a vertex $v_k$ of $\widehat{\Gamma}$ has merged Euclidean turn $\tau_k\ge\pi$, with $v_k\notin\{v_*,v_*'\}$ if $\kappa_w>0$. Rotate coordinates so the edge entering $v_k$ has heading $0$. Along the remainder of $\widehat{\Gamma}$ after $v_k$, the heading starts at $\tau_k\ge\pi$ and increases monotonically to $2\pi$, so $\sin\theta(s)\le 0$ everywhere on $\widehat{\Gamma}$. Since $\widehat{\Gamma}$ is closed, $\oint_{\widehat{\Gamma}}\sin\theta(s)\,ds=0$, forcing $\sin\theta(s)\equiv 0$ and collapsing $\widehat{\Gamma}$ to a horizontal doubled segment. If $\kappa_w>0$, this again forces $\Gamma=[v_*,v_*']$, ruled out above. If $\kappa_w=0$, $\Gamma$ is a doubled segment between two distinct vertices with Euclidean turns $\pi$ and $\pi$, hence hyperbolic exterior angles $\pi$ and $\pi$, since opposite rays in $\D^2$ are opposite rays in $\Hy^2$; this gives $\theta_w=2\pi$ and contradicts $\theta_w>2\pi$.

Hence every vertex of $\widehat{\Gamma}$ has strictly positive left turn in $(0,\pi)$ and total turning angle $2\pi$. A closed planar polygonal curve with strictly positive turns in $(0,\pi)$ summing to $2\pi$ has rotation index $1$ and bounds a simple, closed, convex Euclidean polygon $\widehat{F}_w$ oriented counterclockwise. Because all vertices of $\widehat{\Gamma}$ lie in $\overline{B}(O,r_*)\subset B_{\Hy^2}(O,R)$, convexity yields $\widehat{F}_w\subset\overline{B}(O,r_*)\subset B_{\Hy^2}(O,R)$, proving~(1).

For~(2), in $\D^2$ centered at $O=p_w$, the signed area of the right Klein triangle $(O,\allowbreak(\tanh g_j,0),\allowbreak(\tanh g_j,\tanh b/\cosh g_j))$ is $\frac{1}{2}\tanh b\cdot\frac{\sinh g_j}{\cosh^2 g_j}$, so summing over all $2$-corners yields $\sArea_{\mathrm{Klein}}(F_w)=\frac{1}{2}\int_\Gamma(x\,dy-y\,dx)$. Closing $\Gamma$ with $[v_*',v_*]$ adds $\frac{1}{2}\int_{[v_*',v_*]}(x\,dy-y\,dx)=\Area_{\mathrm{Klein}}(\triangle O v_*' v_*)=\frac{1}{2}r_*^2\sin\kappa_w$, giving
\[
\sArea_{\mathrm{Klein}}(F_w) = \Area_{\mathrm{Klein}}(\widehat{F}_w) - \frac{1}{2}r_*^2\sin\kappa_w.
\]
In $\Hy^2$, when $\kappa_w>0$, the hyperbolic interior angles $\iota_1:=\iota_{\mathrm{new}}(v_*)$ and $\iota_2:=\iota_{\mathrm{new}}(v_*')$ of $\widehat{F}_w$ satisfy $\iota_1+\iota_2=(2\pi-\gamma_{\mathrm{orig}}(v_*))-\pi+2\alpha_{\mathrm{tri}}=\pi-\gamma_{\mathrm{orig}}(v_*)+2\alpha_{\mathrm{tri}}$, where $2\alpha_{\mathrm{tri}}=\pi-\kappa_w-\Area_{\Hy^2}(\triangle O v_*' v_*)$. Hence the new hyperbolic exterior angles at $v_*$ and $v_*'$ satisfy
\[
\gamma_{\mathrm{new}}(v_*) + \gamma_{\mathrm{new}}(v_*') = 2\pi-(\iota_1+\iota_2) = \gamma_{\mathrm{orig}}(v_*) + \kappa_w + \Area_{\Hy^2}(\triangle O v_*' v_*),
\]
and hyperbolic Gauss--Bonnet on the simple convex polygon $\widehat{F}_w$, whose exterior angles sum to $\theta_w+\kappa_w+\Area_{\Hy^2}(\triangle O v_*' v_*)$, gives
\[
\Area_{\Hy^2}(\widehat{F}_w) = A^*_w + \kappa_w + \Area_{\Hy^2}(\triangle O v_*' v_*) \ge A^*_w + \kappa_w,
\]
which holds trivially when $\kappa_w=0$. Since the hyperbolic area element on $\D^2$ is $dA_{\Hy^2}=(1-r^2)^{-3/2}\,dA_{\mathrm{Klein}}\le\cosh^3(R)\,dA_{\mathrm{Klein}}$ on $B_{\Hy^2}(O,R)$, we obtain
\[
\sArea_{\mathrm{Klein}}(F_w) \ge \cosh^{-3}(R)(A^*_w+\kappa_w) - \frac{1}{2}r_*^2\sin\kappa_w \ge \cosh^{-3}(R)\,A^*_w - \frac{1}{2}\kappa_w.\qedhere
\]
\end{proof}

\begin{lemma}\label{lem:non-obs}
Let $P=P(d,V,h)$ be a convex Fuchsian dual cone-manifold and $w\in V$ a strictly conical vertex ($\theta_w=2\pi+A^*_w>2\pi$). If $\kappa_w(P)\ge 0$, then every face of the dual cellulation $\mathcal{R}(P)$ incident to $w$ has angle strictly less than $\pi$ at $w$; equivalently, $w$ is non-obstructive, that is, $u_w<\widetilde{u}_{jkl}(w)$ for every defining inequality of $\mathcal{U}(d)$.
\end{lemma}

\begin{proof}
An angle of a face of $\mathcal{R}(P)$ at $w$ equals the sum $\gamma(v)$ of the hyperbolic exterior angles $\gamma_{j,j+1}$ merged at the corresponding vertex $v$ of the face $F_w$. Thus $w$ is non-obstructive if and only if $\gamma(v)<\pi$ at every merged vertex $v$ of $F_w$. Since the differential of the Klein map at $v$ is an orientation-preserving linear isomorphism, $\gamma(v)<\pi$ holds if and only if the merged Euclidean turn $\omega(v)$ at $v$ satisfies $\omega(v)<\pi$.

If $\kappa_w\in[\pi,2\pi)$, then $\omega_w=2\pi-\kappa_w\le\pi$. If some merged vertex $v$ satisfied $\gamma(v)\ge\pi$, then $\omega(v)\ge\pi=\omega_w$, forcing all other vertices to have zero turn and all corners of $F_w$ to merge at a single vertex $v$ with $\gamma(v)=\theta_w>2\pi$. As in the proof of Lemma~\ref{lem:klein-cut}, this forces $\omega(v)>2\pi$, a contradiction.

If $\kappa_w=0$, every merged vertex $v$ of $F_w$ is a vertex of the simple convex polygon $\widehat{F}_w$ of Lemma~\ref{lem:klein-cut}, hence has Euclidean turn $\omega(v)<\pi$ and therefore $\gamma(v)<\pi$.

It remains to treat the case $\kappa_w\in(0,\pi)$. Every merged vertex $v\ne v_*$ of $F_w$ is a vertex of $\widehat{F}_w$, hence has Euclidean turn less than $\pi$ and $\gamma(v)<\pi$. Suppose for contradiction that $\gamma_{\mathrm{orig}}(v_*)\ge\pi$. From the angle relations in the proof of Lemma~\ref{lem:klein-cut}, the hyperbolic interior angles $\iota_1,\iota_2\in(0,\pi)$ of $\widehat{F}_w$ at $v_*$ and $v_*'$ satisfy
\[
S := \iota_1+\iota_2 = 2\alpha_{\mathrm{tri}} - \bigl(\gamma_{\mathrm{orig}}(v_*)-\pi\bigr) \le 2\alpha_{\mathrm{tri}} < \pi-\kappa_w < \pi.
\]
Let $\ell>0$ be the hyperbolic length of the chord $[v_*',v_*]$. Extending the hyperbolic lines of $e_1$ (from $v_*$) and $e_n$ (from $v_*'$) into the half-plane of $\widehat{F}_w$ bounded by $v_*' v_*$, consider the hyperbolic cosine-law quantity
\[
C(\iota_1,\iota_2) := -\cos\iota_1\cos\iota_2 + \sin\iota_1\sin\iota_2\cosh\ell = \frac{\cosh\ell-1}{2}\cos(\iota_1-\iota_2) - \frac{\cosh\ell+1}{2}\cos(\iota_1+\iota_2).
\]
At fixed $S\in(0,2\alpha_{\mathrm{tri}}]$, we have $C(\iota_1,\iota_2)\le C(S/2,S/2)\le C(\alpha_{\mathrm{tri}},\alpha_{\mathrm{tri}})=\cos\kappa_w<1$. Because $C(\iota_1,\iota_2)<1$, the two hyperbolic rays intersect at a finite point $X\in\Hy^2$, forming a compact hyperbolic triangle $\triangle X v_*' v_*$ with apex interior angle $\iota(X)=\arccos C(\iota_1,\iota_2)\ge\iota(X_{\mathrm{iso}}(S/2))$, where $\triangle X_{\mathrm{iso}}(S/2) v_*' v_*$ is the isosceles triangle on base $[v_*',v_*]$ with equal base angles $S/2\le\alpha_{\mathrm{tri}}$. Because $S/2\le\alpha_{\mathrm{tri}}$, the triangle $\triangle X_{\mathrm{iso}}(S/2) v_*' v_*$ sits inside the congruent copy of $\triangle O v_*' v_*$ erected on the same base $[v_*',v_*]$. By convexity of $\widehat{F}_w$, we have $\widehat{F}_w\subseteq\triangle X v_*' v_*$, which is the intersection of its supporting half-planes bounded by $v_*'v_*$, $e_1$, and $e_n$; hence
\begin{align*}
\Area_{\Hy^2}(\widehat{F}_w) &\le \Area_{\Hy^2}(\triangle X v_*' v_*) = \pi-S-\iota(X) \\
&\le \Area_{\Hy^2}\bigl(\triangle X_{\mathrm{iso}}(S/2) v_*' v_*\bigr) \le \Area_{\Hy^2}(\triangle O v_*' v_*).
\end{align*}
On the other hand, the proof of Lemma~\ref{lem:klein-cut} gave $\Area_{\Hy^2}(\widehat{F}_w)=A^*_w+\kappa_w+\Area_{\Hy^2}(\triangle O v_*' v_*)>\Area_{\Hy^2}(\triangle O v_*' v_*)$, a contradiction.
\end{proof}

\subsection{Boundary behavior of \texorpdfstring{$F$}{F}}\label{sec:var-bdry}

Consider first the regime $h_i\to 0^+$. Because $\cosh h_j\ge 1$ and $\alpha_{ij}\in(0,\pi)$,
\[
\sinh h_{ij} = \frac{\cosh h_j-\cos\alpha_{ij}\cosh h_i}{\sin\alpha_{ij}\sinh h_i} \ge \frac{1-\cos\alpha_{ij}\cosh h_i}{\sin\alpha_{ij}\sinh h_i} \sim \frac{\tan(\alpha_{ij}/2)}{h_i} \xrightarrow{h_i\to 0^+} +\infty
\]
uniformly in $h_j\in(0,\infty)$ and across the finitely many geodesic triangulations of $(S_g,d)$~\cite[Lemma~2.10]{FI11}. Consequently, in every kite incident to $i$, $\cos\omega_{ijk}=\frac{\sinh h_{ij}\sinh h_{ik}+\cos\gamma_{ijk}}{\cosh h_{ij}\cosh h_{ik}}\to +1$, so $\omega_{ijk}\to 0$ and
\[
\kappa_i = 2\pi-\omega_i \xrightarrow{h_i\to 0^+} +2\pi > 0 \quad \text{uniformly in } (h_j)_{j\ne i}.
\]
Moreover, any vertex $i\in V$ attaining $\min_{j\in V} u_j$ is non-obstructive: in every open-hemisphere spherical quadrilateral $ikjl$ with $\angle_i\ge\pi$, Proposition~\ref{prop:U-poly} gives $w_i=\lambda_j w_j+\lambda_k w_k+\lambda_l w_l$ with $\lambda_j\ge 0$, $\lambda_k,\lambda_l>0$, and $\lambda_j+\lambda_k+\lambda_l>1$, so $\widetilde{u}_{jkl}(i)=\lambda_j u_j+\lambda_k u_k+\lambda_l u_l\ge(\lambda_j+\lambda_k+\lambda_l)\min_V u>\min_V u=u_i$. In particular, increasing a minimal height near $0$ remains inside $\mathcal{H}(d)$ and increases $F$ at rate close to $+2\pi$.

On the boundary $\partial\mathcal{H}(d)\cap(0,\infty)^V$, when $d\in D_{sc}(V)$, every boundary point $h\in\partial\mathcal{H}(d)$ has at least one obstructive vertex, and every obstructive vertex satisfies $\kappa_i<0$ by Lemma~\ref{lem:non-obs}. Set $N:=\{i\in V:\kappa_i<0\}\ne\emptyset$ and deform $u(\xi)$ for $\xi>0$ by setting $u_i(\xi):=e^{-\xi}u_i$ for $i\in N$ and $u_j(\xi):=u_j$ for $j\notin N$. Consider any defining inequality $u_i\le\widetilde{u}_{jkl}(i)=\lambda_j u_j+\lambda_k u_k+\lambda_l u_l$ ($\lambda_j\ge 0$, $\lambda_k,\lambda_l>0$) of $\mathcal{U}(d)$. If $i\in N$, then since $e^{-\xi}<1$ we have, for all $\xi>0$,
\[
u_i(\xi) = e^{-\xi}u_i \le e^{-\xi}\sum_{m\in\{j,k,l\}}\lambda_m u_m \le \sum_{m\in\{j,k,l\}\cap N}\lambda_m e^{-\xi}u_m + \sum_{m\in\{j,k,l\}\setminus N}\lambda_m u_m = \widetilde{u}_{jkl}(\xi)(i).
\]
If $i\notin N$, then $\kappa_i\ge 0$, so Lemma~\ref{lem:non-obs} implies $u_i<\widetilde{u}_{jkl}(i)$, which persists for all sufficiently small $\xi>0$. Thus $u(\xi)\in\mathcal{U}(d)\cap(1,\infty)^V$ for small $\xi>0$, while $\frac{dF}{d\xi}\big|_{\xi=0^+}=\sum_{i\in N}(-\kappa_i)\coth h_i>0$.

To control large heights ($\max_V h\to\infty$), we treat together the unconstrained case $W=\emptyset$ (needed for Theorem~\ref{thm:var}) and the upper-constrained case $W\ne\emptyset$ (needed for Theorem~\ref{thm:stab}).

\begin{proposition}\label{prop:large-h}
Let $d\in D_{sc}(V)$ on $S_g$ ($g\ge 2$, $\sysc(d)=2\pi+\delta_0>2\pi$), let $W\subseteq V$ (possibly empty) with upper bounds $b=(b_w)_{w\in W}$ satisfying $0<b_w\le H_0$ for $w\in W$, and set $\mathcal{H}^-_b:=\{h\in\mathcal{H}(d):h_w\le b_w\ \forall w\in W\}$. Then there exists $D=D(d,H_0)>H_0$ such that on $\mathcal{H}^-_b\cap\{h\in\mathcal{H}(d):\max_V h\ge D\}$, $F$ attains no local maximum: at every such point $h$, there is a feasible tangent direction $\xi\in C_h(\mathcal{H}^-_b)$ with $\partial F/\partial\xi>0$, meaning $\xi\in C_h(\mathcal{H}(d))$, $\xi_w\le 0$ whenever $w\in W$ has $h_w=b_w$, and $\xi_v\le 0$ whenever $h_v=\max_V h$. In particular, no $h\in\mathcal{H}(d)$ with $\kappa_i(h)\ge 0$ for all $i\in V$ satisfies $\max_V h\ge D(d,0)$.
\end{proposition}

\begin{proof}
If $h\in\partial\mathcal{H}(d)$, Lemma~\ref{lem:non-obs} implies $N:=\{i\in V:\kappa_i<0\}\ne\emptyset$; lowering $u_i\mapsto e^{-\xi}u_i$ on $N$ yields a tangent direction $\xi\in C_h(\mathcal{H}(d))$ with $\xi_i\le 0$ for all $i\in V$. In particular, $\xi$ is feasible in $C_h(\mathcal{H}^-_b)$ with $\xi_v\le 0$ wherever $h_v=\max_V h$, and satisfies $\partial F/\partial\xi>0$.

Now suppose for contradiction that $h\in\Int\mathcal{H}(d)\cap\mathcal{H}^-_b$ has $h^+:=\max_V h\ge D$ and either satisfies $\kappa_i(h)\ge 0$ for all $i\in V$ (when $W=\emptyset$) or admits no feasible improving direction in $C_h(\mathcal{H}^-_b\cap\{h_v\le h^+\ \forall v\})$. In the first case $\kappa_i\ge 0$ for all $i\in V$; in the second case, first-order optimality gives
\[
\kappa_i \ge 0 \quad (i\in W \text{ or } h_i=h^+), \qquad \kappa_i = 0 \quad (i\notin W \text{ and } h_i<h^+).
\]

Suppose first that $W=\emptyset$ and $h^-:=\min_V h\ge D/2$. Then $\kappa_i\ge 0$ for all $i\in V$, and for every edge $e=(ij)$ of a compatible triangulation $\mathcal{T}$,
\[
\cosh a_{ij} = \coth h_i\coth h_j - \frac{\cos\alpha_{ij}}{\sinh h_i\sinh h_j} \xrightarrow{D\to\infty} 1
\]
uniformly in $h_i-h_j$ since $h_i,h_j\ge D/2$. In $\Hy^2$, every triangle $\triangle q_i q_j q_k$ with one side of length $a_{ij}$ satisfies $\Area_{\Hy^2}(\triangle q_i q_j q_k)\le a_{ij}$; indeed, placing $q_k$ at $\infty$ in the upper half-plane gives $\Area=\theta_2-\theta_1\le\int_{\theta_1}^{\theta_2}\frac{d\theta}{\sin\theta}=a_{ij}$. Summing over the $2|V|+4g-4$ triangles of $\mathcal{T}$ gives $\Area_{\Hy^2}(P_0)\to 0$ as $D\to\infty$, so Gauss--Bonnet gives $\sum_{i\in V}\kappa_i=\Area_{\Hy^2}(P_0)-4\pi(g-1)<0$ for large $D$, contradicting $\kappa_i\ge 0$ for all $i\in V$.

Suppose now that either $W\ne\emptyset$ or $h^-<D/2$. If $W=\emptyset$ and $h^-<D/2$, sorting the heights $h^-=h_{i_1}\le\dots\le h_{i_{|V|}}=h^+$ yields a gap $h_{i_{s+1}}-h_{i_s}\ge\frac{D}{2(|V|-1)}=:\Delta_D$. If $W\ne\emptyset$, sorting $\{H_0\}\cup\{h_i:h_i>H_0\}$ yields a gap of width $\Delta_D\ge\frac{D-H_0}{|V|}$ above $H_0$. In either case, this splits $V=\Sigma^-\sqcup\Sigma^+$ with $\Sigma^-,\Sigma^+\ne\emptyset$, $W\subseteq\Sigma^-$, $\kappa_i\ge 0$ (i.e., $\omega_i\le 2\pi$) for every $i\in\Sigma^+$, and $h_i-h_j\ge\Delta_D$ (with $h_i\ge\Delta_D$) for all $i\in\Sigma^+$, $j\in\Sigma^-$.

Fix a compatible triangulation $\mathcal{T}$. Since $(S_g,d)$ has only finitely many geodesic triangulations, there is a constant $\alpha_{\min}(d)>0$ such that $\alpha_{\min}(d)\le\alpha_e\le\pi-\alpha_{\min}(d)$ for every edge $e$. As $\Delta_D\to\infty$, the triangles of $\mathcal{T}$ meeting $\Sigma^+$ fall into types $F_3$, $F_2$, and $F_1$ according to how many of their vertices lie in $\Sigma^+$. For a triangle of type $F_3$ ($i,j,k\in\Sigma^+$), we have $h_i,h_j,h_k\ge\Delta_D$, so $a_{ij}\to 0$ uniformly, $\Area_{\Hy^2}(\triangle q_i q_j q_k)\le a_{ij}\to 0$, and $\omega_{ijk}+\omega_{jik}+\omega_{kij}=\pi-\Area_{\Hy^2}(\triangle q_i q_j q_k)\to\pi$ uniformly. For a triangle of type $F_2$ ($i,j\in\Sigma^+$, $k\in\Sigma^-$), the bound $h_i\ge h_k+\Delta_D$ gives $\cosh h_i\ge\cosh h_k\cosh\Delta_D+\sinh h_k\sinh\Delta_D$, and since $\cosh\Delta_D>1>\cos\alpha_{ik}$,
\[
\sinh h_{ki} = \frac{\cosh h_i-\cos\alpha_{ik}\cosh h_k}{\sin\alpha_{ik}\sinh h_k} > \frac{\sinh\Delta_D}{\sin\alpha_{ik}} \ge \sinh\Delta_D
\]
uniformly over all $h_k\in(0,\infty)$; similarly, $\sinh h_{kj}>\sinh\Delta_D$. Hence
\[
\cos\omega_{kij} = \frac{\sinh h_{ki}\sinh h_{kj}+\cos\gamma_{kij}}{\cosh h_{ki}\cosh h_{kj}} \to +1,
\]
giving $\omega_{kij}\to 0$ uniformly in $h_k$. Combined with $\Area_{\Hy^2}(\triangle q_i q_j q_k)\le a_{ij}\to 0$ (since $h_i,h_j\ge\Delta_D$), we obtain
\[
\omega_{ijk} + \omega_{jik} = \pi - \Area_{\Hy^2}(\triangle q_i q_j q_k) - \omega_{kij} \to \pi \quad \text{uniformly.}
\]
Finally, for a triangle of type $F_1$ ($i\in\Sigma^+$, $j,k\in\Sigma^-$), since $h_i-h_j\ge\Delta_D$ and $h_i\ge\Delta_D$, we have $\frac{\cosh h_j}{\sinh h_i}\le\frac{2e^{-\Delta_D}}{1-e^{-2\Delta_D}}\to 0$ and $\coth h_i\to 1$ uniformly over all $h_j,h_k\in(0,\infty)$. Thus $\sinh h_{ij}\to-\cot\alpha_{ij}$ and $\cosh h_{ij}\to\csc\alpha_{ij}$ (and similarly for $ik$), so
\[
\cos\omega_{ijk} = \frac{\sinh h_{ij}\sinh h_{ik}+\cos\gamma_{ijk}}{\cosh h_{ij}\cosh h_{ik}} \to \cos\alpha_{ij}\cos\alpha_{ik}+\sin\alpha_{ij}\sin\alpha_{ik}\cos\gamma_{ijk} = \cos\alpha_{jk},
\]
and hence $\omega_{ijk}\to\alpha_{jk}$ uniformly.

Let $N(\Sigma^+)=\bigsqcup_{s=1}^p N(\Sigma^+_s)$ be the decomposition into connected components of the union of closed dual $2$-cells around vertices in $\Sigma^+$. Pick a component $N(\Sigma^+_s)$ with Euler characteristic $\chi_s:=\chi(N(\Sigma^+_s))\le 1$ (since $N(\Sigma^+_s)\subsetneq S_g$ has nonempty boundary). Let $\mathcal{T}'$ be the subcomplex of triangles of $\mathcal{T}$ meeting $N(\Sigma^+_s)$, with counts $F_1,F_2,F_3$ of triangles of each type. Resolving boundary self-touchings gives a compact triangulated surface $\widehat{\mathcal{T}}'$ whose interior vertex count $V_\iota$, boundary edges $E_\partial=F_1$, and Euler characteristic satisfy $3(F_1+F_2+F_3)=2E_\iota+E_\partial$ and $V_\iota+E_\partial-(E_\iota+E_\partial)+(F_1+F_2+F_3)=\chi(\widehat{\mathcal{T}}')$, giving $V_\iota=\frac{1}{2}(F_2+F_3)+\chi(\widehat{\mathcal{T}}')$. If $k$ isolated $\Sigma^-$ vertices create holes in $N(\Sigma^+_s)$ that are filled inside $\widehat{\mathcal{T}}'$, both $V_\iota=|\Sigma^+_s|+k$ and $\chi(\widehat{\mathcal{T}}')=\chi_s+k$ shift by $+k$. Therefore
\[
|\Sigma^+_s| = \frac{1}{2}(F_2+F_3) + \chi_s.
\]
Summing $\omega_i\le 2\pi$ over $i\in\Sigma^+_s$ and substituting the $F_1,F_2,F_3$ asymptotics gives
\[
2\pi|\Sigma^+_s| \ge \sum_{i\in\Sigma^+_s}\omega_i \ge \pi(F_2+F_3) + \sum_{jk\in\partial\mathcal{T}'}\alpha_{jk} - C|V|\eps(\Delta_D),
\]
where $\eps(\Delta_D)\to 0$ as $D\to\infty$. Substituting $|\Sigma^+_s|=\frac{1}{2}(F_2+F_3)+\chi_s$ cancels $\pi(F_2+F_3)$ and yields
\[
\sum_{jk\in\partial\mathcal{T}'}\alpha_{jk} \le 2\pi\chi_s + C|V|\eps(\Delta_D).
\]

We analyze the remaining possibilities for $\chi_s$ and $F_1$. If $F_1=0$, then every boundary component of $N(\Sigma^+_s)$ is crossed exclusively by $F_2$-triangles, so it bounds the dual $2$-cell disk $N(j)$ of a single vertex $j\in\Sigma^-$. Hence $N(\Sigma^+_s)\cup\bigcup_{r=1}^b N(j_r)=S_g$ for some $b\ge 1$ (since $\Sigma^-\ne\emptyset$), forcing $\chi_s=\chi(S_g)-b=2-2g-b\le 1-2g\le -3<0$. Then $0\le 2\pi\chi_s+C|V|\eps(\Delta_D)<0$ for large $D$, a contradiction. If instead $\chi_s\le 0$ and $F_1\ge 1$, then $\sum_{jk\in\partial\mathcal{T}'}\alpha_{jk}\ge\alpha_{\min}(d)>0$, contradicting the upper bound $C|V|\eps(\Delta_D)$ for large $D$.

There remains the case $\chi_s=1$. Since $N(\Sigma^+_s)$ is a connected compact surface with nonempty boundary and $\chi_s=1$, it is a topological disk with a single boundary component. This forces $k=0$ (no isolated $\Sigma^-$ holes) and $F_1\ge 1$ (by the $F_1=0$ case above), so $D^2:=\widehat{\mathcal{T}}'$ is also a topological disk with $\operatorname{length}(\partial\mathcal{T}')\le 2\pi+C|V|\eps(\Delta_D)<2\pi+\delta_0=\sysc(d)$ for large $D$. Replacing $e^{h_i}$ by $u_i=\cosh h_i\in[\frac{1}{2}e^{h_i},e^{h_i}]$ in~\cite[Proposition~6.16, Claim~2]{FI11}, and using $\cosh h_m/\cosh h_l\le 2e^{-\Delta_D}\to 0$ for $m\in\Sigma^-$ and $l\in\Sigma^+$, shows that every interior angle of $\partial\mathcal{T}'$ on the side of $D^2$ is at least $\pi$ for large $D$. Consequently $F:=S_g\setminus\iota(\Int D^2)$ has locally convex boundary, and the boundary curve $\Gamma:=\iota(\partial D^2)$ is nontrivial in $\pi_1(F)$: radial retraction of $D^2\setminus\{0\}$ descends to a strong deformation retraction of $S_g\setminus\{\iota(0)\}$ onto $F$, in which $[\Gamma]=\prod_{r=1}^g[a_r,b_r]\ne 1\in F_{2g}$. By curve shortening in $F$~\cite[Lemma~6.22]{FI11}, $\Gamma$ is freely homotopic in $F$ to a non-constant closed shortest curve $\Gamma'$ in $F$ of length at most $\operatorname{length}(\Gamma)<\sysc(d)$. Even if $\iota|_{\partial D^2}$ has boundary self-touchings, namely pinch vertices or $1$-dimensional filaments where two boundary edges of $D^2$ coincide from opposite sides, $\Gamma'$ still has angles at least $\pi$ on both sides in $(S_g,d)$. Indeed, along a $1$-dimensional filament a shortest curve cannot backtrack. At a pinch vertex $p$, the open arcs of $\iota(\Int D^2)$ in the unit tangent circle $S^1_p$ (each of length at least $\pi$) alternate with the components of the link of $F$. Both sides of $\Gamma'$ at $p$ therefore contain either an arc of $\iota(\Int D^2)$ of length at least $\pi$ or a minimizing angle of at least $\pi$ within a sheet of $F$. Hence $\Gamma'$ is a contractible closed local geodesic in $(S_g,d)$ of length less than $\sysc(d)$, a contradiction.
\end{proof}

\subsection{Proof of Theorem~2}\label{sec:var-thm2}

\begin{proof}[Proof of Theorem~\ref{thm:var}]
Let $d\in D_{sc}(V)$ on $S_g$ ($g\ge 2$) with $\sysc(d)>2\pi$. Choose $\eps_0>0$ small enough that $h_i\le\eps_0$ implies $\kappa_i(d,h)>\pi$ for all $h\in\mathcal{H}(d)$ (Section~\ref{sec:var-bdry}), and let $D:=D(d,0)>\eps_0$ be given by Proposition~\ref{prop:large-h} with $W=\emptyset$. Define the compact truncated domain
\[
X_{\eps_0,D} := \mathcal{H}(d)\cap[\eps_0,D]^V = \arccosh\Bigl(\mathcal{U}(d)\cap[\cosh\eps_0,\cosh D]^V\Bigr).
\]
Since the constant ray lies in $\Int\mathcal{U}(d)$ by Proposition~\ref{prop:U-poly}, the set $\mathcal{U}(d)\cap[\cosh\eps_0,\cosh D]^V$ is a nonempty compact full-dimensional convex polyhedron in $\R^V$ for any $0<\eps_0<D$. Consequently, $X_{\eps_0,D}$ is a compact, contractible manifold with convex polyhedral corners.

We check that $-F\in C^2(X_{\eps_0,D})$ has no critical points on $\partial X_{\eps_0,D}$ and none in $\mathcal{H}(d)\setminus X_{\eps_0,D}$. At any $h\in\Int\mathcal{H}(d)$ with $\min_V h\le\eps_0$, raising all coordinates with $h_j=\min_V h$ points into $X_{\eps_0,D}$ and increases $F$ at rate $\kappa_j>\pi>0$. At any $h\in\partial\mathcal{H}(d)\cap X_{\eps_0,D}$, Lemma~\ref{lem:non-obs} gives $N=\{i\in V:\kappa_i<0\}\ne\emptyset$; every vertex $j$ with $h_j=\eps_0$ has $\kappa_j>\pi>0$ and is non-obstructive as a minimizer of $u$, so no $i\in N$ has $h_i=\eps_0$, and lowering $u_i\mapsto e^{-\xi}u_i$ on $N$ therefore points into the tangent cone $C_h(X_{\eps_0,D})$ with $\partial F/\partial\xi>0$. At any remaining point $h\in\Int\mathcal{H}(d)\cap\{\max_V h\ge D\}$ with $\min_V h>\eps_0$, Proposition~\ref{prop:large-h} with $W=\emptyset$ produces a feasible direction $\xi\in C_h(\mathcal{H}(d))$ with $\xi_v\le 0$ wherever $h_v=\max_V h$, hence $\xi\in C_h(X_{\eps_0,D})$ on $\{\max_V h=D\}$, along which $\partial F/\partial\xi>0$.

Thus every critical point of $-F$ on $X_{\eps_0,D}$ (and on all of $\mathcal{H}(d)$) lies in $\Int X_{\eps_0,D}\subset\Int\mathcal{H}(d)$ and satisfies $\kappa(h)=0$. At every such critical point, Proposition~\ref{prop:hess} guarantees that $\Hess(-F)=-M$ is strictly positive definite (Morse index~$0$). By Morse theory for manifolds with corners~\cite[Appendix~B, Theorems~B.4--B.5 and Corollary~B.6]{Far04} (extended to convex polyhedral cones in~\cite[\S6.2, Corollary~6.7]{FI11}), the number of index-$0$ critical points equals $\chi(X_{\eps_0,D})=1$. Therefore $-F$ has a unique critical point $h^1\in\Int\mathcal{H}(d)$, which satisfies $\kappa(h^1)=0$ and is the unique global maximizer of $F$ on $X_{\eps_0,D}$. Exhausting $\mathcal{H}(d)=\bigcup_{\eps_0'\downarrow 0,\,D'\uparrow\infty} X_{\eps_0',D'}$ shows that $h^1$ is the unique global maximizer of $F$ on all of $\mathcal{H}(d)$.

It remains to verify global embeddedness and uniqueness of the realized Fuchsian polyhedron. At $\kappa(h^1)=0$, the base cone-surface $P_0$ is smooth hyperbolic ($K\equiv -1$, with vanishing cone curvature at every $q_i$), so its universal cover $\widetilde{P}_0$ is isometric to $\Hy^2$ and the developing holonomy is a cocompact Fuchsian group $\Gamma\subset\Isom^+(\Hy^3)$ preserving $\widetilde{P}_0$. By Lemma~\ref{lem:klein-cut}(1) at $\kappa_i=0$, every face $F_i$ of the developed polyhedral surface $\widetilde{\Sigma}$ is an embedded simple closed convex hyperbolic polygon. Developing the glued bricks around the universal cover yields a $\Gamma$-equivariant locally convex polyhedral immersion $\iota\colon\widetilde{\Sigma}\to\Hy^3$ lying in $N_{H_{\max}}(\widetilde{P}_0)\setminus\Int(N_{\eps_0}(\widetilde{P}_0))$, where $H_{\max}:=\max_{\Delta\in\mathcal{T}} h(v_\Delta)<\infty$ is the maximum primal vertex height. Because all face planes $L_i$ satisfy $\langle N_i,n_0\rangle=\cosh h^1_i>1$ (never vertical), the tangent cone of $\widetilde{\Sigma}$ at every point (including primal edges and vertices) is a convex graph over $T\widetilde{P}_0$. Hence orthogonal projection $\pi_{\widetilde{P}_0}\circ\iota\colon\widetilde{\Sigma}\to\widetilde{P}_0=\Hy^2$ is a proper local homeomorphism onto simply connected $\Hy^2$, therefore a global homeomorphism. Thus $\widetilde{\Sigma}$ is a globally embedded $\Gamma$-invariant convex polyhedral surface bounding a compact convex Fuchsian polyhedron $P(d,V,h^1)$ with dual metric $(S_g,d)$. Conversely, any compact convex Fuchsian polyhedron realizing $(S_g,d)$ decomposes into bricks over its dual cellulation with $\kappa=0$, giving a critical point of $F$ in $\Int\mathcal{H}(d)$, which must coincide with $h^1$ by uniqueness.
\end{proof}
\section{Stability at a Fixed Dual Metric}\label{sec:stab}

\subsection{Gradient bounds for the support function}\label{sec:stab-net}
On $S^2$, a $1$-homogeneous convex function $u$ bounded by $\cosh H_{\max}$ at the vertices of a triangulation can exceed $\cosh H_{\max}$ in the interior of a triangle; for instance, at the circumcenter of a spherical cap of radius $r_c<\pi/2$, one can have $u=(\cosh H_{\max})/\cos r_c$. To obtain an upper bound $M_u$ on $u$ and $\|\nabla_{S^2}u\|$ independent of the combinatorics and without using triangle circumradii, we establish a uniform empty-disk radius bound on $(\widetilde{S_g},\tilde d)$.

\begin{lemma}\label{lem:empty-disk}
Let $K\subset\Hy^3$ be a compact Fuchsian convex set with slab bounds $N_\eps(P_0)\cap H^+_{P_0}\subset K\cap H^+_{P_0}\subset N_{H_K}(P_0)\cap H^+_{P_0}$ and dual metric $(S_g,d)$. Then the universal cover $(\widetilde{S_g},\tilde d)$ contains no open metric ball $U=B_{\tilde d}(\tilde\pi_0,r)$ isometric to a spherical cap $B_{S^2}(w_0,r)\subset S^2$ of radius
\[
r > r_0(H_K) := \arccos\!\left(\frac{1}{\cosh H_K}\right) \in \left(0,\frac{\pi}{2}\right).
\]
\end{lemma}

\begin{proof}
Suppose for contradiction that $U=B_{\tilde d}(\tilde\pi_0,r)\subset\Sigma^+(K)$ is isometric to $B_{S^2}(w_0,r)$ with $r\in(r_0(H_K),\pi/2)$, shrinking $r$ if originally at least $\pi/2$.

Since $U$ is locally isometric to round $S^2$ ($K_d\equiv +1$), we have $\omega_d=|\cdot|_d$ on $U$, so~\cite[Theorem~5(i)]{PaperQ} gives
\[
\Area_{\Hy^3}\bigl(T(U)\bigr) = \mu_d(U) = 0.
\]
Let $\mathcal{B}^*:=(\overline{K}_{\mathrm{Klein}})^\circ\subset\R^3$ be the compact Klein polar body from Proposition~\ref{prop:flat-uniq} (Steps~1--2), with homeomorphism $\Psi\colon\Sigma^+(K)\to\partial^+\mathcal{B}^*$. Because $\overline{U}\subset\Sigma^+(K)$ is compact, its touching set $T(\overline{U})\subset\partial^+K_{\mathrm{Klein}}$ is a compact subset of $B^3$ satisfying $\|p\|\ge\tanh\eps>0$ for every $p\in T(\overline{U})$. At any $y=\Psi(\pi)\in\Psi(U)\subset\partial^+\mathcal{B}^*$, every outward unit normal to $\mathcal{B}^*$ at $y$ has the form $\Phi(p):=p/\|p\|\in S^2$ for some $p\in T(\pi)$. Because $\Phi$ and the Klein-to-$\Hy^3$ diffeomorphism are $C^\infty$ on a neighborhood of $T(\overline{U})\subset B^3\setminus\{0\}$, the vanishing $\Area_{\Hy^3}(T(U))=0$ implies that the spherical Gauss image $\mathcal{N}_{\mathcal{B}^*}(\Psi(U))=\Phi(T(U))\subset S^2$ satisfies
\[
\Haus_{S^2}\bigl(\mathcal{N}_{\mathcal{B}^*}(\Psi(U))\bigr) = 0.
\]

Set $y_0:=\Psi(\tilde\pi_0)\in\Psi(U)$, choose a touching point $p_0\in T(\tilde\pi_0)$, and let $P_{p_0}:=\{z\in\R^3:p_0\cdot z=1\}$ be the corresponding supporting plane of $\mathcal{B}^*$ at $y_0$. Define the compact contact set $C_0:=P_{p_0}\cap\mathcal{B}^*\cap\overline{\Psi(U)}\subset P_{p_0}$; note that $\Psi(U)$ is open in $\partial\mathcal{B}^*$ with nonempty relative boundary $\partial\Psi(U)=\Psi(\partial U)$. We claim that $y_0\in\conv(C_0\cap\partial\Psi(U))$. Suppose for contradiction that $y_0\notin\conv(C_0\cap\partial\Psi(U))$. If $C_0\cap\partial\Psi(U)=\emptyset$, set $\tilde\xi:=0$, $q_\epsilon:=p_0$, $\epsilon:=1$, and choose $\delta\in(0,1)$ so small that $p_0\cdot z\le 1-\delta$ for all $z\in\partial\Psi(U)$ (by compactness of $\partial\Psi(U)\subset\mathcal{B}^*$), noting that $1-\frac{\epsilon\delta}{4}>0$. If instead $C_0\cap\partial\Psi(U)\ne\emptyset$, then by Hahn--Banach in the affine plane $P_{p_0}$ there exist $\xi\in p_0^\perp$ and $\delta>0$ such that $\xi\cdot(z-y_0)\le -\delta<0$ for all $z\in C_0\cap\partial\Psi(U)$. Define $\tilde\xi:=\xi-(\xi\cdot y_0)\,p_0$; then $\tilde\xi\cdot y_0=0$ (as $p_0\cdot y_0=1$) and $\tilde\xi\cdot(z-y_0)=\xi\cdot(z-y_0)$ for every $z\in P_{p_0}$. Since $p_0\cdot z<1$ on $\partial\Psi(U)\setminus C_0$, for sufficiently small $\epsilon>0$ with $1-\frac{\epsilon\delta}{4}>0$, the tilted vector $q_\epsilon:=p_0+\epsilon\tilde\xi$ satisfies $q_\epsilon\cdot y_0=1$ and $q_\epsilon\cdot z\le 1-\frac{\epsilon\delta}{2}$ for all $z\in\partial\Psi(U)$.

In both cases, set $H^+:=\{z\in\R^3:q_\epsilon\cdot z>1-\frac{\epsilon\delta}{4}\}$ and $H^-:=\{z\in\R^3:q_\epsilon\cdot z<1-\frac{\epsilon\delta}{4}\}$. Because $0\in\Int\mathcal{B}^*$ satisfies $q_\epsilon\cdot 0=0<1-\frac{\epsilon\delta}{4}$ while $y_0\in H^+\cap\partial\mathcal{B}^*$, the open segment $(0,y_0)\subset\Int\mathcal{B}^*$ crosses $\partial H^+$, so $\partial H^+$ meets $\Int\mathcal{B}^*$. Moreover, $q_\epsilon\cdot z\le 1-\frac{\epsilon\delta}{2}<1-\frac{\epsilon\delta}{4}$ on $\partial\Psi(U)$ implies $\overline{H^+}\cap\partial\Psi(U)=\emptyset$. Radial projection from any point in $\partial H^+\cap\Int\mathcal{B}^*$ maps $H^+\cap\partial\mathcal{B}^*$ homeomorphically onto an open hemisphere of $S^2$. Hence $H^+\cap\partial\mathcal{B}^*$ is connected, disjoint from $\partial\Psi(U)$, and meets $\Psi(U)$ at $y_0$, forcing $H^+\cap\partial\mathcal{B}^*\subset\Psi(U)$ and indeed $\overline{H^+}\cap\partial\mathcal{B}^*\subset\Psi(U)$ since $\overline{H^+}\cap\partial\Psi(U)=\emptyset$. By compactness of $\mathcal{B}^*$, every unit vector $v\in S^2$ sufficiently close to $q_\epsilon/\|q_\epsilon\|$ attains its maximum over $\mathcal{B}^*$ inside $H^+\cap\partial\mathcal{B}^*\subset\Psi(U)$. Thus $\mathcal{N}_{\mathcal{B}^*}(\Psi(U))$ contains a nonempty open subset of $S^2$, contradicting $\Haus_{S^2}(\mathcal{N}_{\mathcal{B}^*}(\Psi(U)))=0$. Hence $y_0\in\conv(C_0\cap\partial\Psi(U))$.

By Carath\'eodory's theorem in the plane $P_{p_0}$, there exist points $z_1,z_2,z_3\in C_0\cap\partial\Psi(U)$ (not necessarily distinct) and weights $t_1,t_2,t_3\ge 0$ with $\sum_{j=1}^3 t_j=1$ such that $y_0=\sum_{j=1}^3 t_j z_j$. Lifting to the exposed spherical face $\widetilde{E}_0:=\Psi^{-1}(P_{p_0}\cap\mathcal{B}^*)\subset S^2_{p_0}=p_0^\perp\cap\dS^3$ via $\Psi(N)=(N_1/N_0,N_2/N_0,N_3/N_0)$ gives
\[
N_0 = \sum_{j=1}^3 \lambda_j N_j, \qquad \lambda_j := t_j\frac{N_{0,0}}{N_{j,0}} \ge 0,
\]
where $N_0:=N_{\tilde\pi_0}$ and $N_j:=N_{\Psi^{-1}(z_j)}\in\widetilde{E}_0$. By Proposition~\ref{prop:flat-uniq} (Step~4), $\widetilde{E}_0$ embeds isometrically from $S^2_{p_0}$ into $(\widetilde{S_g},\tilde d)$. Since $z_j\in\partial\Psi(U)=\Psi(\partial B_{\tilde d}(\tilde\pi_0,r))$, we have $d_{S^2_{p_0}}(N_0,N_j)=\tilde d(\tilde\pi_0,\Psi^{-1}(z_j))=r$ for each $j=1,2,3$. Taking the inner product with $N_0$ in $p_0^\perp$ yields
\[
1 = \langle N_0,N_0\rangle = \sum_{j=1}^3 \lambda_j\langle N_j,N_0\rangle = \left(\sum_{j=1}^3 \lambda_j\right)\cos r, \qquad \text{so } \sum_{j=1}^3 \lambda_j = \frac{1}{\cos r}.
\]
Taking $\langle\cdot,n_0\rangle$ and using $u(N_j)=\cosh h_K(\Psi^{-1}(z_j))\ge\cosh\eps>1$ then yields
\[
\cosh H_K \ge u(N_0) = \sum_{j=1}^3 \lambda_j u(N_j) \ge \frac{\cosh\eps}{\cos r} > \frac{1}{\cos r},
\]
contradicting $r>\arccos(1/\cosh H_K)=r_0(H_K)$.
\end{proof}

\begin{lemma}\label{lem:net-grad}
Let $K\subset\Hy^3$ be as in Lemma~\ref{lem:empty-disk}, and set $r_1:=\frac{1}{2}\bigl(r_0(H_K)+\frac{\pi}{2}\bigr)\in(r_0(H_K),\frac{\pi}{2})$.
\begin{enumerate}[label=(\arabic*)]
\item For any sequence of convex Fuchsian polyhedra $K_m\to K$ as in Lemma~\ref{lem:conv}, for all sufficiently large $m$ the strict cone-point set $V(d_m^{\mathrm{pull}})$ is an $r_1$-net in $(S_g,d_m^{\mathrm{pull}})$, i.e., $\max_{x\in S_g}\dist_{d_m^{\mathrm{pull}}}(x,V(d_m^{\mathrm{pull}}))\le r_1<\pi/2$. Moreover, along every truncated tripod-boomerang deformation $d_t$ with coarse triangulation $\mathcal{T}$ of mesh $\Delta<r_1$ (Section~\ref{sec:surgery}), $V(\mathcal{T})\subseteq V$ is a $\Delta$-net in $(S_g,d_t)$.
\item For any $d\in D_c(V)$ and $h\in\mathcal{H}(d)$, the convex $1$-homogeneous piecewise-linear support function $u$ of $P(d,V,h)$ satisfies $\|\nabla_{S^2} u(x)\|\le\max_{S_g} u$ everywhere on $S_g$, in the sense that the directional derivative $f_\xi'(0^+)$ satisfies $|f_\xi'(0^+)|\le\max_{S_g} u$ for every unit direction $\xi$ at $x$, which agrees with $\|\nabla_{S^2} u(x)\|$ on smooth brick interiors. If in addition $V$ is an $r_1$-net in $(S_g,d)$ ($r_1<\pi/2$) and $h_i\le H_{\max}$ for all $i\in V$, then
\[
\max_{x\in S_g} u(x) \le \frac{\cosh H_{\max}}{\cos r_1} =: M_u, \qquad \|\nabla_{S^2} u(x)\| \le M_u \quad (\forall x\in S_g),
\]
and all vertices of the developed boundary chain of every face $F_w$ ($w\in V$) lie in $B_{\Hy^2}(p_w,R)$ with $\cosh R:=\frac{\sqrt{2M_u^2-1}}{\sinh h_w}$.
\item Let $(S_g,d)$ ($d\in D_c(V)$) be partitioned into $\CAT(1)$ geodesic triangles $T\in\mathcal{T}$ with smooth geodesic boundary edges of length $\le\Delta<\pi/8$ and $\diam(T,d)\le 2\Delta$, and let $P=P(d,V,h)$ satisfy $h_v\le H_{\max}$ at every coarse vertex $v\in V(\mathcal{T})\subseteq V$, with no upper bound assumed at interior vertices $V\setminus V(\mathcal{T})$. Then
\[
\max_{x\in S_g} u(x) \le \frac{\cosh H_{\max}}{\cos(\Delta/2)\cos(2\Delta)}, \qquad \|\nabla_{S^2} u(x)\| \le \frac{\cosh H_{\max}}{\cos(\Delta/2)\cos(2\Delta)}.
\]
In addition, for any $P=P(d,V,h)$ with $h_{\min}\le h_i$ and $\max_{S_g} u\le M_u$, every edge $e$ of any compatible triangulation $\mathcal{T}_h$ satisfies $\alpha_e\le 2\arccos(\cosh h_{\min}/M_u)<\pi$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) For every convex Fuchsian polyhedron $K_m$, $(\widetilde{S_g},\tilde d_m^{\mathrm{pull}})$ is globally $\CAT(1)$ (\cite[Lemma~2.7]{FI11}, \cite[Lemma~3.1]{PaperH}). If $\dist_{d_m^{\mathrm{pull}}}(x_m,V(d_m^{\mathrm{pull}}))>r_1$ for infinitely many $m$, lifting to a compact fundamental domain gives $\tilde x_m\to\tilde x_\infty\in\widetilde{S_g}$ such that each open ball $B_{\tilde d_m^{\mathrm{pull}}}(\tilde x_m,r_1)$ contains no cone points. Hence the exponential map $\exp_{\tilde x_m}\colon B_{S^2}(w_0,r_1)\to B_{\tilde d_m^{\mathrm{pull}}}(\tilde x_m,r_1)$ is a well-defined surjective local isometry. Because $2r_1<\pi$ and $B_{S^2}(w_0,r_1)$ is convex in $S^2$, every two points in $B_{S^2}(w_0,r_1)$ are joined by a unique geodesic of length less than $2r_1<\pi$ inside $B_{S^2}(w_0,r_1)$. Its image is a local geodesic of length less than $\pi$ in the globally $\CAT(1)$ space $(\widetilde{S_g},\tilde d_m^{\mathrm{pull}})$ and is therefore globally minimizing, proving that $\exp_{\tilde x_m}$ is an isometric bijection onto $B_{\tilde d_m^{\mathrm{pull}}}(\tilde x_m,r_1)$. Since $\tilde d_m^{\mathrm{pull}}\to\tilde d$ uniformly on compact sets (Lemma~\ref{lem:conv}(2)), passing to a subsequence yields an isometric embedding $B_{S^2}(w_0,r_1)\hookrightarrow(\widetilde{S_g},\tilde d)$, contradicting Lemma~\ref{lem:empty-disk} since $r_1>r_0(H_K)$. The second assertion follows directly from Theorem~\ref{thm:boomerang}(2) ($\dist_{d_t}(x,V(\mathcal{T}))\le\Delta$).

(2) Set $M_*:=\max_{S_g} u$. Let $x\in S_g$ and let $\xi$ be any unit tangent direction at $x$. Shoot a unit-speed local geodesic $\gamma\colon[0,\pi/2]\to(S_g,d)$ starting at $(x,\xi)$, continuing at angle $\pi$ on the left whenever $\gamma$ hits a cone point $i\in V$ ($\theta_i\ge 2\pi$). Because $V$ is finite and $\gamma$ has finite length $\pi/2$, consecutive visits to $V$ are separated by at least the positive minimum of $\min_{v\ne w} d(v,w)$ and the shortest non-constant geodesic loop based at a point of $V$, so $\gamma$ meets only finitely many cone points on $[0,\pi/2]$. Near any cone point $i$ met at $s_0\in(0,\pi/2)$, the closed left half-disk $D^+_\epsilon(i)$ of angle $\pi$ develops isometrically onto a hemisphere cap $B^+_{S^2}(w_i,\epsilon)$ on whose cone $u$ is convex piecewise linear; approximating $\gamma$ by parallel interior chords $\gamma_\delta$ in $D^+_\epsilon(i)$ gives $\int(\psi''+\psi)f=\lim_{\delta\downarrow 0}\int(\psi''+\psi)f_\delta\ge 0$ for all nonnegative $\psi\in C_c^\infty$, so $f''+f\ge 0$ distributionally on $[0,\pi/2]$. Integrating against $\sin(\frac{\pi}{2}-s)\ge 0$ on $[0,\pi/2]$ gives $0\le f(\pi/2)-f'(0^+)$, and hence
\[
f_\xi'(0^+) \le f(\pi/2) \le M_*.
\]
By convexity of $u$ on $\cone(S_g,d)$, we have $f_\xi'(0^+)+f_{-\xi}'(0^+)\ge 0$ at smooth and dual-edge points, and $g(\theta)+g(\theta+\pi)\ge 0$ for $g(\theta):=\partial_r u|_{r=0}(\theta)$ at cone points as in~(3) below. Thus $-f_\xi'(0^+)\le f_{\xi'}(0^+)\le M_*$ for an opposite direction $\xi'$, so $|f_\xi'(0^+)|\le M_*$ for every unit direction $\xi$; in particular, $\|\nabla_{S^2} u(x)\|\le M_*$ on smooth brick interiors.

Now assume $V$ is an $r_1$-net and $h_i\le H_{\max}$ on $V$, and let $x_0\in S_g$ attain $M_*=u(x_0)$. If $x_0\in V$, then $M_*\le\cosh H_{\max}<(\cosh H_{\max})/\cos r_1$. If $x_0\notin V$, then $x_0$ is a smooth point of $(S_g,d)$, and convexity plus maximality of $u$ at $x_0$ forces every directional derivative $f_\xi'(0^+)=0$, because $f_\xi'(0^+)\le 0$, $f_{-\xi}'(0^+)\le 0$, and $f_\xi'(0^+)+f_{-\xi}'(0^+)\ge 0$. Choose $v\in V$ minimizing $\rho:=d(x_0,v)\le r_1<\pi/2$, and let $\gamma\colon[0,\rho]\to(S_g,d)$ be a shortest geodesic from $x_0$ to $v$. Because $\Int(\gamma)$ contains no point of $V$, $f(s):=u(\gamma(s))$ satisfies $f''+f\ge 0$ distributionally on $[0,\rho]$. Integrating against $\sin(\rho-s)\ge 0$ yields
\[
0 \le \int_0^\rho \sin(\rho-s)\bigl(f''(s)+f(s)\bigr)\,ds = f(\rho)-f(0)\cos\rho-f'(0^+)\sin\rho = u(v)-M_*\cos\rho,
\]
so $M_*\le\frac{\cosh H_{\max}}{\cos\rho}\le\frac{\cosh H_{\max}}{\cos r_1}=M_u$, and hence $\|\nabla_{S^2}u(x)\|\le M_*\le M_u$. In every brick $B_{wjk}$, $\|c_{\mathrm{vec}}\|^2=u(x)^2+\|\nabla_{S^2}u(x)\|^2\le 2M_u^2$, so the primal vertex $v$ satisfies $\sinh h(v)=\sqrt{\|c_{\mathrm{vec}}\|^2-1}\le\sqrt{2M_u^2-1}$. Because $v\in L_w$ satisfies $\sinh h(v)=\sinh h_w\cosh d_{\Hy^2}(p_w,v)$, every vertex $v$ of the developed boundary chain of $F_w$ satisfies $\cosh d_{\Hy^2}(p_w,v)\le\frac{\sqrt{2M_u^2-1}}{\sinh h_w}=:\cosh R$.

(3) On any smooth boundary edge $e=[A_a,A_b]\subset\partial T$ of length $l\le\Delta$, $f(s)=u(e(s))$ satisfies $f''+f\ge 0$ on $[0,l]$ with $f(0),f(l)\le\cosh H_{\max}$, so integrating against the spherical Green's function $G_l\ge 0$ gives $u|_e\le\frac{\cosh H_{\max}}{\cos(l/2)}\le\frac{\cosh H_{\max}}{\cos(\Delta/2)}$. Next, let $x_0\in T$ attain $M_T:=\max_T u$. If $x_0\in\partial T$, the bound holds directly. If $x_0\in\Int(T)$, whether $x_0$ is smooth, lies on a dual edge, or is an interior cone point with $\theta_{x_0}\ge 2\pi$, consider the radial directional derivative $g(\theta):=\partial_r u|_{r=0}(\theta)$ on $S^1_{\theta_{x_0}}$. Maximality gives $g(\theta)\le 0$ for all $\theta$, while convexity on $\cone(S_g,d)$ implies $g''+g\ge 0$ distributionally on $S^1_{\theta_{x_0}}$. Since $\theta_{x_0}\ge 2\pi>\pi$, integrating $g''+g\ge 0$ against $\sin(\phi-\theta)\ge 0$ on $[\theta,\theta+\pi]$ yields $g(\theta)+g(\theta+\pi)\ge 0$, forcing $g\equiv 0$. Now shoot a local geodesic $\gamma$ from $x_0$ inside $T$, turning at angle $\pi$ on the left at every interior cone point it meets. As long as $\gamma$ stays in $\Int(T)$, it is a local geodesic in the globally $\CAT(1)$ space $(T,d)$ of length less than $\pi$, hence globally minimizing with $d_T(x_0,\gamma(s))=s\le\diam(T,d)\le 2\Delta$; thus $\gamma$ cannot remain in $\Int(T)$ beyond length $2\Delta$, so there is a first exit time $L\in(0,2\Delta]$ with $\gamma([0,L))\subset\Int(T)$ and $b:=\gamma(L)\in\partial T$. Along $[0,L]$ we have $f''+f\ge 0$ and $f'(0^+)=0$, so integrating against $\sin(L-s)\ge 0$ gives $\frac{\cosh H_{\max}}{\cos(\Delta/2)}\ge u(b)\ge M_T\cos L\ge M_T\cos(2\Delta)$, establishing the bound on $\max_{S_g} u$, and hence on $\|\nabla_{S^2}u\|$ by~(2).

On any edge $e=(ij)$ of a compatible triangulation $\mathcal{T}_h$, $u$ is spherically linear on $e$ with endpoint values $u_i,u_j\ge\cosh h_{\min}$, so at the midpoint $m_e$ of $e$ we have $M_u\ge u(m_e)=\frac{u_i+u_j}{2\cos(\alpha_e/2)}\ge\frac{\cosh h_{\min}}{\cos(\alpha_e/2)}$, giving $\alpha_e\le 2\arccos(\cosh h_{\min}/M_u)<\pi$.
\end{proof}

We also record the perturbation of Lemma~\ref{lem:net-grad}(3) needed when removing cone points from coarse edges (Section~\ref{sec:surgery-clear}), where coarse boundary edges may carry a small total cone excess $\alpha_{\mathrm{edge}}$.

\begin{lemma}\label{lem:cone-edge-max}
In the setting of Lemma~\ref{lem:net-grad}(3), relax the smoothness of boundary edges $e\in E(\mathcal{T})$ by allowing each edge $e$ of length $l_e\le\Delta<\pi/8$ to contain interior cone points $p_1,\dots,p_r$ with excess angles $\alpha_\ell\ge 0$ on one chosen side of $e$, so that the interior angle at $p_\ell$ is $\pi+\alpha_\ell\ge\pi$ because $e$ is a geodesic segment, satisfying $\sum_{\ell=1}^r\alpha_\ell\le\alpha_{\mathrm{edge}}$. If $\Delta\,\alpha_{\mathrm{edge}}\le\frac{1}{4}\cos(2\Delta)$, then
\[
M_* := \max_{x\in S_g} u(x) \le \frac{4\cosh H_{\max}}{3\cos\Delta\cos(2\Delta)}, \qquad \|\nabla_{S^2} u(x)\| \le M_* \quad (\forall x\in S_g).
\]
\end{lemma}

\begin{proof}
The first assertion of Lemma~\ref{lem:net-grad}(2) gives $\|\nabla_{S^2}u(x)\|\le M_*$ globally on $S_g$. Consider the slope jump $f'(s_\ell^+)-f'(s_\ell^-)=g(0)+g(\pi+\alpha_\ell)$ of $f(s)=u(e(s))$ at any cone point $p_\ell\in\Int(e)$ with angle $\pi+\alpha_\ell$ on the chosen side. If $\alpha_\ell\ge\pi$, then $|g|\le M_*$ immediately gives $g(0)+g(\pi+\alpha_\ell)\ge -2M_*\ge -\alpha_\ell M_*$. If instead $\alpha_\ell\in[0,\pi)$, set $m:=\frac{\pi+\alpha_\ell}{2}\in[\frac{\pi}{2},\pi)$ and test $g''+g\ge 0$ on $(0,m)$ and $(m,\pi+\alpha_\ell)$ against the continuous nonnegative function $\psi(\phi):=\sin\phi$ on $[0,m]$ and $\psi(\phi):=\sin(\pi+\alpha_\ell-\phi)$ on $[m,\pi+\alpha_\ell]$. Integrating by parts on each open subinterval and using $\psi(m)=\cos(\frac{\alpha_\ell}{2})>0$ together with $g'(m^+)-g'(m^-)\ge 0$ yields
\begin{align*}
0 &\le \int_{(0,m)}\psi(\phi)\bigl(g''(\phi)+g(\phi)\bigr)\,d\phi + \int_{(m,\pi+\alpha_\ell)}\psi(\phi)\bigl(g''(\phi)+g(\phi)\bigr)\,d\phi \\
&= g(0)+g(\pi+\alpha_\ell)+2\sin\!\left(\frac{\alpha_\ell}{2}\right)g(m)+\cos\!\left(\frac{\alpha_\ell}{2}\right)\bigl(g'(m^-)-g'(m^+)\bigr) \\
&\le g(0)+g(\pi+\alpha_\ell)+2\sin\!\left(\frac{\alpha_\ell}{2}\right)g(m),
\end{align*}
so $g(0)+g(\pi+\alpha_\ell)\ge -2\sin(\frac{\alpha_\ell}{2})M_*\ge -\alpha_\ell M_*$.

Thus $f''+f\ge -\sum_{\ell=1}^r\alpha_\ell M_*\,\delta_{s_\ell}$ on $[0,l_e]$. Integrating against the nonnegative spherical Green's function $G_{l_e}(t,s)\le G_{l_e}(l_e/2,l_e/2)=\frac{1}{2}\tan(l_e/2)<\frac{l_e}{2}<\Delta$ (as $l_e\le\Delta<\pi/8$) and noting $\frac{\sin(l_e-t)+\sin t}{\sin l_e}=\frac{\cos(l_e/2-t)}{\cos(l_e/2)}\le\frac{1}{\cos(\Delta/2)}$ yields
\[
u|_e \le \frac{\cosh H_{\max}}{\cos(\Delta/2)} + \Delta\,\alpha_{\mathrm{edge}}\,M_*.
\]
Repeating the interior-maximum argument of Lemma~\ref{lem:net-grad}(3) inside each triangle $T$ gives $M_*\cos(2\Delta)\le\frac{\cosh H_{\max}}{\cos(\Delta/2)}+\Delta\,\alpha_{\mathrm{edge}}\,M_*$. Rearranging with $\Delta\,\alpha_{\mathrm{edge}}\le\frac{1}{4}\cos(2\Delta)$ and $\cos(\Delta/2)>\cos\Delta$ gives $M_*\le\frac{4\cosh H_{\max}}{3\cos\Delta\cos(2\Delta)}$.
\end{proof}

\subsection{The Klein-area identity}\label{sec:stab-klein}
Evaluating $-M$ on the scaling velocity vector $x_i:=\coth h_i$ (corresponding to $u_i(t)=e^t u_i$) cancels the $\sin\alpha_e$ denominator identically. For every oriented half-edge $\vec e=(1\to 2)$, with loop edges counted twice to match the factor $2(\cosh a_e-1)w_e$ in $M_{ii}$, direct algebra from Section~\ref{sec:var-bricks} gives
\begin{align*}
\cosh(a_{12})\coth(h_1) - \coth(h_2)
&= \frac{(\cosh h_1\cosh h_2-\cos\alpha_{12})\cosh h_1-\cosh h_2\sinh^2 h_1}{\sinh^2 h_1\sinh h_2} \\
&= \frac{\cosh h_2-\cos\alpha_{12}\cosh h_1}{\sinh^2 h_1\sinh h_2} = \frac{\sin\alpha_{12}\sinh h_{12}}{\sinh h_1\sinh h_2}.
\end{align*}
Multiplying by $w_{12}=\frac{\tanh h_{123}+\tanh h_{124}}{\sin\alpha_{12}\cosh h_{12}\cosh h_{21}}$ and using $\sinh h_2\cosh h_{21}=\sinh h_1\cosh h_{12}=R_{12}$, we obtain for every vertex $i\in V$:
\begin{equation}\label{eq:klein-id}
(-M\cdot\coth h)_i = \sum_{\vec e=(i\to j)} w_e\bigl(\cosh a_e\coth h_i-\coth h_j\bigr) = \frac{2}{\sinh^2 h_i}\sArea_{\mathrm{Klein}}(F_i),
\end{equation}
where $\sArea_{\mathrm{Klein}}(F_i)$ is the signed Euclidean area of the developed face $F_i$ in the Klein disk $\D^2$ centered at $O=p_i$ (Lemma~\ref{lem:klein-cut}). When $\kappa_i=0$ ($\omega_i=2\pi$), Lemma~\ref{lem:klein-cut} shows that $F_i$ develops to a simple, closed, convex Euclidean polygon $\widehat{F}_i\subset\D^2$ oriented counterclockwise, so Green's theorem gives
\[
\sArea_{\mathrm{Klein}}(F_i) = \Area_{\mathrm{Klein}}(\widehat{F}_i) > 0,
\]
regardless of whether $p_i\in F_i$ or $p_i\notin F_i$.

\begin{remark}\label{rem:neg-klein}
Unlike the spherical link inequality for induced metrics~\cite[Lemma~5.1.1]{Pro23}, $\sArea_{\mathrm{Klein}}(F_w)$ can become strictly negative when $\kappa_w>0$ is large and $p_w\notin F_w$: for instance, taking $\omega_w=3\pi/2$ ($\kappa_w=\pi/2$) and vertices $v_1=(0.99,0.14)$, $v_2=(0.2,-0.2)$, $v_3=(-0.14,-0.99)$ in $\D^2$ along the $3$-edge chain $v_1\to v_2\to v_3\to v_1'=(0.14,-0.99)$, where $v_1'$ is the $90^\circ$ clockwise rotation of $v_1$, yields a valid face with $\theta_w\approx 391.6^\circ>2\pi$ ($A^*_w\approx 31.6^\circ>0$) yet $\sArea_{\mathrm{Klein}}(F_w)\approx -0.0874<0$. Lemma~\ref{lem:klein-cut}(2) shows that this sign reversal can occur only once $\kappa_w$ already exceeds $2\cosh^{-3}(R)A^*_w$, which allows an ODE comparison barrier in Theorem~\ref{thm:stab} below.
\end{remark}

\subsection{The stability estimate}\label{sec:stab-main}

\begin{theorem}\label{thm:stab}
Let $d\in D_{sc}(V)$ on $S_g$ ($g\ge 2$, $\sysc(d)>2\pi$) whose vertex set $V$ is an $r_1$-net in $(S_g,d)$ for some $r_1\in(0,\pi/2)$. Let $P^1=P(d,V,h^1)$ be the unique genuine convex Fuchsian polyhedron realizing $(S_g,d)$ ($\kappa(h^1)=0$), and let $P^2=P(d,V,h^2)$ be any convex Fuchsian dual cone-manifold on $(S_g,d)$ ($h^2\in\mathcal{H}(d)$). Suppose $W\subseteq V$ is a nonempty subset with $h^2_w<h^1_w$ for all $w\in W$, and let $H_{\max}\ge\max_{v\in V} h^1_v$, $0<h_{\min,W}\le\min_{w\in W} h^2_w$, $A^*_{\mathrm{tot}}\ge\Area(S_g,d)+4\pi(g-1)$, and
\[
A^*_W := \sum_{w\in W} A^*_w > 0, \qquad \tau := \min_{w\in W}\ln\frac{\cosh h^1_w}{\cosh h^2_w} > 0.
\]
Set
\begin{gather*}
M_u := \frac{\cosh H_{\max}}{\cos r_1}, \qquad \cosh R := \frac{\sqrt{2M_u^2-1}}{\sinh h_{\min,W}}, \\
C_1 := \frac{2\cosh^{-3}(R)}{\sinh^2 H_{\max}} > 0, \qquad \tilde C_2 := \max\!\left(\frac{1}{\sinh^2 h_{\min,W}},\ \frac{2C_1 A^*_{\mathrm{tot}}}{\pi}\right).
\end{gather*}
Then
\[
F(P^1) - F(P^2) \;\ge\; \frac{C_1}{\tilde C_2}\,A^*_W\left(\tau - \frac{1-e^{-\tilde C_2\tau}}{\tilde C_2}\right) \;>\; 0.
\]
In particular, $C_1$ and $\tilde C_2$ depend solely on $(H_{\max},h_{\min,W},r_1,A^*_{\mathrm{tot}})$ and are independent of the combinatorics of $d$ and of $|V|$.
\end{theorem}

\begin{proof}
For each $t\in[0,\tau]$, define the upper-constrained admissible set
\[
\mathcal{H}^-(t) := \bigl\{h\in\mathcal{H}(d) : \cosh h_w \le e^{-t}\cosh h^1_w \ \forall w\in W\bigr\}.
\]
Notice that $h^2\in\mathcal{H}^-(t)$ for all $t\in[0,\tau]$, so $\mathcal{H}^-(t)\ne\emptyset$.

Fix $t_0\in(0,\tau]$, and choose $\eps_0\in(0,\min(h_{\min,W},\min_V h^2))$ small enough that $h_i\le\eps_0$ implies $\kappa_i>\pi$ on $\mathcal{H}(d)$ (Section~\ref{sec:var-bdry}). Let $D>\max(D(d,H_{\max}),\max_V h^2)$, where $D(d,H_{\max})$ is given by Proposition~\ref{prop:large-h}. On the nonempty compact set $\mathcal{H}^-(t_0)\cap[\eps_0,D]^V$, $F$ attains a maximum at some $\check h$. Since $\eps_0<h_{\min,W}\le\arccosh(e^{-t_0}\cosh h^1_w)$, the upper constraints on $W$ are inactive at $h_i=\eps_0$, so the boundary behavior in Section~\ref{sec:var-bdry} prevents $\check h$ from touching $\{h_i=\eps_0\}$. By Proposition~\ref{prop:large-h}, $\check h$ cannot touch $\{\max_V h=D\}$, and by Section~\ref{sec:var-bdry} it cannot lie on $\partial\mathcal{H}(d)$, since lowering $u_i\mapsto e^{-\xi}u_i$ on $N=\{i:\kappa_i<0\}$ remains inside $\mathcal{H}^-(t_0)$ and strictly increases $F$. Hence $\check h\in\Int\mathcal{H}(d)\cap\mathcal{H}^-(t_0)$, and first-order optimality yields
\[
\check\kappa_v = 0 \quad (\forall v\in V\setminus W), \qquad \check\kappa_w \ge 0 \quad (\forall w\in W), \qquad \cosh\check h_w = e^{-t_0}\cosh h^1_w \text{ whenever } \check\kappa_w>0.
\]
Since any maximizer on a larger truncation $\mathcal{H}^-(t_0)\cap[\eps_0',D']^V$ satisfies the same boundary repulsion, $\check h$ is a global maximizer of $F$ on all of $\mathcal{H}^-(t_0)$; in particular, $F(P^2)\le F(\check h)$.

Define the active constraint set $A(t_0):=\{w\in W:\check\kappa_w>0\}$. Note that $A(t_0)\ne\emptyset$: otherwise $\check\kappa\equiv 0$, forcing $\check h=h^1$ by Theorem~\ref{thm:var} and contradicting $\cosh\check h_w\le e^{-t_0}\cosh h^1_w<\cosh h^1_w$. Consider the system for $h(t)\in\Int\mathcal{H}(d)$ as $t$ decreases from $t_0$:
\[
\cosh h_w(t) = e^{-t}\cosh h^1_w \quad (w\in A), \qquad \kappa_v(h(t)) = 0 \quad (v\in V\setminus A).
\]
At $h(t)\in\Int\mathcal{H}(d)$, Proposition~\ref{prop:hess} guarantees $M(h(t))<0$, so the principal submatrix $M_{V\setminus A,V\setminus A}$ is strictly negative definite and hence invertible. By the Implicit Function Theorem, $h(t)$ continues uniquely as a $C^1$ curve backward in $t$ with $A(t)=A$ constant until either some $\kappa_w(t)$ hits $0$---upon which we remove $w$ from $A$ and continue with the strictly smaller active set---or $t$ approaches a maximal backward endpoint $t_*\ge-\infty$.

Along any smooth segment of $h(t)$ where $A\ne\emptyset$ is constant, we claim that $\dot h_v(t)<0$ for all $v\in V$. On $A$, we have $\dot h_w=-\coth h_w<0$, while on $V\setminus A$, $(M\cdot\dot h)_v=\dot\kappa_v=0$. Let $v_0\in V$ attain $\max_{v\in V}\dot h_v$. If $\dot h_{v_0}\ge 0$, then $v_0\notin A$, so
\[
0 = (M\cdot\dot h)_{v_0} = \sum_{u\ne v_0} M_{v_0 u}(\dot h_u-\dot h_{v_0}) + \Bigl(\sum_{u\in V} M_{v_0 u}\Bigr)\dot h_{v_0} \le 0,
\]
since $M_{v_0 u}\ge 0$ for $u\ne v_0$ and $\sum_u M_{v_0 u}<0$. Equality forces $\dot h_{v_0}=0$ and $\dot h_u=0$ for every neighbor $u$ of $v_0$ in the strict-edge graph $\{\ell_e>0\}$. Since $h(t)\in\Int\mathcal{H}(d)$, every face of $\mathcal{R}(P(h(t)))$ is a strictly convex polygon, so the strict-edge graph is connected; iterating propagates $\dot h_u=0$ to all of $V$, contradicting $\dot h_w=-\coth h_w<0$ on $A\ne\emptyset$. Thus $\dot h_v(t)<0$ for all $v\in V$.

Moreover, $0<-\dot h_v(t)<\coth h_v(t)$ for all $v\in V\setminus A$. Set $z_v:=\dot h_v+\coth h_v$; then $z_w=0$ on $A$. At every $v\in V\setminus A$, we have $\kappa_v(h(t))=0$, so~\eqref{eq:klein-id} gives $(-M\cdot\coth h)_v=\frac{2}{\sinh^2 h_v}\Area_{\mathrm{Klein}}(\widehat{F}_v)>0$, and therefore
\[
(M\cdot z)_v = (M\cdot\dot h)_v + (M\cdot\coth h)_v = -\frac{2}{\sinh^2 h_v}\Area_{\mathrm{Klein}}(\widehat{F}_v) < 0 \qquad (\forall v\in V\setminus A).
\]
Let $v_0\in V$ attain $\min_{v\in V} z_v$. If $z_{v_0}\le 0$ and $v_0\in V\setminus A$, then $(M\cdot z)_{v_0}=\sum_{u\ne v_0} M_{v_0 u}(z_u-z_{v_0})+(\sum_u M_{v_0 u})z_{v_0}\ge 0$, contradicting $(M\cdot z)_{v_0}<0$. Hence $z_v>0$ for all $v\in V\setminus A$, proving $0<-\dot h_v(t)<\coth h_v(t)$ on $V\setminus A$.

As an immediate consequence, for every $w\in A$, since $M_{wu}\ge 0$ and $z_u>0$ on $V\setminus A$,
\begin{equation}\label{eq:kdot}
\dot\kappa_w(t) = (M\cdot\dot h)_w = (-M\cdot\coth h)_w + \sum_{u\in V\setminus A} M_{wu} z_u \;\ge\; \frac{2}{\sinh^2 h_w(t)}\sArea_{\mathrm{Klein}}\bigl(F_w(t)\bigr).
\end{equation}
At any instant where $\kappa_w(t)$ hits $0$, we have $\sArea_{\mathrm{Klein}}(F_w(t))=\Area_{\mathrm{Klein}}(\widehat{F}_w(t))>0$, so $\dot\kappa_w(t)>0$. Going backward in $t$, $\kappa_w(t)$ can therefore leave $A$ at most once (at most $|W|$ switches in total) and can never re-enter.

As $t$ decreases, $\dot h_v<0$ implies that each coordinate $h_v(t)$ is strictly increasing, so $h_v(t)\ge\min_V\check h>0$ remains uniformly bounded away from $0$. Meanwhile, on any compact interval $[t_1,t_0]$ with $A(t)\ne\emptyset$, every $w\in A(t)$ satisfies $\cosh h_w(t)=e^{-t}\cosh h^1_w\le e^{-t_1}\cosh H_{\max}$. Because $\kappa_i(h(t))\ge 0$ for all $i\in V$, Proposition~\ref{prop:large-h} applied with $W_{\mathrm{eff}}=A(t)$ and $H_0=\arccosh(e^{-t_1}\cosh H_{\max})$ implies $\max_V h(t)\le D(d,H_0)$. By monotonicity, $\lim_{t\downarrow t_*} h(t)$ exists, and by Lemma~\ref{lem:non-obs} the limit remains in $\Int\mathcal{H}(d)$, bounded away from $\partial\mathcal{H}(d)$. Hence $h(t)$ neither blows up nor hits $\partial\mathcal{H}(d)$ at finite $t$, and continues backward until $A(t)$ becomes empty. Moreover, $A(t)$ cannot stay nonempty as $t\to-\infty$: otherwise for $w\in A(t)$ we would have $h_w(t)=\arccosh(e^{-t}\cosh h^1_w)\to+\infty$ while $\kappa_i(h(t))\ge 0$ for all $i\in V$, contradicting the last assertion of Proposition~\ref{prop:large-h} once $\max_V h(t)\ge D(d,0)$.

Therefore there is a finite time $\check t_0<t_0$ at which the last vertex exits $A(t)$, giving $\kappa(h(\check t_0))=0$ and hence $h(\check t_0)=h^1$ by Theorem~\ref{thm:var}. Tracing $h(t)$ forward from $\check t_0$ to $t_0$, for the last vertex $w_0$ exiting $A$ at $\check t_0$ we have $e^{\check t_0}\cosh h_{w_0}(\check t_0)=\cosh h^1_{w_0}=\cosh h_{w_0}(\check t_0)$, forcing $\check t_0=0$. On $(0,t_0]$, for every $w\in W\setminus A(t)$, the bound $-\dot h_w(t)<\coth h_w(t)$ gives $\frac{d}{dt}\ln\cosh h_w(t)>-1$, so $e^t\cosh h_w(t)$ is strictly increasing on $(0,t_0]$. If any $w\in W$ failed to lie in $A(t)$ on some subinterval of $(0,t_0]$, then $e^t\cosh h_w(t)$ would strictly increase from $\cosh h^1_w$ at $t=0$, giving $e^{t_0}\cosh\check h_w>\cosh h^1_w$ and contradicting $\check h\in\mathcal{H}^-(t_0)$. Hence $\check t_0=0$ and $A(t)=W$ identically on $(0,t_0]$.

The backward continuation from any maximizer $\check h$ on $\mathcal{H}^-(\tau)$ reaches $h(0)=h^1$ with $A\equiv W$ on $(0,\tau]$. Since $M_{V\setminus W,V\setminus W}(h^1)<0$ is invertible, forward uniqueness of the Implicit Function Theorem solution starting from $h^1$ with $A\equiv W$ holds on $[0,\tau]$, showing that $h(t)$ is $C^1$ on $[0,\tau]$ and $\check h=h(\tau)$ is the unique maximizer on $\mathcal{H}^-(\tau)$. Moreover, by the definition of $\tau=\min_{w\in W}\ln(\cosh h^1_w/\cosh h^2_w)$, every $w\in W$ satisfies $\cosh h_w(\tau)=e^{-\tau}\cosh h^1_w\ge\cosh h^2_w\ge\cosh h_{\min,W}$. Since $\dot h_v<0$ for all $v\in V$, we obtain
\begin{gather*}
h_{\min,W} \le h_w(\tau) \le h_w(t) \le h^1_w \le H_{\max} \qquad (\forall w\in W,\ t\in[0,\tau]), \\
h_v(t) \le h^1_v \le H_{\max} \qquad (\forall v\in V,\ t\in[0,\tau]).
\end{gather*}

Because $V$ is an $r_1$-net in $(S_g,d)$ and $h_v(t)\le H_{\max}$ for all $v\in V$ and $t\in[0,\tau]$, Lemma~\ref{lem:net-grad}(2) implies that for every $w\in W$ and $t\in[0,\tau]$, all vertices of the developed boundary chain of $F_w(t)$ lie in $B_{\Hy^2}(p_w,R)$ with $\cosh R=\frac{\sqrt{2M_u^2-1}}{\sinh h_{\min,W}}$. Define the comparison curve
\[
y_w(t) := \frac{C_1}{\tilde C_2}\,A^*_w\bigl(1-e^{-\tilde C_2 t}\bigr), \qquad t\in[0,\tau],
\]
and for any $\delta\in(0,1)$ set $z_\delta(t):=(1-\delta)y_w(t)$. Then $z_\delta(0)=0=\kappa_w(0)$, and for all $t\ge 0$,
\[
0 \le z_\delta(t) < y_w(t) < \frac{C_1}{\tilde C_2}\,A^*_w \le \frac{\pi}{2}\cdot\frac{A^*_w}{A^*_{\mathrm{tot}}} \le \frac{\pi}{2} < \pi.
\]
At $t=0$, $\kappa_w(0)=0<\pi$, so~\eqref{eq:kdot} and Lemma~\ref{lem:klein-cut}(2) give $\dot\kappa_w(0)\ge\frac{2\cosh^{-3}(R)}{\sinh^2 h^1_w}A^*_w\ge C_1 A^*_w>(1-\delta)C_1 A^*_w=\dot z_\delta(0)$, whence $\kappa_w(t)>z_\delta(t)$ for small $t>0$. Suppose there were a first time $t_1\in(0,\tau]$ with $\kappa_w(t_1)=z_\delta(t_1)$. Since $\kappa_w(t_1)=z_\delta(t_1)<\pi/2<\pi$,~\eqref{eq:kdot} and Lemma~\ref{lem:klein-cut}(2) apply directly at $t_1$ and give
\begin{align*}
\dot\kappa_w(t_1) &\ge \frac{2}{\sinh^2 h_w(t_1)}\left(\cosh^{-3}(R)\,A^*_w - \frac{1}{2}\kappa_w(t_1)\right)
\ge C_1 A^*_w - \frac{1}{\sinh^2 h_{\min,W}}\kappa_w(t_1) \\
&\ge C_1 A^*_w - \tilde C_2 z_\delta(t_1) > (1-\delta)\bigl(C_1 A^*_w - \tilde C_2 y_w(t_1)\bigr) = \dot z_\delta(t_1),
\end{align*}
contradicting $\dot\kappa_w(t_1)\le\dot z_\delta(t_1)$ at a first crossing. Hence $\kappa_w(t)>(1-\delta)y_w(t)$ for all $t\in(0,\tau]$ and all $\delta\in(0,1)$; letting $\delta\downarrow 0$ yields $\kappa_w(t)\ge y_w(t)$ for all $t\in[0,\tau]$ and all $w\in W$.

Along $h(t)$, since $\coth h_w>1$, we have
\[
\dot F(h(t)) = \sum_{w\in W}\kappa_w(t)\dot h_w(t) = -\sum_{w\in W}\kappa_w(t)\coth h_w(t) \le -\sum_{w\in W}\kappa_w(t).
\]
Integrating from $0$ to $\tau$ and using $F(P^2)\le F(h(\tau))$ gives
\[
F(P^1) - F(P^2) \ge F(h(0)) - F(h(\tau)) \ge \int_0^\tau \sum_{w\in W} y_w(t)\,dt = \frac{C_1}{\tilde C_2}\,A^*_W\left(\tau - \frac{1-e^{-\tilde C_2\tau}}{\tilde C_2}\right) > 0.\qedhere
\]
\end{proof}
\section{Polyhedral Approximation and Transport}\label{sec:approx}

\subsection{Circumscribed approximation and sequential shaving}\label{sec:approx-shave}
Let $K\subset\Hy^3$ be a $\Gamma$-invariant Fuchsian convex set with slab bounds $N_\eps(P_0)\cap H^+_{P_0}\subset K\cap H^+_{P_0}\subset N_H(P_0)\cap H^+_{P_0}$ and dual metric $(S_g,d)$, and let $V(\mathcal{T})=\{A_1,\dots,A_{N_{\mathcal{T}}}\}\subset S_g$ be a fixed finite subset.

\begin{proposition}\label{prop:shaving}
There exists a sequence of $\Gamma$-invariant convex Fuchsian polyhedra $\{\widetilde{K}_m\}_{m\ge 1}$ with uniform slab bounds $N_{\eps/2}(P_0)\cap H^+_{P_0}\subset\widetilde{K}_m\cap H^+_{P_0}\subset N_{H+1}(P_0)\cap H^+_{P_0}$ such that, letting $\Phi_m:=q_{\widetilde{K}_m}^{-1}\circ q_K\colon\Sigma^+(K)\to\Sigma^+(\widetilde{K}_m)$ be the foot-matching homeomorphism and $\widetilde{d}_m^{\mathrm{pull}}:=\Phi_m^* d_{\widetilde{K}_m}$ the pulled-back dual metric on $S_g$:
\begin{enumerate}[label=(\arabic*)]
\item $\widetilde{K}_m\to K$ in Hausdorff distance on compact subsets of $\Hy^3$, $h_{\widetilde{K}_m}\circ\Phi_m\to h_K$ uniformly on $S_g$, $\widetilde{d}_m^{\mathrm{pull}}\to d$ uniformly on $S_g\times S_g$, $|\cdot|_{\widetilde{d}_m^{\mathrm{pull}}}\rightharpoonup|\cdot|_d$, $\omega_{\widetilde{d}_m^{\mathrm{pull}}}\rightharpoonup\omega_d$, $\mu_{\widetilde{d}_m^{\mathrm{pull}}}\rightharpoonup\mu_d$ weakly, $\liminf_{m\to\infty}\sysc(\widetilde{d}_m^{\mathrm{pull}})\ge\sysc(d)>2\pi$, and $\sysc(\widetilde{d}_m^{\mathrm{pull}})>2\pi$ for every $m$;
\item every point $A\in V(\mathcal{T})$ is a strict cone point of $\widetilde{d}_m^{\mathrm{pull}}$, that is, $V(\mathcal{T})\subset V(\widetilde{d}_m^{\mathrm{pull}})$ and $A^*_A(\widetilde{d}_m^{\mathrm{pull}})>0$ for every $m$;
\item for every $A\in V(\mathcal{T})$, $\liminf_{m\to\infty} A^*_A(\widetilde{d}_m^{\mathrm{pull}})\ge A^*_A(d)$.
\end{enumerate}
\end{proposition}

\begin{proof}
Choose finite $\mu_m$-dense subsets $V_m\subset(S_g,d)$ ($\mu_m\to 0$) with $V(\mathcal{T})\subset V_m$, let $\widetilde{V}_m\subset\Sigma^+(K)$ be the $\Gamma$-invariant lift of $V_m$, and form the unshaved circumscribed Fuchsian polyhedra
\[
K_m := \bigcap_{\pi\in\widetilde{V}_m} H^-_\pi \supset K.
\]
Because $q_K\colon\Sigma^+(K)\to P_0$ is a $\Gamma$-equivariant homeomorphism and $\mu_m\to 0$, the feet $q_K(\widetilde{V}_m)$ become $\eta_m$-dense in $P_0$ ($\eta_m\to 0$). Every $x\in K_m\cap H^+_{P_0}$ over $q=q(x)\in P_0$ satisfies $\langle x,\cosh(h_K(\pi))\,n_0+\sinh(h_K(\pi))\,q(\pi)\rangle\le 0$ for all $\pi\in\widetilde{V}_m$, hence $\tanh d_{\Hy^3}(x,P_0)\le\tanh(h_K(\pi))\cosh d_{P_0}(q,q(\pi))$. Choosing $\pi\in\widetilde{V}_m$ with $d_{P_0}(q,q(\pi))\le\eta_m\to 0$ shows $K_m\subset N_{H+1}(P_0)\cap H^+_{P_0}$ for large $m$ and $K_m\to K$ in Hausdorff distance on compact subsets of $\Hy^3$.

Fix one lift $\tilde A_r\in\Sigma^+(K)$ per $A_r\in V(\mathcal{T})$ with foot $q_r:=q_K(\tilde A_r)\in P_0$. For every $A_s\in V(\mathcal{T})$ with $A^*_{A_s}(d)>0$, the unshaved polyhedron $K_m\supset K$ shares the supporting plane $\tilde A_s$, so its face $F_m(A_s):=\tilde A_s\cap K_m$ contains $F(A_s):=\tilde A_s\cap K$ and already has hyperbolic area $\Area_{\Hy^2}(F_m(A_s))\ge A^*_{A_s}(d)>0$.

Let $D_0=D_0(H,\eps)>0$ be a constant so large that any point $x\in N_{H+1}(P_0)\cap H^+_{P_0}$ and any point $p=\sinh(h)\,n_0+\cosh(h)\,q_0$ ($q_0\in P_0$, $h\in[\eps/2,H+1]$) satisfying $\cosh d_{P_0}(q(x),q_0)\le\tanh(H+1)/\tanh(\eps/2)$ have $d_{\Hy^3}(x,p)\le D_0$. Set $\delta_m:=\min\bigl(\frac{1}{m N_{\mathcal{T}}},\frac{\eps}{2N_{\mathcal{T}}}\bigr)$ and choose $\epsilon_{\max}(m)>0$ so small that $\arcsinh(\sinh(\epsilon_{\max}(m))\cosh D_0)<\delta_m$.

Now perform $\Gamma$-equivariant sequential shaving. Set $K^{(0)}:=K_m$. Recursively for $r=1,\dots,N_{\mathcal{T}}$, let $\pi^{(r)}$ be the unique supporting plane of $K^{(r-1)}$ with foot $q_r$ (Proposition~\ref{prop:dome}(1)), with height $h_r:=h(K^{(r-1)},q_r)\in[\eps/2,H+1]$ and nearest point $p_r:=\sinh(h_r)\,n_0+\cosh(h_r)\,q_r\in\pi^{(r)}$, and let $\mathcal{A}_{r-1}\subseteq\{1,\dots,N_{\mathcal{T}}\}$ be the set of indices $s$ whose supporting plane with foot $q_s$ already cuts out a $2$-dimensional facet $F_s^{(r-1)}$ of strictly positive hyperbolic area on $\partial^+K^{(r-1)}$.

If $r\in\mathcal{A}_{r-1}$, no shaving is needed: we set $\epsilon_r:=0$ and $K^{(r)}:=K^{(r-1)}$. Suppose instead that $r\notin\mathcal{A}_{r-1}$. By induction from the inner-ball bound proved below, $\{x:B_{\Hy^3}(x,(r-1)\delta_m)\subset K_m\}\subset K^{(r-1)}$ with $(r-1)\delta_m<\eps/2$, so $h_r\ge\eps-(r-1)\delta_m>\eps/2$ and the interval $(0,\min(\epsilon_{\max}(m),h_r-\eps/2))$ is nonempty. For $\epsilon\in(0,\min(\epsilon_{\max}(m),h_r-\eps/2))$, let $\pi^{(r)}_\epsilon$ be the plane with foot $q_r$ at height $h_r-\epsilon$, and define
\[
K^{(r)}_\epsilon := K^{(r-1)}\cap\bigcap_{\gamma\in\Gamma} H^-_{\gamma\cdot\pi^{(r)}_\epsilon}.
\]
Because $K^{(r)}_\epsilon$ is a $\Gamma$-invariant convex Fuchsian polyhedron (a locally finite intersection of half-spaces), it equals the intersection of the closed half-spaces bounded by its $2$-dimensional facets. Since $\pi^{(r)}$ touches $K^{(r-1)}$ at a point $z_r\notin H^-_{\pi^{(r)}_\epsilon}$, we have $K^{(r)}_\epsilon\subsetneq K^{(r-1)}$, so $\partial^+K^{(r)}_\epsilon$ must have at least one $2$-dimensional facet not lying in a facet plane of $K^{(r-1)}$, hence lying in $\gamma\cdot\pi^{(r)}_\epsilon$ for some $\gamma\in\Gamma$. By $\Gamma$-invariance, $F_r^{(r)}:=\pi^{(r)}_\epsilon\cap K^{(r)}_\epsilon$ is a $2$-dimensional facet of strictly positive hyperbolic area whose supporting plane has foot $q_r$.

Moreover, for every $s\in\mathcal{A}_{r-1}$, since $A_s\ne A_r$ on $S_g=P_0/\Gamma$, we have $q(\gamma\cdot\pi^{(r)})=\gamma q_r\ne q_s$ for all $\gamma\in\Gamma$. Thus every translate $\gamma\cdot\pi^{(r)}$ is distinct from the facet plane of $F_s^{(r-1)}$ and intersects $F_s^{(r-1)}$ in a set of $2$-dimensional hyperbolic area~$0$, with only finitely many $\gamma\in\Gamma$ meeting the compact $1$-neighborhood of $F_s^{(r-1)}$. By dominated convergence as $\epsilon\downarrow 0$, $\Area_{\Hy^2}(F_s^{(r-1)}\cap K^{(r)}_\epsilon)\to\Area_{\Hy^2}(F_s^{(r-1)})$. Choose $\epsilon_r\in(0,\min(\epsilon_{\max}(m),h_r-\eps/2))$ small enough that for every $s\in\mathcal{A}_{r-1}$,
\[
\Area_{\Hy^2}\bigl(F_s^{(r-1)}\cap K^{(r)}_{\epsilon_r}\bigr) > \max\!\left(\frac{1}{2}\Area_{\Hy^2}\bigl(F_s^{(r-1)}\bigr),\ \Area_{\Hy^2}\bigl(F_s^{(r-1)}\bigr)-\frac{1}{m N_{\mathcal{T}}}\right) > 0,
\]
and set $K^{(r)}:=K^{(r)}_{\epsilon_r}$.

For each step $r$, writing $N$ and $N_\epsilon$ for the outward unit normals of $\pi^{(r)}$ and $\pi^{(r)}_\epsilon$ gives $N_\epsilon=\cosh(\epsilon)\,N-\sinh(\epsilon)\,p_r$. Suppose $B_{\Hy^3}(x,\delta_m)\subset K^{(r-1)}$ and, for contradiction, $\langle x,N_{\epsilon_r}\rangle>0$. Since $\langle\cdot,N_{\epsilon_r}\rangle<0$ on $H^-_{P_0}$, we have $x\in K^{(r-1)}\cap H^+_{P_0}\subset N_{H+1}(P_0)$, whence $\cosh d_{P_0}(q(x),q_r)<\tanh(H+1)/\tanh(\eps/2)$ and therefore $d_{\Hy^3}(x,p_r)\le D_0$. Because $B_{\Hy^3}(x,\delta_m)\subset K^{(r-1)}$, we also have $-\langle x,N\rangle=\sinh d_{\Hy^3}(x,\pi^{(r)})\ge\sinh\delta_m$, so
\[
\langle x,N_{\epsilon_r}\rangle = \cosh(\epsilon_r)\langle x,N\rangle - \sinh(\epsilon_r)\langle x,p_r\rangle \le -\cosh(\epsilon_r)\sinh\delta_m + \sinh(\epsilon_r)\cosh D_0 < 0
\]
by our choice of $\epsilon_{\max}(m)$, a contradiction. The same holds for every $\gamma\cdot\pi^{(r)}_{\epsilon_r}$ by $\Gamma$-invariance, so $\{x:B_{\Hy^3}(x,\delta_m)\subset K^{(r-1)}\}\subset K^{(r)}$. Setting $\widetilde{K}_m:=K^{(N_{\mathcal{T}})}$, induction over $r=1,\dots,N_{\mathcal{T}}$ yields
\[
\bigl\{x\in\Hy^3 : B_{\Hy^3}(x,N_{\mathcal{T}}\delta_m)\subset K_m\bigr\} \subset \widetilde{K}_m \subset K_m.
\]
Since $N_{\mathcal{T}}\delta_m=\min(1/m,\eps/2)$ and $K\subset K_m$ contains $H^-_{P_0}\cup(N_\eps(P_0)\cap H^+_{P_0})$, this implies both $N_{\eps/2}(P_0)\cap H^+_{P_0}\subset\widetilde{K}_m\cap H^+_{P_0}\subset N_{H+1}(P_0)\cap H^+_{P_0}$ and $\{x:B_{\Hy^3}(x,1/m)\subset K\}\subset\widetilde{K}_m\subset K_m$, so $\widetilde{K}_m\to K$ in Hausdorff distance on compact subsets of $\Hy^3$.

By induction, every $A_r\in V(\mathcal{T})$ has a $2$-dimensional facet on $\partial^+\widetilde{K}_m$ whose supporting plane has foot $q_r=q_K(\tilde A_r)$, so $\Phi_m(\tilde A_r)$ is a strict cone point of $\widetilde{d}_m$ and $A_r\in V(\widetilde{d}_m^{\mathrm{pull}})$ with $A^*_{A_r}(\widetilde{d}_m^{\mathrm{pull}})>0$. At every atom $A_s\in V(\mathcal{T})$ of $\mu_d$, we had $s\in\mathcal{A}_0$, so $\epsilon_s=0$ and its facet plane stayed fixed at $\tilde A_s$; each of the at most $N_{\mathcal{T}}$ shaving steps reduced its area by less than $\frac{1}{m N_{\mathcal{T}}}$, giving
\[
A^*_{A_s}\bigl(\widetilde{d}_m^{\mathrm{pull}}\bigr) > \Area_{\Hy^2}\bigl(F_m(A_s)\bigr) - \frac{1}{m} \ge A^*_{A_s}(d) - \frac{1}{m}.
\]
For non-atoms ($A^*_{A_s}(d)=0$), $A^*_{A_s}(\widetilde{d}_m^{\mathrm{pull}})>0=A^*_{A_s}(d)$ holds trivially. This proves~(2) and~(3), and Lemma~\ref{lem:conv} (with~\cite[Lemma~2.7]{FI11}) establishes~(1).
\end{proof}

\begin{corollary}\label{cor:edge-excess}
Let $\mathcal{T}$ be a strictly short geodesic triangulation of $(S_g,d)$ with all edge lengths less than $\min(\pi,\sysess(d))$, all triangle angles in $(0,\pi)$, and $\mu_d(\Int(e))=0$ for every $e\in E(\mathcal{T})$. Let $\widetilde{d}_m^{\mathrm{pull}}$ be the pulled-back dual metrics of Proposition~\ref{prop:shaving} for $V(\mathcal{T})$. Then for all sufficiently large $m$, joining the endpoints of each $e\in E(\mathcal{T})$ by the unique $\widetilde{d}_m^{\mathrm{pull}}$-shortest path $\psi_m(e)$ realizes $\mathcal{T}$ as a strictly short geodesic triangulation of $(S_g,\widetilde{d}_m^{\mathrm{pull}})$ with $l_e(\widetilde{d}_m^{\mathrm{pull}})\to l_e(d)$. Moreover, $\liminf_{m\to\infty}\angle_{\widetilde{d}_m^{\mathrm{pull}}}(T,A)\ge\angle_d(T,A)$ at every corner $A$ of every $T\in\mathcal{T}$, $\limsup_{m\to\infty} A^*(T,\widetilde{d}_m^{\mathrm{pull}})\le A^*(T,d)$ for every $T\in\mathcal{T}$, and the total excess of all cone points on open edges satisfies
\[
A^*_{\mathrm{edge}}(m) := \sum_{e\in E(\mathcal{T})}\sum_{p\in\Int(\psi_m(e))} A^*_p\bigl(\widetilde{d}_m^{\mathrm{pull}}\bigr) \;\xrightarrow{m\to\infty}\; 0.
\]
\end{corollary}

\begin{proof}
Write $d_m:=\widetilde{d}_m^{\mathrm{pull}}$. Because $d_m\to d$ uniformly and each $e=[A,B]\in E(\mathcal{T})$ is the unique shortest path of length less than $\pi$ in $(S_g,d)$ (with $A\ne B$ since $l_e<\sysess(d)$), Arzel\`a--Ascoli yields $\psi_m(e)\to e$ uniformly and $l_e(d_m)\to l_e(d)$. Thus non-adjacent edges stay pairwise disjoint for large $m$.

To rule out geodesic branching near $V(\mathcal{T})$ and bound corner angles from below, consider two adjacent edges $e_1,e_2\in E(\mathcal{T})$ meeting at $A\in V(\mathcal{T})$ and bounding a triangle $T\in\mathcal{T}$ with angle $\alpha:=\angle_d(e_1,e_2)\in(0,\pi)$. Set $\eta:=\min(\alpha,\pi-\alpha)>0$ and choose $r\in(0,\pi/4)$ small enough that the comparison angle satisfies $\tilde\angle^{(1)}_d(A;e_1(r),e_2(r))\in[\alpha/2,(\alpha+\pi)/2]$, $\mu_d(\overline{B_d(A,2r)}\setminus\{A\})<\eta/20$, and every spherical triangle with two sides at most $2r$ has area less than $\eta/20$. By the Portmanteau theorem on $\overline{B_d(A,2r)}$ combined with Proposition~\ref{prop:shaving}(3), which gives $\liminf_m A^*_A(d_m)\ge A^*_A(d)$, for large $m$ we have $\mu_{d_m}(B_d(A,2r)\setminus\{A\})<\eta/16$.

Let $p_m\in\psi_m(e_1)\cap\psi_m(e_2)$ be the last common point of $\psi_m(e_1)$ and $\psi_m(e_2)$ near $A$. Thus $p_m=A$ if they do not branch, and $p_m\to A$ since $\psi_m(e_i)\to e_i$ uniformly. Let $x_m\in\psi_m(e_1)$ and $y_m\in\psi_m(e_2)$ lie at $d_m$-distance $r$ from $A$, so that $d_m(p_m,x_m)=d_m(p_m,y_m)=r-d_m(A,p_m)\le r<\pi/4$. Since $\tilde\angle^{(1)}_{d_m}(p_m;x_m,y_m)\to\tilde\angle^{(1)}_d(A;e_1(r),e_2(r))\le(\alpha+\pi)/2<\pi$, we have $p_m\notin[x_m,y_m]$ for large $m$. Let $x'_m\in(p_m,x_m]$ and $y'_m\in(p_m,y_m]$ be the points closest to $p_m$ on $[p_m,x_m]\cap[x_m,y_m]$ and $[p_m,y_m]\cap[x_m,y_m]$. Then $[p_m,x'_m]$, $[p_m,y'_m]$, and $[x'_m,y'_m]$ bound an embedded geodesic triangle disk $D'_m\subset B_d(A,2r)$, with $A\notin\overline{D'_m}$ when $p_m\ne A$ and $A\notin\overline{D'_m}\setminus\{A\}$ when $p_m=A$. At any branch point $z\in\{x'_m,y'_m\}$ (if $z\ne x_m,y_m$) or $z=p_m$ (if $p_m\ne A$), the two exterior sectors between the merged arc and the two sides of $D'_m$ each have angle at least $\pi$, forcing $\angle_{D'_m}(z)\le A^*_z(d_m)$. Moreover, by $\CAT(1)$ comparison along $[p_m,x_m]$ and $[p_m,y_m]$, we have $\tilde\angle^{(1)}_{d_m}(p_m;x'_m,y'_m)\le\tilde\angle^{(1)}_{d_m}(p_m;x_m,y_m)\to\tilde\angle^{(1)}_d(A;e_1(r),e_2(r))\le(\alpha+\pi)/2$.

We claim that $x'_m=x_m$ and $y'_m=y_m$. If both $x'_m\ne x_m$ and $y'_m\ne y_m$, then Gauss--Bonnet on $D'_m$ gives
\begin{align*}
\pi &\le \angle_{D'_m}(p_m)+\angle_{D'_m}(x'_m)+\angle_{D'_m}(y'_m)+\mu_{d_m}(\Int D'_m)+\sum_{q\in\partial D'_m\setminus\{p_m,x'_m,y'_m\}}(\theta_q^{\mathrm{in}}-\pi) \\
&\le \frac{\alpha+\pi}{2}+o(1)+\mu_{d_m}\bigl(B_d(A,2r)\setminus\{A\}\bigr) < \frac{\alpha+\pi}{2}+\frac{\eta}{8} < \pi,
\end{align*}
which is impossible. If instead only one branches, say $x'_m\ne x_m$ and $y'_m=y_m$, then $a:=d_m(p_m,x'_m)<b:=d_m(p_m,y'_m)<\pi/4$. In the model $S^2$ comparison triangle $\bar\triangle'_m=\bar\triangle(\bar p_m,\bar x'_m,\bar y'_m)$, the inequality $\cos a>\cos b>\cos b\cos c$ forces $\bar\angle(\bar y'_m)<\pi/2$, and hence $\bar\angle(\bar x'_m)>\bar\angle(\bar y'_m)$ by the spherical sine law. Thus $\bar\angle(\bar x'_m)>\frac{1}{2}(\pi-\bar\angle(\bar p_m))>\frac{\pi-\alpha}{6}\ge\frac{\eta}{6}$ for large $m$. On the other hand, comparing Gauss--Bonnet on $D'_m$ with $\bar\triangle'_m$, using $\bar\angle(\bar p_m)\ge\angle_{D'_m}(p_m)$, $\bar\angle(\bar y'_m)\ge\angle_{D'_m}(y'_m)$, and $\angle_{D'_m}(x'_m)\le A^*_{x'_m}(d_m)$, gives $\bar\angle(\bar x'_m)\le\mu_{d_m}(B_d(A,2r)\setminus\{A\})+\Area_{S^2}(\bar\triangle'_m)<\frac{\eta}{16}+\frac{\eta}{20}<\frac{\eta}{8}$, a contradiction.

Hence $x'_m=x_m$, $y'_m=y_m$, and $D_m:=D'_m$ is embedded. Comparing Gauss--Bonnet on $D_m$ with its model $S^2$ triangle $\bar\triangle_m$, using $\bar\angle(\bar x_m)\ge\angle_{D_m}(x_m)$ and $\bar\angle(\bar y_m)\ge\angle_{D_m}(y_m)$, yields
\begin{equation}\label{eq:gb-corner}
\tilde\angle^{(1)}_{d_m}(p_m;x_m,y_m) - \angle_{D_m}(p_m) \;\le\; \mu_{d_m}(\Int D_m) + \sum_{q\in\partial D_m\setminus\{p_m,x_m,y_m\}}(\theta_q^{\mathrm{in}}-\pi) + \Area_{S^2}(\bar\triangle_m).
\end{equation}
If $p_m\ne A$, then $\angle_{D_m}(p_m)\le A^*_{p_m}(d_m)$ turns~\eqref{eq:gb-corner} into $\tilde\angle^{(1)}_{d_m}(p_m;x_m,y_m)\le\mu_{d_m}(B_d(A,2r)\setminus\{A\})+\Area_{S^2}(\bar\triangle_m)<\frac{\eta}{16}+\frac{\eta}{20}<\frac{\alpha}{4}$, contradicting $\tilde\angle^{(1)}_{d_m}(p_m;x_m,y_m)\to\tilde\angle^{(1)}_d(A;e_1(r),e_2(r))\ge\alpha/2$. Thus $p_m=A$ for all large $m$, so the curves $\psi_m(e)$ are pairwise disjoint except at $V(\mathcal{T})$ and realize $\mathcal{T}$. Moreover, with $p_m=A$, rearranging~\eqref{eq:gb-corner} gives
\[
\angle_{d_m}(T,A) \ge \tilde\angle^{(1)}_{d_m}(A;x_m,y_m) - \mu_{d_m}\bigl(B_d(A,2r)\setminus\{A\}\bigr) - \Area_{S^2}(\bar\triangle_m).
\]
Combining the Portmanteau theorem on the closed ball $\overline{B_d(A,2r)}$ with the lower bound of Proposition~\ref{prop:shaving}(3) at $A$ gives
\[
\liminf_{m\to\infty}\angle_{d_m}(T,A) \ge \tilde\angle^{(1)}_d\bigl(A;e_1(r),e_2(r)\bigr) - \mu_d\bigl(\overline{B_d(A,2r)}\setminus\{A\}\bigr) - \Area_{S^2}\bigl(\bar\triangle(A,e_1(r),e_2(r))\bigr),
\]
and letting $r\downarrow 0$ yields $\liminf_{m\to\infty}\angle_{d_m}(T,A)\ge\angle_d(T,A)$.

Now fix any edge $e=[A,B]\in E(\mathcal{T})$ (with $A\ne B$) and any $\rho>0$, and let $K_\rho:=\overline{N_\rho(e)}$ be the closed $\rho$-neighborhood of $e$ in $(S_g,d)$. For large $m$, $\psi_m(e)\subset K_\rho$, so
\[
A^*_A(d_m) + A^*_B(d_m) + \sum_{p\in\Int(\psi_m(e))} A^*_p(d_m) \le \mu_{d_m}(K_\rho).
\]
Taking $\limsup_{m\to\infty}$, using Proposition~\ref{prop:shaving}(3) at both distinct endpoints $A,B$ and the Portmanteau theorem for $\mu_{d_m}\rightharpoonup\mu_d$ on the closed set $K_\rho$, yields
\[
A^*_A(d) + A^*_B(d) + \limsup_{m\to\infty}\sum_{p\in\Int(\psi_m(e))} A^*_p(d_m) \le \mu_d(K_\rho).
\]
Letting $\rho\downarrow 0$, since $K_\rho\downarrow e$ and $\mu_d(\Int(e))=0$, we have $\mu_d(K_\rho)\downarrow\mu_d(e)=A^*_A(d)+A^*_B(d)$, forcing $\limsup_{m\to\infty}\sum_{p\in\Int(\psi_m(e))} A^*_p(d_m)=0$. Summing over the finitely many $e\in E(\mathcal{T})$ gives $A^*_{\mathrm{edge}}(m)\to 0$. Similarly, for any triangle $T\in\mathcal{T}$ with distinct vertices $A_1,A_2,A_3$ and any $\rho>0$, the realized triangle $T_m$ lies inside the closed neighborhood $T_\rho:=\overline{N_\rho(T)}$ for large $m$, so $\sum_{j=1}^3 A^*_{A_j}(d_m)+A^*(T,d_m)\le\mu_{d_m}(T_\rho)$. Applying Portmanteau and Proposition~\ref{prop:shaving}(3) at $A_1,A_2,A_3$ and letting $\rho\downarrow 0$, using $\mu_d(\Int(e))=0$ on all three edges of $T$, yields $\limsup_{m\to\infty} A^*(T,d_m)\le\mu_d(T)-\sum_{j=1}^3 A^*_{A_j}(d)=A^*(T,d)$.
\end{proof}

\subsection{Coarse triangulations with vanishing edge excess}\label{sec:approx-triang}
In a general $\CAT(1)$ surface $(S_g,d)$, atoms of $\mu_d$ and $1$-dimensional negative-curvature ridges cast open $2$-dimensional angular shadows where arbitrary small perturbations cannot avoid $\mu_d(\Int(e))>0$. We overcome this by placing all atoms of excess at least $\eta_0$ into a fixed vertex set, surrounding them by regular rings, forming an intrinsic Delaunay triangulation on a smooth $\CAT(1)$ approximation, and controlling the area of the branching set by polyhedral approximation.

\begin{proposition}\label{prop:triang}
Let $(S_g,d)$ be a closed $\CAT(1)$ surface with $\sysc(d)>2\pi$ and dual curvature-excess measure $\mu_d=|\cdot|_d-\omega_d$, where $\sysess(d)$ denotes the length of a shortest non-contractible closed curve in $(S_g,d)$. Given any point $x_0\in S_g$, any $\Delta\in\bigl(0,\min(\frac{1}{4},\frac{1}{4}\sysess(d))\bigr)$, and any $\delta\in(0,\frac{1}{4})$, there exists a strictly short geodesic triangulation $\mathcal{T}$ of $(S_g,d)$ such that:
\begin{enumerate}[label=(\arabic*)]
\item $x_0\in V(\mathcal{T})$;
\item every edge $e\in E(\mathcal{T})$ has length $l_e(d)\le\Delta$ and $\mu_d(\Int(e))=0$;
\item every triangle $T\in\mathcal{T}$ has $\diam(T,d)\le 2\Delta$, all three corner angles in $[19.5^\circ,134.5^\circ]\subset(0,\pi)$ (with non-degenerate model $S^2$ triangle $T_0$), and interior excess $A^*(T,d):=\mu_d(\Int(T))<\delta$.
\end{enumerate}
\end{proposition}

\begin{proof}
Set $\eta_0:=\min(10^{-8},\delta/4)$. Since $\mu_d(S_g)<\infty$, the set $S_{\mathrm{big}}:=\{p\in S_g:A^*_p(d)\ge\eta_0\}$ is finite. Define the finite fixed vertex set $S_{\mathrm{fix}}:=S_{\mathrm{big}}\cup\{x_0\}$, and decompose $\mu_d=\sum_{p\in S_{\mathrm{big}}} A^*_p(d)\,\delta_p+\mu_d'$, where every atom of $\mu_d'$ has mass less than $\eta_0$. By compactness of $S_g$, there exists $r_1>0$ such that
\[
\sup_{x\in S_g} \mu_d'\bigl(B_d(x,3r_1)\bigr) < 2\eta_0.
\]
Let $d_{\mathrm{sep}}:=\min\bigl(\{\frac{1}{10}d(a,b):a\ne b\in S_{\mathrm{fix}}\}\cup\{\frac{1}{20}\sysess(d),10^{-3}\}\bigr)>0$, and choose a mesh scale $r\in(0,\min(r_1,\Delta/4,d_{\mathrm{sep}}))$.

\emph{Step 1.} Around each $p\in S_{\mathrm{fix}}$, which has cone angle $\theta_p=2\pi+A^*_p(d)\ge 2\pi$, set $m_p:=\lfloor\theta_p\rfloor\ge 6$ so that $\theta_p/m_p\in[1.00,1.17]$ radians ($\in[57^\circ,67^\circ]$). Because every ball $B_d(p,3r)$ is globally $\CAT(1)$ and geodesic rays extend to length $r$~\cite[Proposition~II.5.12]{BH99}, the continuous monotone initial-direction map $\pi_p\colon S_d(p,r)\to S^1_{\theta_p}$ is surjective; picking one point $y_{p,j}\in\pi_p^{-1}(j\theta_p/m_p)$ for each $j=1,\dots,m_p$ forms a ring $R_p\subset S_d(p,r)$. Since $\mu_d(B_d(p,3r)\setminus\{p\})<2\eta_0$ and $r\le 10^{-3}$, every sector triangle $\triangle_d(p,y_{p,j},y_{p,j+1})$ has angles within $9r^2+2\eta_0<10^{-5}\text{ rad}$ of its Euclidean comparison triangle. Therefore consecutive ring distances $d(y_{p,j},y_{p,j+1})$ lie in $[0.95r,1.12r]$, and every point of $B_d(p,1.60r)$ lies within distance less than $r$ of $\{p\}\cup R_p$, since in a sector of half-angle at most $0.585\text{ rad}$ we have $\sqrt{1+1.60^2-3.20\cos(0.585)}\approx 0.945<1$.

Extend $S_{\mathrm{fix}}\cup\bigcup_{p\in S_{\mathrm{fix}}} R_p$ greedily in $S_g\setminus\bigcup_{p\in S_{\mathrm{fix}}} B_d(p,1.60r)$ to a maximal $0.90r$-separated net $V_0\subset S_g$. Then $V_0$ is $0.90r$-separated and $r$-dense in $(S_g,d)$, with $d(v,S_{\mathrm{fix}})\ge 1.60r$ for all $v\in V_0\setminus(S_{\mathrm{fix}}\cup\bigcup R_p)$.

Choose a smooth Riemannian metric on $S_g$ of Gaussian curvature $K\le 1$~\cite[Proposition~A.1 and Remark~A.2]{PaperH} whose induced length metric $d_0$ satisfies $\|d_0-d\|_\infty<10^{-10}r$, with injectivity radius greater than $4r$ by~\cite[Lemmas~9.3 and~9.4]{PaperH}. On the smooth $\CAT(1)$ surface $(S_g,d_0)$, every ball of radius $3r$ has no conjugate points and unique geodesics, so every Voronoi cell $\Vor_{d_0}(v)\subset B_{d_0}(v,1.01r)$ is a strictly star-shaped topological disk. Furthermore, for any two distinct points $c\ne c'$ and radii $R,R'\le 1.01r<\pi/2$, the smooth function $h(x):=d_0(x,c')$ on the circle $S_{d_0}(c,R)$ has critical points solely where $[c,x]$ and $[c',x]$ are collinear---namely the two intersections of the unique geodesic line through $c,c'$ with $S_{d_0}(c,R)$---so $S_{d_0}(c,R)\cap S_{d_0}(c',R')$ has at most two points. Consequently, if two empty-circumdisk Delaunay chords $[v_1,v_2]_{d_0}\subset\overline{B}_{d_0}(c,R)$ and $[w_1,w_2]_{d_0}\subset\overline{B}_{d_0}(c',R')$ have intersecting circumdisks, then the geodesic line through the two intersection points $p,q\in S_{d_0}(c,R)\cap S_{d_0}(c',R')$ separates $S_{d_0}(c,R)\setminus B_{d_0}(c',R')$ and $S_{d_0}(c',R')\setminus B_{d_0}(c,R)$ into opposite convex half-disks, forcing $(v_1,v_2)_{d_0}\cap(w_1,w_2)_{d_0}=\emptyset$. Fan-triangulating any empty-circumdisk polygon with at least four vertices on $S_{d_0}(c,R)$ yields an embedded geodesic Delaunay triangulation $\mathcal{T}_{\mathrm{Del}}$ of $(S_g,d_0)$ with vertex set $V_0$ and all circumradii $R\le 1.01r$.

For each $p\in S_{\mathrm{fix}}$ and consecutive $y_{p,j},y_{p,j+1}\in R_p$, the circumcenter $c_j$ of $(p,y_{p,j},y_{p,j+1})$ has circumradius $R_j\in[0.56r,0.61r]$. Every $z\in V_0\setminus(\{p\}\cup R_p)$ satisfies $d_0(c_j,z)\ge 1.60r-0.62r=0.98r>R_j$, and every $y_{p,k}\in R_p$ ($k\notin\{j,j+1\}$) makes angle at least $\frac{3}{2}\cdot 57^\circ=85.5^\circ$ with $[p,c_j]$ at $p$, giving $d_0(c_j,y_{p,k})>1.05r>R_j$. Thus the Delaunay star of each $p\in S_{\mathrm{fix}}$ is precisely its ring fan $R_p$, and no edge of $\mathcal{T}_{\mathrm{Del}}$ joins two points of $S_{\mathrm{fix}}$. For every triangle $\triangle_{d_0}(a,b,c)$ of $\mathcal{T}_{\mathrm{Del}}$ with circumdisk $B_{d_0}(c_0,R)$, since $V_0\supset S_{\mathrm{fix}}$ lies outside $B_{d_0}(c_0,R)$, the $d$-ball $B_d(c_0,R-10^{-9}r)$ is disjoint from $S_{\mathrm{big}}$ and hence has $\mu_d$-mass less than $2\eta_0$. Transfer $\mathcal{T}_{\mathrm{Del}}$ to $(S_g,d)$ by replacing each $d_0$-edge $[a,b]_{d_0}$ with the unique $d$-shortest path $[a,b]_d$. Since $\|d_0-d\|_\infty<10^{-10}r$, every $d$-edge stays within $3\times 10^{-5}r$ of its $d_0$-edge, while every $d$-triangle has sides in $[0.89r,2.02r]$, circumradius at most $1.01r$, and $\mu_d(\Int\triangle)<2\eta_0$. By the sine law ($\sin A\ge\frac{0.89}{2.02}-10^{-4}>0.440$), all angles lie in $[26^\circ,128^\circ]$; non-adjacent edges stay separated by more than $0.39r$, and adjacent edges meet at angle at least $26^\circ>0$. Thus $\mathcal{T}_0$ is an embedded strictly short geodesic triangulation of $(S_g,d)$, and every movable vertex $v_k\in V_0\setminus S_{\mathrm{fix}}$ ($\theta_{v_k}<2\pi+\eta_0$) has degree $\deg_{\mathcal{T}_0}(v_k)\le\lfloor 360.001^\circ/26^\circ\rfloor=13$.

Set the perturbation radius $\rho:=0.005r$. Moving every $v_k\in V_0\setminus S_{\mathrm{fix}}$ independently inside $B_d(v_k,\rho)$ changes each edge length by at most $2\rho=0.01r$, keeping sides in $[0.87r,2.04r]\subset(0,\Delta)$. Differentiating the comparison-triangle cosine law gives $|\partial_a\alpha|+|\partial_b\alpha|+|\partial_c\alpha|\le\frac{3}{b\sin\gamma}\le\frac{11}{r}$ while angles remain at least $19.5^\circ$, so each angle changes by at most $0.11\text{ rad}<6.5^\circ$ and remains in $[19.5^\circ,134.5^\circ]$. Every perturbed triangle stays strictly short and avoids $S_{\mathrm{big}}$ in its interior, giving $A^*(T,d)<2\eta_0<\delta$.

\emph{Step 2.} Order $V_0\setminus S_{\mathrm{fix}}=\{v_1,\dots,v_M\}$ and pick $v_k'\in B_d(v_k,\rho)$ inductively so that $\mu_d(\Int([w_j,v_k']))=0$ for every already-placed neighbor $w_j\in S_{\mathrm{fix}}\cup\{v_1',\dots,v_{k-1}'\}$ of $v_k$ in $\mathcal{T}_0$.

Fix one placed neighbor $w_j$ of $v_k$ (with unperturbed position $w_j^0\in V_0$), set $R_1:=d(w_j,v_k)-\rho$ and $R_2:=d(w_j,v_k)+\rho$ (so $[R_1,R_2]\subset[0.86r,2.05r]$), and let $\mathcal{K}:=\bigcup_{x\in\overline{B}_d(v_k,\rho)}[w_j,x]$. We claim that $d(w_j,p')+d(p',x)\ge d(w_j,x)+0.54r$ for every $p'\in S_{\mathrm{fix}}\setminus\{w_j\}$ and $x\in\overline{B}_d(v_k,\rho)$. If both $w_j^0,v_k\in R_{p'}$, then because $[w_j^0,v_k]_{d_0}$ is a Delaunay chord of circumradius $R\le 1.01r$ whose empty circumdisk excludes $p'$ and all intermediate ring vertices of $R_{p'}$, the vertices $w_j^0,v_k$ are adjacent on $R_{p'}$; indeed, $p'\notin B_{d_0}(c,R)$ already forces $d(w_j^0,v_k)\le 1.74r$. This gives $d(w_j,x)\le 1.12r+2\rho=1.13r<1.99r\le d(w_j,p')+d(p',x)$, with gap at least $0.86r$. Otherwise, at least one of $w_j^0,v_k$ lies outside $\{p'\}\cup R_{p'}$, giving $d(w_j,p')+d(p',x)\ge(1.60-0.005)r+(1.00-0.005)r=2.59r>2.05r\ge d(w_j,x)$, with gap at least $0.54r$. Hence $\mathcal{K}$ stays at positive distance from $S_{\mathrm{fix}}\setminus\{w_j\}$.

Since $\pi_{w_j}\colon S_d(w_j,s)\to S^1_{\theta_{w_j}}$ is continuous and monotone, at most countably many directions branch at distance $R_2+\delta_0$ (for fixed $\delta_0\in(0,0.005r)$). Choose two \emph{non-branching} directions $\theta_-,\theta_+\in S^1_{\theta_{w_j}}$ enclosing an interval $I=[\theta_-,\theta_+]$ of length $|I|<\pi$ enlarging $\pi_{w_j}(\overline{B}_d(v_k,\rho))$ by less than $10^{-6}$ on each side, with unique ray endpoints $y_\pm\in S_d(w_j,R_2+\delta_0)$, so that the open sector annulus $A_d(I^\circ;R_1,R_2):=\{z\in B_d(w_j,R_2)\setminus\overline{B}_d(w_j,R_1):\pi_{w_j}(z)\in(\theta_-,\theta_+)\}$ contains $B_d(v_k,\rho)$. Moreover, the closed geodesic sector $S(I;R_2+\delta_0):=\{z\in\overline{B}_d(w_j,R_2+\delta_0):\pi_{w_j}(z)\in I\}$ misses $S_{\mathrm{fix}}\setminus\{w_j\}$. Suppose for contradiction that some $p'\in S_{\mathrm{fix}}\setminus\{w_j\}$ lay in $S(I;R_2+\delta_0)$. Since distinct points of $S_{\mathrm{fix}}$ are separated by at least $10d_{\mathrm{sep}}\ge 10r>6r$, the ball $B_d(w_j,3r)$ contains no other point of $S_{\mathrm{fix}}\setminus\{w_j\}$. Pick $x\in\overline{B}_d(v_k,\rho)$ with $|\pi_{w_j}(p')-\pi_{w_j}(x)|<10^{-6}$; because $p'\notin\mathcal{K}$ avoids $(w_j,x)$, Gauss--Bonnet on $\triangle_d(w_j,p',x)$ yields $\tilde\angle^{(1)}_d(w_j;p',x)<10^{-6}+2\eta_0+(2.1r)^2/2<10^{-5}$. By the spherical cosine law, $d(p',x)<|d(w_j,p')-d(w_j,x)|+3\times 10^{-5}r$; if the sides of $\triangle_d(w_j,p',x)$ overlap or branch at interior points in $B_d(w_j,3r)\setminus\{w_j,p'\}$, applying Gauss--Bonnet to the embedded subtriangle as in Corollary~\ref{cor:edge-excess} yields the same bound. This rules out $d(w_j,p')\le d(w_j,x)$, which contradicts $d(w_j,p')+d(p',x)\ge d(w_j,x)+0.54r$. It also rules out $d(w_j,p')\in(d(w_j,x),R_2+\delta_0]$, which would imply $d(p',v_k)\le d(p',x)+\rho<2\rho+\delta_0+\rho+3\times 10^{-5}r<0.025r<r\le d(p',v_k)$. Therefore $\mu_d(S(I;R_2+\delta_0)\setminus\{w_j\})=\mu_d'(S(I;R_2+\delta_0)\setminus\{w_j\})<2\eta_0$.

To bound the area of $A_d(I^\circ;R_1,R_2)$ from above, let $K\subset\Hy^3$ be a Fuchsian convex set realizing $(S_g,d)$~\cite[Theorem~9.1]{PaperH}, and let $d_m$ be the pulled-back dual metrics of unshaved circumscribed Fuchsian polyhedra $K_m\supset K$ with $w_j\in V_m$. Then $d_m\to d$ uniformly, $|\cdot|_{d_m}\rightharpoonup|\cdot|_d$, and $\mu_{d_m}\rightharpoonup\mu_d$ by Lemma~\ref{lem:conv}, while $A^*_{w_j}(d_m)\ge A^*_{w_j}(d)$ since $F_m(w_j)\supseteq F(w_j)$. For large $m$, $d_m(w_j,y_\pm)>R_2$, and the unique $d_m$-shortest paths $[w_j,y_\pm]_{d_m}$ converge uniformly to the unique non-branching rays $[w_j,y_\pm]_d$. Let $S_m(I_m;R_2)$ be the $d_m$-geodesic sector of radius $R_2$ bounded by the initial subsegments of $[w_j,y_\pm]_{d_m}$, with opening angle $|I_m|$ at $w_j$. On the spherical cone-surface $(S_g,d_m)$, each cone point $p\in S_m(I_m;s)\setminus\{w_j\}$ at distance $s_p$ from $w_j$ opens a round spherical shadow sector of arc length at most $A^*_p(d_m)\sin(s-s_p)$ on $S_{d_m}(w_j,s)$, giving the arc-length bound
\[
L_m(s) \le |I_m|\sin s + \sum_{p\in\overline{S_m(I_m;s)}\setminus\{w_j\}} A^*_p(d_m)\sin(s-s_p) \le \Bigl(|I_m|+\mu_{d_m}\bigl(\overline{S_m(I_m;R_2)}\setminus\{w_j\}\bigr)\Bigr)\sin s.
\]
Integrating $s\in[R_1,R_2]$ yields $\Area_{d_m}(A_m(I_m;R_1,R_2))\le\int_{R_1}^{R_2}(|I_m|+\mu_{d_m}(\overline{S_m(I_m;R_2)}\setminus\{w_j\}))\sin s\,ds$. For any fixed small $t\in(0,R_2)$, let $a_m(t),b_m(t)$ and $a(t),b(t)$ be the points at distance $t$ from $w_j$ along the boundary rays of $S_m(I_m;R_2)$ and $S(I;R_2)$. Since $|I|<\pi$, the shortest path $[a_m(t),b_m(t)]_{d_m}\to[a(t),b(t)]_d$ stays on the $S_m$-side of $w_j$ for large $m$, so $\CAT(1)$ comparison gives $|I_m|\le\tilde\angle^{(1)}_{d_m}(w_j;a_m(t),b_m(t))\to\tilde\angle^{(1)}_d(w_j;a(t),b(t))$; letting $t\downarrow 0$ yields $\limsup_m|I_m|\le|I|$. Since $\overline{S_m(I_m;R_2)}\to S(I;R_2)$ in Hausdorff distance (by non-branching of $\theta_\pm$), combining the Portmanteau theorem on shrinking closed neighborhoods of $S(I;R_2)$ with the bound $A^*_{w_j}(d_m)\ge A^*_{w_j}(d)$ yields $\limsup_m\mu_{d_m}(\overline{S_m(I_m;R_2)}\setminus\{w_j\})\le\mu_d(S(I;R_2)\setminus\{w_j\})<2\eta_0$. Applying Portmanteau on open subsets $U\Subset A_d(I^\circ;R_1,R_2)$ therefore gives
\[
\Area_d\bigl(A_d(I^\circ;R_1,R_2)\bigr) \le \int_{R_1}^{R_2}\bigl(|I|+2\eta_0\bigr)\sin s\,ds.
\]

For a lower bound on the non-branching set, define the branching set
\[
E_{\mathrm{branch}} := \bigl\{y\in A_d(I^\circ;R_1,R_2) : \bigl|\pi_{w_j}^{-1}(\pi_{w_j}(y))\cap S_d(w_j,d(w_j,y))\bigr|>1\bigr\}.
\]
By $\CAT(1)$ comparison on $\triangle_d(w_j,y_1,y_2)$, the polar map $\Psi(y):=(d(w_j,y),\pi_{w_j}(y))$ into $(R_1,R_2)\times I^\circ$ (with spherical metric $ds^2+\sin^2(s)\,d\theta^2$) is globally $1$-Lipschitz. For every $s\in(R_1,R_2)$, at most countably many $\theta\in I^\circ$ have non-singleton fibers under $\pi_{w_j}\colon S_d(w_j,s)\to S^1_{\theta_{w_j}}$, so $\Psi(A_d(I^\circ;R_1,R_2)\setminus E_{\mathrm{branch}})$ has full spherical $2$-measure in $(R_1,R_2)\times I^\circ$. Hence
\[
\Area_d\bigl(A_d(I^\circ;R_1,R_2)\setminus E_{\mathrm{branch}}\bigr) \ge \int_{R_1}^{R_2}|I|\sin s\,ds.
\]

Subtracting the lower bound from the upper bound gives
\[
\Area_d\bigl(A_d(I^\circ;R_1,R_2)\cap E_{\mathrm{branch}}\bigr) \le \int_{R_1}^{R_2} 2\eta_0\sin s\,ds \le 2\eta_0(2\rho)(2.05r) < 9\eta_0\rho r.
\]
Outside $E_{\mathrm{branch}}$, distinct directions $\theta_1\ne\theta_2\in I^\circ$ yield pairwise disjoint open geodesics $\Int([w_j,y])$ by $\CAT(1)$ uniqueness of geodesics. Since $\mu_d(S_g)<\infty$, at most countably many directions carry positive $\mu_d$-mass, and each such non-branching ray is a $1$-dimensional geodesic segment of $2$-dimensional Hausdorff measure~$0$. Therefore $B_j:=\{x\in B_d(v_k,\rho):\mu_d(\Int([w_j,x]))>0\}$ satisfies $|B_j|_d\le 9\eta_0\rho r$.

Summing over all at most $13$ neighbors $w_j$ of $v_k$ gives $\sum_j|B_j|_d\le 117\eta_0\rho r$. On the other hand, the $1$-Lipschitz polar map at $v_k$ yields $|B_d(v_k,\rho)|_d\ge\Area_{S^2}(B_{S^2}(0,\rho))=2\pi(1-\cos\rho)\ge 3\rho^2$. With $\rho=0.005r$ and $\eta_0\le 10^{-8}$,
\[
\frac{\sum_j|B_j|_d}{|B_d(v_k,\rho)|_d} \le \frac{117\eta_0\rho r}{3\rho^2} = \frac{39\eta_0 r}{0.005r} = 7800\,\eta_0 \le 7.8\times 10^{-5} < 1.
\]
Hence $B_d(v_k,\rho)\setminus\bigcup_j B_j$ is nonempty, so a valid $v_k'$ exists. After placing all $v_1',\dots,v_M'$, every edge $e\in E(\mathcal{T})$ has at least one endpoint outside $S_{\mathrm{fix}}$ and hence satisfies $\mu_d(\Int(e))=0$.
\end{proof}

\subsection{Polyhedral transport lemmas}\label{sec:approx-trans}
Below we collect the polyhedral transport tools needed to deform cone-manifolds along paths of concave spherical cone-metrics (the dual counterparts of~\cite[Lemmas~5.3.1, 5.3.13, and~5.3.17]{Pro23}).

\begin{lemma}\label{lem:flat-del}
Let $P=P(d,V,h)$ be a convex Fuchsian dual cone-manifold ($d\in D_c(V)$, $h\in\mathcal{H}(d)$) and let $v\in V$ be a flat vertex ($\theta_v=2\pi$, $A^*_v=0$). Let $Q_v:=\frac{1}{\sinh h_v}(\partial u(w_v)-(\cosh h_v)w_v)\subset w_v^\perp\cong\R^2$ be the rescaled Euclidean subdifferential polygon of the convex piecewise-linear support function $u$ at the smooth point $w_v\in S^2$. Then:
\begin{enumerate}[label=(\arabic*)]
\item Regardless of whether $0\in Q_v$ or $0\notin Q_v$,
\[
\kappa_v(P) = \iint_{Q_v}\frac{dx\,dy}{(1+x^2+y^2)^{3/2}} \ge 0.
\]
\item $\kappa_v(P)=0$ if and only if $\Area_{\E^2}(Q_v)=0$, that is, when $Q_v$ is a point or a straight segment so that $u$ is affine on a neighborhood of $w_v$ or across a single straight crease through $w_v$; in this case deleting $v$ from $V$ leaves $P$ and $F$ unchanged.
\item Raising $h_v$ while holding $h_i$ ($i\in V\setminus\{v\}$) fixed moves linearly in $u_v$ inside $\mathcal{U}(d,V)$ up to the finite convex-envelope value $u_{\mathrm{env}}(v)=\bar u_{\mathrm{PL}}(w_v)$ of $h|_{V\setminus\{v\}}\in\mathcal{H}(d,V\setminus\{v\})$, with $\partial F/\partial h_v=\kappa_v\ge 0$. At $u_v=u_{\mathrm{env}}(v)$, $\kappa_v=0$, and deleting $v$ yields $F(d,V\setminus\{v\},h|_{V\setminus\{v\}})\ge F(d,V,h)$ without changing any $h_i$ ($i\in V\setminus\{v\}$).
\end{enumerate}
\end{lemma}

\begin{proof}
Around the smooth point $w_v\in S^2$, the neighbor directions $\hat n_1,\dots,\hat n_n\in S^1\subset w_v^\perp$ advance monotonically counterclockwise by angles $\gamma_{j,j+1}\in(0,\pi)$ summing to $2\pi$. The brick vectors $c^{(j)}=(\cosh h_v)w_v+(\sinh h_v)z_j$ ($z_j\in w_v^\perp$) are the vertices of the closed counterclockwise convex polygon $Q_v$ with outward edge normals $\hat n_j$, edge lines $z\cdot\hat n_j=\sinh g_j$, and edge displacements $z_j-z_{j-1}=\lambda_j\hat n_j^\perp$ ($\lambda_j\ge 0$). From $\sinh g_j=z_j\cdot\hat n_j$ and $\cos\omega_{j,j+1}=\frac{(z_j\cdot\hat n_j)(z_j\cdot\hat n_{j+1})+\cos\gamma_{j,j+1}}{\sqrt{1+(z_j\cdot\hat n_j)^2}\sqrt{1+(z_j\cdot\hat n_{j+1})^2}}$, the kite angle $\omega_{j,j+1}$ equals the Euclidean angle between $A(z_j)\hat n_j$ and $A(z_j)\hat n_{j+1}$, where $A(z):=(I+zz^T)^{1/2}=I+\frac{1}{R+1}zz^T$ and $R:=\sqrt{1+\|z\|^2}$.

Since $A(z)$ is symmetric positive definite with $\det A(z)=R>0$, the continuous polar angle $\Theta(z,\theta)\in(\theta-\pi/2,\theta+\pi/2)$ of $A(z)(\cos\theta,\sin\theta)$ is globally single-valued on $\R^2$, and $\omega_{j,j+1}=\Theta(z_j,\theta_{j+1})-\Theta(z_j,\theta_j)$. Summing by parts around the closed cycle $\theta_{n+1}=\theta_1+2\pi$ yields
\[
\kappa_v = 2\pi - \sum_{j=1}^n \omega_{j,j+1} = \sum_{j=1}^n \bigl(\Theta(z_j,\theta_j)-\Theta(z_{j-1},\theta_j)\bigr).
\]
Rotating edge $j$ so $\hat n_j=(1,0)$ and parameterizing $[z_{j-1},z_j]$ as $z(s)=(a,s)$ with $a=\sinh g_j$ constant and $s$ increasing by $\lambda_j\ge 0$, we have $A(z(s))(1,0)=(1+\frac{a^2}{R+1},\frac{as}{R+1})$, so $\tan\Theta((a,s),0)=\frac{as}{R+1+a^2}$. Differentiating in $s$ using $R^2=1+a^2+s^2$ and $(R+1+a^2)^2+a^2 s^2=(1+a^2)(R+1)^2$ gives $\frac{\partial\Theta}{\partial s}((a,s),0)=\frac{a}{R(R+1)}$. In global Cartesian coordinates $(x,y)$ on $\partial Q_v$, $a\,ds=(z\cdot\hat n_j)\,ds=x\,dy-y\,dx$, hence
\[
\kappa_v = \oint_{\partial Q_v} \frac{x\,dy-y\,dx}{R(R+1)}.
\]
The vector field $\bigl(-\frac{y}{R(R+1)},\frac{x}{R(R+1)}\bigr)$ is globally $C^\infty$ on $\R^2$ (with no singularity at $0$), and direct differentiation using $x^2+y^2=(R-1)(R+1)$ gives
\[
\frac{\partial}{\partial x}\!\left(\frac{x}{R(R+1)}\right) + \frac{\partial}{\partial y}\!\left(\frac{y}{R(R+1)}\right) = \frac{2}{R(R+1)} - \frac{(R-1)(R+1)(2R+1)}{R^3(R+1)^2} = \frac{1}{R^3}.
\]
Green's theorem immediately gives~(1) and~(2). For~(3), because $v$ is a flat vertex ($\theta_v=2\pi$), $u$ is locally convex at $w_v$ on $\cone(S_g,d)$, hence convex on $\cone(ikjl)$ for every open-hemisphere spherical quadrilateral with vertices in $V\setminus\{v\}$ without cone points in its interior (even if $v\in\Int(ikjl)$). Thus $u|_{V\setminus\{v\}}$ satisfies all defining inequalities of $\mathcal{U}(d,V\setminus\{v\})$ in Proposition~\ref{prop:U-poly}, giving $h|_{V\setminus\{v\}}\in\mathcal{H}(d,V\setminus\{v\})$. The convex piecewise-linear envelope $\bar u_{\mathrm{PL}}$ of $u|_{V\setminus\{v\}}$ on $(S_g,d)$ satisfies $\bar u_{\mathrm{PL}}\ge u$, agrees with $u$ on $V\setminus\{v\}$, and lies in $\mathcal{U}(d,V)$. By convexity of $\mathcal{U}(d,V)$, the segment from $u$ to $(u|_{V\setminus\{v\}},\bar u_{\mathrm{PL}}(w_v))$ stays in $\mathcal{U}(d,V)$ with $\partial F/\partial h_v=\kappa_v\ge 0$. At $u_v=\bar u_{\mathrm{PL}}(w_v)$, the subdifferential $Q_v$ is a point or a straight crease segment, so $\kappa_v=0$ and deleting $v$ leaves $P$ and $F$ unchanged.
\end{proof}

\begin{lemma}\label{lem:eta-chip}
Let $d\in D_c(V)$ have a flat vertex $v'\in V$ ($\theta_{v'}=2\pi$, $v'\notin V\setminus\{v'\}$), and let $P'=P(d,V\setminus\{v'\},h')$ satisfy $h'\in\Int\mathcal{H}(d,V\setminus\{v'\})$ and $h'_i\ge h_{\min,0}>0$ for all $i\in V\setminus\{v'\}$, with convex piecewise-linear support function $u'$. Then for every sufficiently small $\eta>0$, setting $u'_{v'}:=u'(w_{v'})-\eta$ and $h'_{v'}:=\arccosh(u'_{v'})$ yields $(h',h'_{v'})\in\Int\mathcal{H}(d,V)$ with $h'_{v'}>h_{\min,0}$, leaves all heights on $V\setminus\{v'\}$ unchanged, and satisfies $\lim_{\eta\downarrow 0} F(d,V,(h',h'_{v'}))=F(d,V\setminus\{v'\},h')$.
\end{lemma}

\begin{proof}
Because $h'\in\Int\mathcal{H}(d,V\setminus\{v'\})$, every face of the dual cellulation $\mathcal{R}(P')$ is a strictly convex spherical polygon with all interior angles less than $\pi$. The smooth point $w_{v'}$ lies either in the interior of a single face $F_1$ of $\mathcal{R}(P')$ or in the interior of a strict crease edge $e_{jk}$ separating faces $F_1,F_2$, where $e_{jk}$ may be a loop ($j=k$) and $F_1,F_2$ may be non-triangular flat polygons. In both cases, spherical barycentric weights of $w_{v'}$ in $F_1$ (or on $e_{jk}$) sum strictly greater than $1$, so $u'(w_{v'})>\min_{p\in V(F_1)} u'_p\ge\cosh h_{\min,0}$; hence $u'_{v'}=u'(w_{v'})-\eta>\cosh h_{\min,0}$ for small $\eta>0$.

Form the fan triangulation of $F_1$ (and of $F_2$ when $w_{v'}\in\Int(e_{jk})$) by drawing geodesic rays from $w_{v'}$ to all vertices $w_{p_1},\dots,w_{p_m}$ of $F_1$ (and of $F_2$), and triangulate all remaining faces of $\mathcal{R}(P')$ arbitrarily. On $F_1$, let $c_1$ be the linear functional of $u'$, and on each fan triangle $\Delta_i=(w_{v'},w_{p_i},w_{p_{i+1}})$ let $\hat c_i=c_1-\eta\phi_i$ be the linear functional agreeing with $u'$ at $w_{p_i},w_{p_{i+1}}$ and taking value $u'(w_{v'})-\eta$ at $w_{v'}$; thus $\phi_i(w_{v'})=1$, $\phi_i(w_{p_i})=\phi_i(w_{p_{i+1}})=0$, and $\phi_i>0$ on the open $w_{v'}$-side of the great circle $w_{p_i}w_{p_{i+1}}$. By strict convexity of $F_1$, $w_{p_{i+1}}$ lies on the open $w_{v'}$-side of $w_{p_{i-1}}w_{p_i}$, so $\phi_{i-1}(w_{p_{i+1}})>0$ and hence $\hat c_{i-1}(w_{p_{i+1}})<\hat c_i(w_{p_{i+1}})$: every interior fan ray $[w_{v'},w_{p_i}]$ is strictly convex for all $\eta>0$. Meanwhile, every outer boundary edge of $F_1$ (and $F_2$) and (in the crease case) both half-edges $[w_j,w_{v'}]$ and $[w_{v'},w_k]$ were strictly convex at $\eta=0$, hence remain strictly convex for small $\eta>0$. Every angle at $w_{v'}$ and at every $a\in V\setminus\{v'\}$ in the resulting strict cellulation is less than $\pi$, so $(h',h'_{v'})\in\Int\mathcal{H}(d,V)$. As $\eta\downarrow 0$, all brick geometries converge continuously to those of $P'$ (with $\kappa_{v'}\to 0$ and $\Vol\to\Vol(P')$), so $F(d,V,(h',h'_{v'}))\to F(d,V\setminus\{v'\},h')$.
\end{proof}

\begin{lemma}\label{lem:obs-rem}
Let $d\in D_{sc}(V)$ and $P=P(d,V,h)$ ($h\in\mathcal{H}(d)$). Then there exists $h'\in\Int\mathcal{H}(d)$ such that:
\begin{enumerate}[label=(\arabic*)]
\item $h'_i\le h_i$ for all $i\in V$, and $\min_{i\in V} h'_i=\min_{i\in V} h_i$;
\item $F(d,h')\ge F(d,h)$ (strictly if $h\in\partial\mathcal{H}(d)$);
\item $h'\in\Int\mathcal{H}(d')$ for all $d'$ in an open neighborhood $N(d,\zeta)\subset D_{sc}(V)$.
\end{enumerate}
\end{lemma}

\begin{proof}
If $h\in\Int\mathcal{H}(d)$, take $h':=h$. In particular, this covers $|V|=1$, where every defining inequality $u_i\le(\lambda_j+\lambda_k+\lambda_l)u_i$ of $\mathcal{U}(d)$ has $\lambda_j+\lambda_k+\lambda_l>1$ and is automatically strict, so $\partial\mathcal{H}(d)=\emptyset$. Suppose now that $h\in\partial\mathcal{H}(d)$, and let $O\subseteq V$ be the set of vertices $v\in V$ for which at least one defining inequality $u_v\le\widetilde{u}_{jkl}(v)=\sum_{m\in\{j,k,l\}}\lambda_m u_m$ ($\lambda_j\ge 0$, $\lambda_k,\lambda_l>0$, $\sum\lambda_m>1$) of $\mathcal{U}(d)$ in Proposition~\ref{prop:U-poly} is tight ($u_v=\widetilde{u}_{jkl}(v)$). We claim that every $v\in O$ is obstructive in $\mathcal{R}(P)$ and hence satisfies $\kappa_v<0$ by Lemma~\ref{lem:non-obs}. Suppose $u_v=\widetilde{u}_{jkl}(v)$ on an open-hemisphere quadrilateral $vkjl=\triangle vjk\cup\triangle vjl$ with $\angle_v=\gamma_1+\gamma_2\ge\pi$. Along the segment $[w_k,x_*]\subset vkjl$ constructed in the proof of Proposition~\ref{prop:U-poly} (passing through $w_v$ to $x_*\in[w_j,w_l]$), equality forces $u\equiv\widetilde{u}_{jkl}$ on $[w_k,x_*]$. On a small half-disk $D^+_\eps(w_v)\subset vkjl$ of angle $\pi$ on the $w_j$-side of $[w_k,x_*]$, the radial derivative difference $g(\theta):=\partial_r(u-\widetilde{u}_{jkl})|_{r=0}(\theta)$ satisfies $g(0)=g(\pi)=0$ and $g''+g\ge 0$ on $[0,\pi]$, whence $0\le\int_0^\pi\sin(\theta)(g''(\theta)+g(\theta))\,d\theta=g(\pi)+g(0)=0$. Thus $g''+g\equiv 0$ on $(0,\pi)$, so no strict crease of $\mathcal{R}(P)$ enters $\Int(D^+_\eps(w_v))$ and the face of $\mathcal{R}(P)$ containing $D^+_\eps(w_v)$ has angle at least $\pi$ at $v$, making $v$ obstructive. Since $u:=\cosh h\in\partial\mathcal{U}(d)\cap(1,\infty)^V$, we have $O\ne\emptyset$.

Choose a vertex $v_*\in\argmin_{v\in O} h_v$ of minimal height in $O$, so that $u_{v_*}=\min_{v\in O} u_v$. In every tight defining inequality $u_{v_*}=\sum_{m\in\{j,k,l\}}\lambda_m u_m$ of $\mathcal{U}(d)$ at $v_*$, because $\Lambda:=\sum\lambda_m>1$ and $u>0$, setting $I_+:=\{m\in\{j,k,l\}:\lambda_m>0\}$ gives
\[
u_{v_*} = \sum_{m\in I_+}\lambda_m u_m \;\ge\; \Lambda\min_{m\in I_+} u_m \;>\; \min_{m\in I_+} u_m,
\]
so at least one index $i_0\in I_+$ satisfies $u_{i_0}<u_{v_*}$; by minimality of $u_{v_*}$ on $O$, necessarily $i_0\notin O$. In particular, $\min_{v\in O} u_v=u_{v_*}>u_{i_0}\ge\min_{i\in V} u_i$.

Now deform $u(\xi)$ for $\xi>0$ by setting $u_v(\xi):=e^{-\xi}u_v$ for $v\in O$ and $u_i(\xi):=u_i$ for $i\notin O$, and examine every defining inequality $u_i\le\widetilde{u}_{jkl}(i)$ of $\mathcal{U}(d)$. If $i\notin O$, the inequality is strict at $\xi=0$ and hence stays strict for all sufficiently small $\xi>0$. If $i\in O$, then $u_i(\xi)=e^{-\xi}u_i\le e^{-\xi}\sum\lambda_m u_m\le\sum_{m\in O}\lambda_m e^{-\xi}u_m+\sum_{m\notin O}\lambda_m u_m=\widetilde{u}_{jkl}(\xi)(i)$ for all $\xi>0$. Moreover, at $i=v_*$, every previously tight defining inequality has at least one $i_0\notin O$ with $\lambda_{i_0}>0$, so $e^{-\xi}u_{i_0}<u_{i_0}$ makes the inequality \emph{strict} for every $\xi>0$:
\[
u_{v_*}(\xi) = e^{-\xi}\sum_{m\in\{j,k,l\}}\lambda_m u_m \;<\; \sum_{m\in O}\lambda_m e^{-\xi}u_m + \sum_{m\notin O}\lambda_m u_m = \widetilde{u}_{jkl}(\xi)(v_*),
\]
while every previously non-tight inequality at $v_*$ remains strict for small $\xi>0$. Choosing $\xi>0$ small enough that $e^{-\xi}u_{v_*}\ge\min_{i\in V} u_i$ and all previously strict inequalities remain strict, we obtain $h(\xi)\in\mathcal{H}(d)$ with $h_i(\xi)\le h_i$ for all $i\in V$, $\min_{i\in V} h_i(\xi)=\min_{i\in V} h_i$, and $F(d,h(\xi))>F(d,h)$ because $\frac{dF}{d\xi}\big|_{\xi=0^+}=\sum_{v\in O}(-\kappa_v)\coth h_v>0$, with $O(u(\xi))\subseteq O\setminus\{v_*\}$. Thus $|O|$ strictly decreases at each step; iterating at most $|V|$ times yields $O=\emptyset$, i.e., $h'\in\Int\mathcal{H}(d)$.

For~(3), every face $F$ of $\mathcal{R}(P(d,V,h'))$ is a strictly convex spherical polygon in an open hemisphere bounded by strict edges ($\ell_e>0$). For $d'$ in a sufficiently small neighborhood $N(d,\zeta)\subset D_{sc}(V)$, every boundary edge of $\mathcal{R}(P)$ perturbs smoothly with $\ell_e(d',h')>0$, and every perturbed face $F(d')$ stays strictly convex in an open hemisphere and admits a triangulation induced by the lower convex hull for $h'$ with $\ell\ge 0$ on interior diagonals. Thus every face of $\mathcal{R}(P(d',V,h'))$ still has all angles strictly less than $\pi$, so $h'\in\Int\mathcal{H}(d')$.
\end{proof}

\begin{lemma}\label{lem:cont}
Let $t\mapsto d_t\in D_{sc}(V)$ ($t\in[0,T]$) be a piecewise-$C^1$ path of strictly concave large spherical cone-metrics on a fixed finite vertex set $V$. Assume there exist $h_{\min,0}>0$, $M_u>\cosh h_{\min,0}$, and $\Phi\in L^1([0,T],[0,\infty))$ such that for every $t\in[0,T]$ and every $h\in\mathcal{H}(d_t)$ with $h_{\min,0}\le h_i\le h_{0,i}$ ($\forall i\in V$), the support function of $P(d_t,V,h)$ satisfies $\max_{S_g} u\le M_u$ and $\sum_{e\in E(\mathcal{T}_h)}\ell_e|\dot\alpha_e(t)|\le\Phi(t)$. Then for any $h_0\in\mathcal{H}(d_0)$ with $h_{0,i}\ge h_{\min,0}$, there exists $h_T\in\mathcal{H}(d_T)$ such that:
\begin{enumerate}[label=(\arabic*)]
\item $h_{\min,0}\le h_{T,i}\le h_{0,i}$ for all $i\in V$;
\item $F(d_T,h_T)\ge F(d_0,h_0)-\int_0^T\Phi(t)\,dt$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $I\subseteq[0,T]$ be the set of $t$ for which there exists $h_t\in\mathcal{H}(d_t)$ with $h_{\min,0}\le h_{t,i}\le h_{0,i}$ for all $i\in V$ and $F(d_t,h_t)\ge F(d_0,h_0)-\int_0^t\Phi(s)\,ds$. Clearly $0\in I$.

Suppose $t\in I$ and $t<T$. Lemma~\ref{lem:obs-rem} yields $h_t'\in\Int\mathcal{H}(d_t)$ with $h_{\min,0}\le h'_{t,i}\le h_{t,i}\le h_{0,i}$, $F(d_t,h_t')\ge F(d_t,h_t)$, and $h_t'\in\Int\mathcal{H}(d_s)$ for all $s\in[t,t+\zeta]$. Holding $h_s:=h_t'$ constant on $[t,t+\zeta]$ and integrating $\frac{d}{ds}F(d_s,h_t')=-\sum_e\ell_e(d_s,h_t')\dot\alpha_e(s)\ge -\Phi(s)$ (Proposition~\ref{prop:schlafli}) yields $[t,t+\zeta]\subset I$, so $I$ is right-open in $[0,T]$.

Now let $t_n\in I$ with $t_n\uparrow t_*\le T$, witnessed by $h^{(n)}\in\mathcal{H}(d_{t_n})$, and pass to a subsequence so that $h^{(n)}\to h_*\in[h_{\min,0},\max h_0]^V$. By Lemma~\ref{lem:net-grad}(3), every edge $e$ of a compatible triangulation $\mathcal{T}_{h^{(n)}}$ satisfies $\alpha_e\le 2\arccos(\cosh h_{\min,0}/M_u)<\pi$. The first assertion of Lemma~\ref{lem:net-grad}(2) shows that the convex piecewise-linear support functions $u^{(n)}$ on $(S_g,d_{t_n})$ are uniformly bounded by $M_u$ and uniformly $M_u$-Lipschitz. Extracting a uniform limit $u^{(n)}\to u_*$ on $(S_g,d_{t_*})$, we obtain a convex piecewise-linear function on $\cone(S_g,d_{t_*})$ agreeing with $\cosh h_*$ on $V$, which verifies all defining inequalities of $\mathcal{U}(d_{t_*})$ in Proposition~\ref{prop:U-poly}. Thus $h_*\in\mathcal{H}(d_{t_*})$ with $h_{\min,0}\le h_{*,i}\le h_{0,i}$. Continuity of $F$ then gives $F(d_{t_*},h_*)\ge F(d_0,h_0)-\int_0^{t_*}\Phi(s)\,ds$, so $t_*\in I$, showing that $I$ is closed. Therefore $I=[0,T]$.
\end{proof}

\begin{lemma}\label{lem:perim}
Let $P=P(d,V,h)$ ($d\in D_c(V)$, $h\in\mathcal{H}(d)$) satisfy $h_i\ge h_{\min}>0$ for all $i\in V$, $\max_{S_g} u\le M_u$, and $\|\nabla_{S^2} u\|\le M_u$. Then:
\begin{enumerate}[label=(\arabic*)]
\item On every edge $e\in E(\mathcal{T}_h)$, $\left[\frac{\partial u}{\partial n_e}\right]\ge\sinh(h_{\min})\,\ell_e$.
\item Along any geodesic segment $\psi\colon[0,L]\to(S_g,d)$ avoiding cone points in its interior, counting each transverse crossing of an edge $e\in E(\mathcal{T}_h)$ at angle $\gamma_e\in(0,\pi)$ with multiplicity,
\[
\sum_{\text{crossings of }\psi} \ell_e\sin\gamma_e \le \frac{(2+L)\,M_u}{\sinh h_{\min}}.
\]
\item At every vertex $w\in V$ of cone angle $\theta_w$, summing over oriented half-edges $\vec e$ incident to $w$ (counting each loop edge at $w$ twice),
\[
\Perim(F_w) := \sum_{\vec e\text{ at }w} \ell_e \le \frac{\theta_w M_u}{\sinh h_{\min}}.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By~\eqref{eq:normal-jump} and Section~\ref{sec:var-bricks}, we have $R_e=\sinh h_i\cosh h_{ij}\ge\sinh h_{\min}$, and also $2\sinh(\ell_e/2)\cosh\bigl((h_{ijk}-h_{ijl})/2\bigr)\ge\ell_e$.

(2) Setting $f(s):=u(\psi(s))$, we have $f''+f=\sum_{\text{crossings}}[\partial u/\partial n_e]\sin\gamma_e\,\delta_{s_e}$ distributionally on $(0,L)$; integrating from $0$ to $L$ and applying~(1) with $|f'|\le M_u$ and $f\le M_u$ gives $\sinh(h_{\min})\sum\ell_e\sin\gamma_e\le f'(L^-)-f'(0^+)+\int_0^L f(s)\,ds\le (2+L)M_u$.

(3) On the unit tangent circle $S^1_{\theta_w}$ of length $\theta_w$ at $w$, $g(\phi):=\partial_r u|_{r=0}(\phi)$ satisfies $g''+g=\sum_{\vec e\text{ at }w}[\partial u/\partial n_e]\,\delta_{\phi_{\vec e}}$ with $|g(\phi)|\le M_u$; integrating around $[0,\theta_w]$ yields $\sinh(h_{\min})\sum_{\vec e}\ell_e\le\int_0^{\theta_w}g(\phi)\,d\phi\le\theta_w M_u$.
\end{proof}
\section{Spherical Surgeries and Coarse Transport}\label{sec:surgery}

\subsection{Spherical boomerang identities}\label{sec:surgery-clear-lem}
Let $v\in V_{\mathrm{int}}(T)$ be an interior cone point of a $\CAT(1)$ spherical cone-triangle $(T,d)$ with three disjoint smooth shortest geodesic segments $[v,w_1],[v,w_2],[v,w_3]$ of lengths $x_1,x_2,x_3\in(0,\pi/4)$ meeting at $v$ with sector angles $\phi_1,\phi_2,\phi_3\in(0,\pi)$ summing to $\theta_v=2\pi+A^*_v>2\pi$, with indices taken modulo~$3$ so that $\phi_3$ lies between $x_1$ and $x_2$. For each $m\in\{1,2,3\}$, form the spherical triangle $\triangle_m(0)\subset S^2$ with sides $x_{m+1},x_{m-1}$ and included angle $\phi_m$, letting $c_m\in(|x_{m+1}-x_{m-1}|,x_{m+1}+x_{m-1})$ be its third side. For $t\ge 0$ (while $x_m+t<\pi/2$), form the spherical triangle $\triangle_m(t)\subset S^2$ on the same base $c_m$ with sides $x_{m+1}+t$, $x_{m-1}+t$ and opposite angles $\beta_m(t)$ (at $w_{m-1}$), $\alpha_m(t)$ (at $w_{m+1}$), and $\phi_m'(t)$ (at the moving apex $v'(t)$). Note that $|(x_{m+1}+t)-(x_{m-1}+t)|=|x_{m+1}-x_{m-1}|<c_m<x_{m+1}+x_{m-1}+2t$ holds for all $t\ge 0$.

Differentiating $\cos(x_2+t)=\cos(x_1+t)\cos c_3+\sin(x_1+t)\sin c_3\cos\alpha_3$ at fixed $c_3$, multiplying by $\sin(x_1+t)$, substituting $\cos c_3=\cos(x_1+t)\cos(x_2+t)+\sin(x_1+t)\sin(x_2+t)\cos\phi_3'$, and cancelling via the spherical sine law $\sin c_3\sin\alpha_3=\sin(x_2+t)\sin\phi_3'$ yields the spherical boomerang rates
\begin{align*}
\sin(x_1+t)\,\dot\alpha_3(t) &= \tan\!\left(\frac{\phi_3'(t)}{2}\right), \qquad \sin(x_2+t)\,\dot\beta_3(t) = \tan\!\left(\frac{\phi_3'(t)}{2}\right), \\
\dot\phi_3'(t) &= -\bigl(\cot(x_1+t)+\cot(x_2+t)\bigr)\tan\!\left(\frac{\phi_3'(t)}{2}\right) \\
&= -\cos(x_1+t)\,\dot\alpha_3(t)-\cos(x_2+t)\,\dot\beta_3(t).
\end{align*}
Since $\dot\alpha_m,\dot\beta_m>0$ and all sides remain less than $\pi/2$, we have $\triangle_m(0)\setminus[w_{m+1},w_{m-1}]\subset\Int(\triangle_m(t))$, so the \emph{spherical boomerang} $B_m(t):=\triangle_m(t)\setminus\Int(\triangle_m(0))$ is an embedded spherical region with inner edges $x_{m+1},x_{m-1}$ meeting at reflex angle $2\pi-\phi_m$ and outer edges $x_{m+1}+t,x_{m-1}+t$ meeting at $\phi_m'(t)<\phi_m$.

Cutting $(T,d)$ along $[v,w_1]\cup[v,w_2]\cup[v,w_3]$, gluing the inner edges of $B_m(t)$ to the sectors of $T$, and gluing the outer edges of $B_1(t),B_2(t),B_3(t)$ pairwise around $v'(t)$ makes the three copies of $v$ smooth ($\phi_m+(2\pi-\phi_m)=2\pi$ for all $t>0$). Setting $\dot\Theta_{w_m}(t):=\dot\alpha_{m-1}(t)+\dot\beta_{m+1}(t)$ for the rate of angle added at $w_m$, we obtain the angular and area rates
\begin{align}
\sin(x_m+t)\,\dot\Theta_{w_m}(t) &= \tan\!\left(\frac{\phi_{m+1}'(t)}{2}\right)+\tan\!\left(\frac{\phi_{m-1}'(t)}{2}\right) \qquad (m=1,2,3), \label{eq:boom-spoke}\\
\sum_{m=1}^3 \sin(x_m+t)\,\dot\Theta_{w_m}(t) &= 2\sum_{m=1}^3\tan\!\left(\frac{\phi_m'(t)}{2}\right), \qquad
-\dot\theta_{v'}(t) = \sum_{m=1}^3\cos(x_m+t)\,\dot\Theta_{w_m}(t), \label{eq:boom-sum}\\
\frac{d}{dt}\Area\bigl(B_1(t)\cup B_2(t)\cup B_3(t)\bigr)
&= \sum_{m=1}^3\bigl(1-\cos(x_m+t)\bigr)\dot\Theta_{w_m}(t) \notag\\
&= \sum_{m=1}^3\tan\!\left(\frac{x_m+t}{2}\right)\sin(x_m+t)\,\dot\Theta_{w_m}(t). \label{eq:boom-area}
\end{align}

Whenever $\phi_1'(t),\phi_2'(t),\phi_3'(t)\in(0,\pi)$, positivity of $\tan(\phi_1'(t)/2)$ gives
\begin{align*}
\sin(x_1+t)\,\dot\Theta_{w_1}(t) &= \tan\tfrac{\phi_2'}{2}+\tan\tfrac{\phi_3'}{2}
< \tan\tfrac{\phi_2'}{2}+\tan\tfrac{\phi_3'}{2}+2\tan\tfrac{\phi_1'}{2} \\
&= \sin(x_2+t)\,\dot\Theta_{w_2}(t)+\sin(x_3+t)\,\dot\Theta_{w_3}(t),
\end{align*}
and hence
\begin{equation}\label{eq:two-leg-dom}
\sum_{m=1}^3 \sin(x_m+t)\,\dot\Theta_{w_m}(t) < 2\Bigl(\sin(x_2+t)\,\dot\Theta_{w_2}(t)+\sin(x_3+t)\,\dot\Theta_{w_3}(t)\Bigr).
\end{equation}
Moreover, by strict convexity of $\phi\mapsto\tan(\phi/2)$ on $(0,\pi)$ and $\sum_{m=1}^3\phi_m'(t)\ge 2\pi$, Jensen's inequality gives $\sum_{m=1}^3\tan(\phi_m'(t)/2)\ge 3\sqrt{3}$, whence
\begin{equation}\label{eq:jensen-boom}
\sum_{m=1}^3 \sin(x_m+t)\,\dot\Theta_{w_m}(t) \ge 6\sqrt{3}, \qquad -\dot\theta_{v'}(t) \ge 6\sqrt{3}\cot\bigl(r_{\max}(t)\bigr),
\end{equation}
where $r_{\max}(t):=\max_m(x_m+t)<\pi/2$.

We begin with a corner-distance bound inside any small $\CAT(1)$ cone-triangle.

\begin{lemma}\label{lem:corner-dist}
Let $(T,d)$ be a globally $\CAT(1)$ spherical cone-triangle with vertices $A_1,A_2,A_3$, smooth geodesic boundary edges $e_1=[A_2,A_3]$, $e_2=[A_3,A_1]$, $e_3=[A_1,A_2]$ of lengths $l_1,l_2,l_3\le\Delta<\pi/4$, non-degenerate model $S^2$ triangle $T_0$ ($\lambda_m^0<\pi$), and $\diam(T,d)\le 2\Delta$. Then for every $v\in\Int(T)$ and every $m\in\{1,2,3\}$, the open shortest path $(v,A_m)$ lies in $\Int(T)$ and satisfies $d(v,A_m)<\Delta$.
\end{lemma}

\begin{proof}
By $\CAT(1)$ comparison against $T_0$, the corner angles of $(T,d)$ satisfy $\lambda_m\le\lambda_m^0<\pi$. Since each $e_m$ is a smooth geodesic segment of length at most $\Delta<\pi$ in globally $\CAT(1)$ $(T,d)$, any shortest path $[A_m,v]$ cannot touch $\partial T\setminus\{A_m\}$: by uniqueness of minimizing geodesics of length less than $\pi$, it would otherwise coincide with a boundary edge or cut across a corner of angle less than $\pi$, which is impossible. Thus $(v,A_m)\subset\Int(T)$. Since every interior cone angle is at least $2\pi$, we may extend $[A_m,v]$ forward as a local geodesic inside $T$. Because $(T,d)$ is globally $\CAT(1)$ of diameter at most $2\Delta<\pi$, the extended geodesic is globally minimizing in $T$ and must exit $\partial T$ at a unique point $b\in\Int(e_m)$ (say $m=2$, $b\in\Int(e_2)=(A_3,A_1)$) at distance $d(A_2,b)>d(A_2,v)$. Applying $\CAT(1)$ comparison on $\triangle(A_1,A_2,A_3)$ against $T_0$ gives $d(A_2,b)\le d_{T_0}(\bar A_2,\bar b)<\Delta$, where strict inequality holds because $\bar b\in(\bar A_3,\bar A_1)$ and the spherical disk $\overline{B}_{S^2}(\bar A_2,\Delta)$ is strictly convex for $\Delta<\pi/2$ with $\bar A_1,\bar A_3\in\overline{B}_{S^2}(\bar A_2,\Delta)$. Hence $d(v,A_2)<d(b,A_2)<\Delta$.
\end{proof}

\begin{lemma}\label{lem:two-leg}
Let $(T,d)$ satisfy the hypotheses of Lemma~\ref{lem:corner-dist} with nonempty finite interior cone set $V_{\mathrm{int}}(T)$. Let $v\in V_{\mathrm{int}}(T)$ minimize $h_\partial(u):=\dist_d(u,\partial T)$, and relabel vertices so $h_\partial(v)=\dist_d(v,e_1)=:h>0$. Then the open shortest paths $(v,A_2)$ and $(v,A_3)$ contain no point of $V_{\mathrm{int}}(T)$.
\end{lemma}

\begin{proof}
We show that $\dist_d(p,e_1)<h$ for every $p\in(v,A_2)$ (and symmetrically for $(v,A_3)$); since $h_\partial(p)\le\dist_d(p,e_1)<h=\min_{V_{\mathrm{int}}(T)} h_\partial$, no such $p$ can belong to $V_{\mathrm{int}}(T)$. Choose $q\in e_1=[A_2,A_3]$ achieving $d(v,q)=h$.

If $q=A_2$, then $d(p,e_1)\le d(p,A_2)<d(v,A_2)=h$ directly. Suppose now that $q\in(A_2,A_3]$, and consider the non-degenerate geodesic triangle $\triangle(v,q,A_2)$ with sides $h=d(v,q)<\Delta$, $b:=d(q,A_2)\in(0,\Delta]$, and $c:=d(v,A_2)<\Delta$ (by Lemma~\ref{lem:corner-dist}), so its perimeter is less than $3\Delta<2\pi$. Pick $v_\delta\in[q,v]$ close enough to $q$ that $B_d(q,2\delta)\cap T$ is isometric to a round spherical half-disk (when $q\in\Int(e_1)$) or a spherical sector of angle $\lambda_3<\pi$ (when $q=A_3$). Minimality of $d(v_\delta,q)$ along $[q,A_2]\subset e_1$ implies directly in round $S^2$ that $\angle_d(v,q,A_2)\ge\pi/2$. By $\CAT(1)$ angle comparison, in the spherical comparison triangle $\bar\triangle(\bar v,\bar q,\bar A_2)\subset S^2$ we have $\bar\angle(\bar v,\bar q,\bar A_2)\ge\angle_d(v,q,A_2)\ge\pi/2$.

Since $h,b,c<\Delta<\pi/4$ and $\cos\bar\angle(\bar q)\le 0$, we have $\cos c\le\cos h\cos b$, whence $\bar\alpha:=\bar\angle(\bar v,\bar A_2,\bar q)\in(0,\pi/2)$. For any $\bar p(t)\in(\bar A_2,\bar v)$ at distance $t\in(0,c)$ from $\bar A_2$, drop the spherical perpendicular from $\bar p(t)$ to the great circle $\bar A_2\bar q$, landing at $\bar q'(t)$ at distance $s(t)=\arctan(\tan t\cos\bar\alpha)$ from $\bar A_2$ with altitude $f(t)=\arcsin(\sin t\sin\bar\alpha)$. Both $s(t)$ and $f(t)$ are strictly increasing on $(0,c)\subset(0,\pi/4)$, with $0<f(t)<f(c)\le h<\pi/4$. If $s(t)\le b$, the foot $\bar r:=\bar q'(t)$ lies on $[\bar q,\bar A_2]$ and $d_{S^2}(\bar p(t),\bar r)=f(t)<f(c)\le h$. If instead $s(t)>b$, then $0<s(t)-b<s(c)-b<s(c)<c<\pi/4$, so the spherical Pythagorean theorem on the right triangles $\bar p(t)\bar q'(t)\bar q$ and $\bar v\bar q'(c)\bar q$ gives
\[
\cos d_{S^2}(\bar p(t),\bar q) = \cos f(t)\cos(s(t)-b) > \cos f(c)\cos(s(c)-b) = \cos d_{S^2}(\bar v,\bar q) = \cos h,
\]
so taking $\bar r:=\bar q\in[\bar q,\bar A_2]$ gives $d_{S^2}(\bar p(t),\bar r)<h$. Letting $r\in[q,A_2]\subset e_1$ correspond to $\bar r$, $\CAT(1)$ comparison on $\triangle(v,q,A_2)$ yields $\dist_d(p,e_1)\le d(p,r)\le d_{S^2}(\bar p(t),\bar r)<h$.
\end{proof}

\begin{corollary}\label{cor:strict-phi}
Under the hypotheses of Lemma~\ref{lem:two-leg}, assume in addition that $\Area(T,d)<\pi$. Then the three shortest segments $\gamma_m=[v,A_m]$ ($m=1,2,3$) are pairwise disjoint except at $v$, and their three sector angles $\phi_1,\phi_2,\phi_3$ at $v$ satisfy $\phi_m\in(0,\pi)$.
\end{corollary}

\begin{proof}
By Lemma~\ref{lem:two-leg}, $(v,A_2)$ and $(v,A_3)$ contain no cone points. Since minimizing geodesics cannot branch at smooth points, neither $(v,A_2)$ nor $(v,A_3)$ can share an initial segment with any other $\gamma_m$; hence $\gamma_1,\gamma_2,\gamma_3$ are pairwise disjoint except at $v$, so $\phi_1,\phi_2,\phi_3>0$, and they partition $T$ into three embedded sector subdisks $T_1=(vA_2A_3)$, $T_2=(vA_3A_1)$, $T_3=(vA_1A_2)$. Each subdisk $(T_m,d_{T_m})$ is locally $\CAT(1)$ everywhere: interior points and open boundary edges are locally $\CAT(1)$, any spherical sector of angle $\beta>0$ (including at $v$ and at cone points along $(v,A_1)$) is locally $\CAT(1)$ by Reshetnyak's gluing theorem~\cite[Theorem~II.11.3]{BH99}, and local geodesics in $T_m$ cannot pass through the convex boundary corners $A_{m\pm 1}$ of angle less than $\pi$. Moreover, each subdisk has area less than $\Area(T,d)<\pi$, so $(T_m,d_{T_m})$ contains no non-constant closed local geodesic by the Gauss--Bonnet disk-area bound $\Area(D_\gamma)\ge\pi$ from Lemma~\ref{lem:conv}(4), and is therefore globally $\CAT(1)$~\cite[Ch.~II.5]{BH99}. If some $\phi_m\ge\pi$, then in the globally $\CAT(1)$ subdisk $(T_m,d_{T_m})$ the concatenation $[A_{m+1},v]\cup[v,A_{m-1}]$ would be a local geodesic of length $d(v,A_{m+1})+d(v,A_{m-1})<2\Delta<\pi$ distinct from the boundary edge $e_m=[A_{m+1},A_{m-1}]$, contradicting uniqueness of local geodesics of length less than $\pi$ in $(T_m,d_{T_m})$. Hence $\phi_m\in(0,\pi)$ for all $m=1,2,3$.
\end{proof}

\subsection{Tripod-boomerang surgery on triangles}\label{sec:surgery-boom}
At each step $s=1,\dots,k:=|V_{\mathrm{int}}(T)|$, select $v_s:=\argmin_{u\in V_{\mathrm{int}}(T_{s-1})}\dist_{d_{s-1}}(u,\partial T)$, relabel corners so $h_\partial(v_s)=\dist(v_s,e_1)$, and let $w_m$ ($m=1,2,3$) be the first point of $V_{\mathrm{int}}(T_{s-1})\cup\{A_m\}$ encountered along $(v_s,A_m]$. By Lemma~\ref{lem:two-leg}, $w_2=A_2$ and $w_3=A_3$ are boundary corners, while $w_1\in V_{\mathrm{int}}(T_{s-1})\cup\{A_1\}$ is the first cone point along $(v_s,A_1]$; thus every open segment $(v_s,w_m)$ contains no cone points. We inflate the three spherical boomerangs $B_1(t),B_2(t),B_3(t)$ of Section~\ref{sec:surgery-clear-lem} along $[v_s,w_1],[v_s,A_2],[v_s,A_3]$ until $\theta_{v_s'}(t)$ reaches $2\pi$ at $t=\tau_s$, where the flat vertex $v_s'(\tau_s)$ is removed.

\begin{theorem}\label{thm:boomerang}
Let $(S_g,d_0)$ ($d_0\in D_{sc}(V_0)$) be triangulated by a strictly short geodesic triangulation $\mathcal{T}$ with $V(\mathcal{T})\subseteq V_0$, smooth geodesic edges of length $l_e\le\Delta<\min\bigl(\frac{1}{4},\frac{3}{8}\sysess(d_0)\bigr)$, non-degenerate model $S^2$ triangles $T_0$, and interior excess $A^*(T,d_0)<\frac{1}{4}$ on every $T\in\mathcal{T}$. Performing truncated tripod-boomerang surgery sequentially on every triangle $T\in\mathcal{T}$ yields a piecewise real-analytic path $d_t$ from $d_0$ to the coarse metric $\overline{d}_0\in D_{sc}(V(\mathcal{T}),\mathcal{T})$ whose triangles are the model $S^2$ triangles $T_0$, with the following properties:
\begin{enumerate}[label=(\arabic*)]
\item On each triangle $T$ with $k=|V_{\mathrm{int}}(T)|$, no interior cone point ever splits; on every open step $[0,\tau_s)$ the vertex set is constant, and at $t=\tau_s$ the vertex $v_s'(\tau_s)$ becomes flat ($\theta=2\pi$) and is deleted. After $k$ steps, $(T_k,d_k)\cong T_0$.
\item Throughout every step $s$ and all $t\in[0,\tau_s]$, $(T_t,d_t)$ is globally $\CAT(1)$ with fixed boundary lengths $(l_1,l_2,l_3)$, non-decreasing boundary angles $\lambda_m(t)\le\lambda_m^0<\pi$, $A^*(T_t)\le A^*(T,d_0)$, $d_{T_t}(A_m,p)\le\Delta$ for all $p\in T_t$, $\diam(T_t)\le 2\Delta$, and $x_m^{(s)}+t<1.1\Delta<\frac{3}{2}\Delta<\pi/4$.
\item There exist $\Delta_0(d)>0$ and a family of homeomorphisms $\Phi_t\colon S_g\to S_g$, fixing $V(\mathcal{T})$ and mapping each $T\in\mathcal{T}$ onto itself, such that for every $t$ along the surgery,
\[
\sup_{x,y\in S_g}\bigl|d_t(\Phi_t(x),\Phi_t(y))-d_0(x,y)\bigr| \le 8\Delta + 8 N_0\sin(2\Delta)\,A^*(S_g,d_0),
\]
where $N_0:=\lceil\diam(S_g,d_0)/\min(\pi/2,\frac{1}{4}\sysess(d_0))\rceil+1$. In particular, for all sufficiently small $\Delta$ and all $d_0$ uniformly close to $d$ with $|\cdot|_{d_0}\rightharpoonup|\cdot|_d$, every intermediate metric $d_t$ satisfies $\sysc(d_t)>2\pi$.
\item On each triangle $T$,
\[
\sum_{s=1}^k\int_0^{\tau_s}\sum_{m=1}^3\sin\bigl(x_m^{(s)}+t\bigr)\dot\Theta_{w_m^{(s)}}(t)\,dt < \frac{8}{3}\sin(2\Delta)\,A^*(T,d_0), \qquad \sum_{s=1}^k \tau_s < \frac{4}{9\sqrt{3}}\sin(2\Delta)\,A^*(T,d_0).
\]
Consequently, for any deformation of convex Fuchsian dual cone-manifolds via Lemmas~\ref{lem:flat-del}--\ref{lem:cont} along either direction ($d_0\to\overline{d}_0$ or $\overline{d}_0\to d_0$) with coarse vertex heights in $[h_{\min,0},H_{\max}]$, so that $M_u:=\frac{\cosh H_{\max}}{\cos(\Delta/2)\cos(2\Delta)}$ by Lemma~\ref{lem:net-grad}(3),
\begin{align*}
\Delta F(d_0\to\overline{d}_0),\;\Delta F(\overline{d}_0\to d_0)
\;\ge\; -\frac{8(2+2\Delta+3\pi)\,M_u}{3\sinh h_{\min,0}}\,\sin(2\Delta)\,A^*(S_g,d_0) - \eps_{\mathrm{ins}},
\end{align*}
where $\eps_{\mathrm{ins}}=0$ in the forward direction and can be made arbitrarily small via Lemma~\ref{lem:eta-chip} in the reverse direction; on open reverse steps, in fact, $dF/d(-t)\ge 0$.
\end{enumerate}
\end{theorem}

\begin{proof}
Parts~(1) and~(2) follow by induction on the step $s$ via an open-closed argument on $[0,\tau_s]$. Suppose that the triangle $(T_{s-1},d_{s-1})$ is globally $\CAT(1)$ with $A^*(T_{s-1})\le A^*(T,d_0)<1/4$, $\diam(T_{s-1})\le 2\Delta$, and $\Area(T_{s-1})<0.3<\pi$; at $s=1$ this holds because Gauss--Bonnet at $t=0$ gives $\Area(T,d_0)=A^*(T,d_0)+\sum\lambda_m-\pi\le A^*(T,d_0)+\Area(T_0)<\frac{1}{4}+\frac{1}{2}\Delta^2<0.3$. Since $\Area(T_{s-1})<0.3<\pi$, Lemmas~\ref{lem:corner-dist}, \ref{lem:two-leg}, and Corollary~\ref{cor:strict-phi} apply and give $x_m^{(s)}<\Delta$, $w_2=A_2$, $w_3=A_3$, and $\phi_m(0)\in(0,\pi)$.

Let $J\subseteq[0,\tau_s]$ be the maximal connected interval containing $0$ on which $r_{\max}(t):=\max_m(x_m^{(s)}+t)<\pi/4$, $\phi_m'(t)\in(0,\pi)$ for all $m$, and $\Area(T_t)<\pi$. Clearly $0\in J$ and $J$ is relatively open in $[0,\tau_s]$.

On $J$, $A^*(T_t)$ decreases strictly. Since $w_2=A_2$ and $w_3=A_3$ lie on $\partial T$, the only interior cone points whose angles change are $v_s'(t)$ (at rate $\dot\theta_{v_s'}$) and possibly $w_1$ (at rate at most $\dot\Theta_{w_1}$). Using~\eqref{eq:boom-sum}, \eqref{eq:two-leg-dom}, and $\tan(\frac{x_1+t}{2})\tan(x_m+t)<\tan(\frac{\pi}{8})\tan(\frac{\pi}{4})=\sqrt{2}-1<1$ on $x_m+t<\pi/4$, we obtain
\begin{align*}
\frac{d}{dt}A^*(T_t) &\le \bigl(1-\cos(x_1+t)\bigr)\dot\Theta_{w_1} - \cos(x_2+t)\dot\Theta_{w_2} - \cos(x_3+t)\dot\Theta_{w_3} \\
&< \tan\!\left(\frac{x_1+t}{2}\right)\Bigl(\sin(x_2+t)\dot\Theta_{w_2}+\sin(x_3+t)\dot\Theta_{w_3}\Bigr) \\
&\qquad - \cos(x_2+t)\dot\Theta_{w_2} - \cos(x_3+t)\dot\Theta_{w_3} < 0.
\end{align*}
Hence $A^*(T_t)\le A^*(T_{s-1})\le A^*(T,d_0)<1/4$ throughout $J$.

Set $r(t):=r_{\max}(0)+t$. By~\eqref{eq:jensen-boom}, $-\frac{d\theta_{v_s'}}{dr}\ge 6\sqrt{3}\cot r(t)=6\sqrt{3}\frac{d}{dr}\ln\sin r(t)$. Integrating over $[0,t]$ yields $A^*_{v_s}\ge\theta_{v_s'}(0)-\theta_{v_s'}(t)\ge 6\sqrt{3}\ln\frac{\sin r(t)}{\sin r(0)}$, hence
\[
\sin r(t) \le e^{A^*_{v_s}/(6\sqrt{3})}\sin r(0) < e^{1/(24\sqrt{3})}\sin\Delta < 1.025\sin\Delta < \sin(1.1\Delta),
\]
so the spoke lengths satisfy $x_m^{(s)}+t<1.1\Delta<\frac{3}{2}\Delta<\pi/4$ throughout $J$, and $\theta_{v_s'}(t)$ reaches $2\pi$ at a finite time $\tau_s<0.1\Delta$.

The angles $\phi_m'(t)$ remain uniformly bounded away from $0$ and $\pi$. Since $\dot\phi_m'<0$, we have $\phi_m'(t)\le\phi_m(0)<\pi$ for all $m$; since $\sum_{k=1}^3\phi_k'(t)\ge 2\pi$, each $\phi_m'(t)\ge 2\pi-\phi_{m+1}'(t)-\phi_{m-1}'(t)\ge 2\pi-\phi_{m+1}(0)-\phi_{m-1}(0)>0$, giving a uniform positive lower bound independent of $t$.

Every point of $T_t$ is locally $\CAT(1)$, since interior cone angles are at least $2\pi$, boundary edges are smooth, and each corner $A_m$ is locally isometric to a spherical sector of angle $\lambda_m(t)$. If $T_t$ contained a non-constant closed local geodesic $\gamma$, an innermost simple subloop would bound an embedded topological disk $D_\gamma\subset T_t$ whose piecewise-geodesic boundary has at most one corner of interior angle $\alpha\ge 0$ and non-positive interior turning $\tau_{\mathrm{int}}\le 0$ along its local geodesic arc. By Gauss--Bonnet on $D_\gamma$,
\[
\Area(D_\gamma) = \pi + \alpha + A^*(\Int D_\gamma) - \tau_{\mathrm{int}} \ge \pi
\]
(or at least $2\pi$ if smooth), contradicting $\Area(T_t)<\pi$. Therefore $(T_t,d_t)$ has no closed local geodesic and is globally $\CAT(1)$~\cite[Ch.~II.5]{BH99}. By $\CAT(1)$ comparison against $T_0$, $\lambda_m(T_t)\le\lambda_m^0<\pi$, and Gauss--Bonnet on $T_t$ gives
\[
\Area(T_t) = A^*(T_t) + \sum_{m=1}^3\lambda_m(T_t) - \pi \le A^*(T,d_0) + \Area(T_0) < \frac{1}{4}+\frac{1}{2}\Delta^2 < 0.3 < \pi.
\]
By Lemma~\ref{lem:corner-dist}, $d_{T_t}(A_m,p)\le\Delta$ for all $p\in T_t$ and hence $\diam(T_t)\le 2\Delta$.

Because all strict inequalities defining $J$ remain uniformly separated from their endpoints ($1.1\Delta<\pi/4$ and $0.3<\pi$), $J$ is closed in $[0,\tau_s]$, so $J=[0,\tau_s]$. At $t=\tau_s$, $v_s'(\tau_s)$ has $\theta=2\pi$ and is removed, reducing $|V_{\mathrm{int}}|$ by~$1$. After $k$ steps, $V_{\mathrm{int}}(T_k)=\emptyset$ and $(T_k,d_k)\cong T_0$, proving~(1) and~(2).

Turning to~(4), by~\eqref{eq:two-leg-dom}, $w_2=A_2$, $w_3=A_3$, and $x_2+t,x_3+t<1.1\Delta<2\Delta$, we have
\[
\int_0^{\tau_s}\sum_{m=1}^3\sin\bigl(x_m^{(s)}+t\bigr)\dot\Theta_{w_m^{(s)}}(t)\,dt < 2\sin(2\Delta)\bigl(\Delta\lambda_{A_2}^{(s)}+\Delta\lambda_{A_3}^{(s)}\bigr).
\]
Summing over $s=1,\dots,k$ gives less than $2\sin(2\Delta)\sum_{m=1}^3(\lambda_m^0-\lambda_m(T,d_0))$. Using~\eqref{eq:boom-area},
\begin{align*}
\Area(T_0)-\Area(T,d_0) &= \sum_{s=1}^k\int_0^{\tau_s}\sum_{m=1}^3\tan\!\left(\frac{x_m^{(s)}+t}{2}\right)\sin\bigl(x_m^{(s)}+t\bigr)\dot\Theta_{w_m^{(s)}}\,dt \\
&\le 2\tan(\Delta)\sin(2\Delta)\sum_{m=1}^3\bigl(\lambda_m^0-\lambda_m(T,d_0)\bigr).
\end{align*}
Combining this with Gauss--Bonnet $\sum_{m=1}^3(\lambda_m^0-\lambda_m(T,d_0))=A^*(T,d_0)+(\Area(T_0)-\Area(T,d_0))$ and $2\tan(\Delta)\sin(2\Delta)<1/4$ (for $\Delta<1/4$) yields $\sum_{m=1}^3(\lambda_m^0-\lambda_m(T,d_0))\le\frac{4}{3}A^*(T,d_0)$, giving the integrated cost bound $<\frac{8}{3}\sin(2\Delta)\,A^*(T,d_0)$ and (via~\eqref{eq:jensen-boom}) $\sum_{s=1}^k\tau_s<\frac{4}{9\sqrt{3}}\sin(2\Delta)\,A^*(T,d_0)$.

Along each open step $[0,\tau_s)$, the path $t\mapsto d_t$ is real-analytic in $D_{sc}(V)$, so on $[t,t+\xi)$ a single compatible triangulation exists and $F\in C^1$ across flip walls by Proposition~\ref{prop:schlafli}. To bound the decrease in $F$, we compute $\dot\alpha_e(t)$ for every edge $e\in E(\mathcal{T}_h)$ by separating interior crossings from endpoint contributions. Across each seam $\gamma_m'(t)=[v_s'(t),w_m]$, the metric variation opens a normal spherical wedge by rigid rotation around $w_m$ at angular rate $\dot\Theta_{w_m}(t)$. Since infinitesimal rotation on $S^2$ is a Killing vector field $\xi_m$, its tangential projection $\xi_m(\gamma(s))\cdot\hat T(s)$ is constant along $e$ and introduces no shear. Thus each transverse crossing of $e$ with $\gamma_m'(t)$ at distance $r_j\in(0,x_m+t)$ from $w_m$ and angle $\gamma_j\in(0,\pi)$ contributes $+\sin(r_j)\sin(\gamma_j)\dot\Theta_{w_m}(t)\ge 0$ to $\dot\alpha_e(t)$, additively over multiple crossings. If a seam $\gamma_m'(t)$ coincides with $e$, its length rate $+1$ is accounted for by the moving-apex contribution below. At any endpoint of $e$ at $w_m$ (including loops at $w_m$), we have $\xi_m(w_m)=0$, so the contribution to $\dot\alpha_e(t)$ is $0$. Finally, at the moving apex $v_s'(t)$ (including loops at $v_s'(t)$), in sector $B_m(t)$ the apex advances along the outward angle bisector of $\phi_m'(t)$ at speed $\frac{1}{\cos(\phi_m'(t)/2)}\le 1+\tan(\phi_m'(t)/2)<2\sum_{j=1}^3\tan(\phi_j'(t)/2)=\sum_{j=1}^3\sin(x_j+t)\dot\Theta_{w_j}(t)$, since $\sec\theta-\tan\theta=\frac{\cos\theta}{1+\sin\theta}<1$ on $(0,\pi/2)$. Each oriented half-edge $\vec e$ incident to $v_s'(t)$ at angle $\delta_{\vec e}\in[0,\phi_m'/2]$ from the bisector lengthens at rate $+\frac{\cos\delta_{\vec e}}{\cos(\phi_m'/2)}\in\bigl[1,\frac{1}{\cos(\phi_m'/2)}\bigr]$, so every loop at $v_s'(t)$ receives both half-edge contributions automatically.

Every contribution is non-negative, so $\dot\alpha_e(t)\ge 0$ for all $e\in E(\mathcal{T}_h)$; on open reverse steps this gives $\frac{dF}{d(-t)}=+\sum_e\ell_e\dot\alpha_e\ge 0$. Summing $\ell_e|\dot\alpha_e(t)|$ over all $e\in E(\mathcal{T}_h)$ and applying Lemma~\ref{lem:perim}(2) along each seam $\gamma_m'(t)$ of length less than $2\Delta$, together with Lemma~\ref{lem:perim}(3) at $v_s'(t)$ where $\theta_{v_s'}(t)\le 2\pi+A^*(T,d_0)<3\pi$, yields
\[
\sum_{e\in E(\mathcal{T}_h)}\ell_e|\dot\alpha_e(t)| \le \frac{(2+2\Delta+3\pi)\,M_u}{\sinh h_{\min,0}}\sum_{m=1}^3\sin\bigl(x_m^{(s)}+t\bigr)\dot\Theta_{w_m^{(s)}}(t).
\]
Integrating over $t\in[0,\tau_s]$, summing over all steps and all $T\in\mathcal{T}$, and transporting via Lemma~\ref{lem:cont} yields the stated lower bound on $\Delta F$ in both directions. In the forward direction we apply Lemma~\ref{lem:flat-del} at each flat-vertex deletion; in reverse we apply Lemma~\ref{lem:obs-rem} to enter $\Int\mathcal{H}$, insert the flat vertex via Lemma~\ref{lem:eta-chip}, hold $h$ constant on a short interval entering $D_{sc}(V)$, and then apply Lemma~\ref{lem:cont}.

It remains to prove~(3). For any two boundary points $p,q\in\partial T$ and any step $s$, let $\psi$ be the $d_t$-shortest path from $p$ to $q$ inside $T_t$. Since $T_t$ is globally $\CAT(1)$, $\psi$ crosses each seam $\gamma_m'(t)$ at most once, and if it passes through $v_s'(t)$ it receives at most $2/\cos(\phi_m'/2)$ from the moving apex. Applying the same first-variation formula for seam crossings and endpoints therefore gives
\[
0 \le \frac{d}{dt}d_{T_t}(p,q) \le 3\sum_{m=1}^3\sin\bigl(x_m^{(s)}+t\bigr)\dot\Theta_{w_m^{(s)}}(t).
\]
Integrating over all steps on $T$ yields $0\le d_{T_t}(p,q)-d_{T,d_0}(p,q)\le 8\sin(2\Delta)\,A^*(T,d_0)$ for all $p,q\in\partial T$. Choose homeomorphisms $\Phi_t\colon S_g\to S_g$ fixing $V(\mathcal{T})$, preserving every edge of $\mathcal{T}$ isometrically, and mapping each $T$ onto $T_t$. Given $x,y\in S_g$, break a $d_0$-shortest path $\sigma$ from $x$ to $y$ into at most $N_0:=\lceil\diam(S_g,d_0)/\min(\pi/2,\frac{1}{4}\sysess(d_0))\rceil+1$ subsegments $\sigma_j$, each lying in a globally $\CAT(1)$ injective ball of $(\widetilde{S_g},\tilde d_0)$. Lifted triangles of $\mathcal{T}$ are geodesically convex in $(\widetilde{S_g},\tilde d_0)$, and two distinct lifts $\widetilde{T}_1,\widetilde{T}_2$ of the same triangle $T$ have vertices separated by at least $\sysess(d_0)>2\Delta+\frac{1}{4}\sysess(d_0)$ while $d_T(A_m,p)\le\Delta$ by Lemma~\ref{lem:corner-dist}. Thus each $\sigma_j$ intersects at most one lift of $T$ and meets each triangle $T$ in at most one connected arc, entering and exiting through $\partial T$ except at the endpoints $x,y$ where $\diam(T)\le 2\Delta$ adds at most $4\Delta$. Replacing each interior arc across $T$ by the corresponding $d_t$-shortest path in $T_t$ increases total length by at most $8\sin(2\Delta)\,A^*(T,d_0)$ per visited triangle per subsegment, giving $d_t(\Phi_t(x),\Phi_t(y))-d_0(x,y)\le 8\Delta+8 N_0\sin(2\Delta)\,A^*(S_g,d_0)$. Conversely, $d_{T_t}\ge d_{T,d_0}$ on $\partial T$ yields $d_0(x,y)\le d_t(\Phi_t(x),\Phi_t(y))+8\Delta$, proving the uniform bound.

Consequently, as $\Delta\to 0$ and $d_0\to d$ uniformly with $|\cdot|_{d_0}\rightharpoonup|\cdot|_d$, every intermediate metric $d_t$ converges uniformly to $d$ on $S_g\times S_g$, and $\tilde d_t\to\tilde d$ uniformly on compact subsets of $\widetilde{S_g}$. Because $|\cdot|_d$ is atomless (even at atoms of $\mu_d$), $|\cdot|_{d_0}\rightharpoonup|\cdot|_d$, and the surgery adds total area at most $\frac{8}{3}\tan(\Delta)\sin(2\Delta)A^*(S_g,d_0)\to 0$ across all of $S_g$, we can cover $S_g$ by finitely many open topological disks $U_x$ whose lifts to $\widetilde{S_g}$ satisfy $\Area_{\tilde d_t}(U_x)<0.2<\pi$ uniformly for small $\Delta$ and large $m$. Let $r_{\mathrm{loc}}\in(0,\pi/4)$ be smaller than half the Lebesgue number of this cover for $d$. If two distinct local geodesics of length less than $r_{\mathrm{loc}}$ in $(\widetilde{S_g},\tilde d_t)$ joined the same endpoints, an innermost simple sub-bigon $D\subset U_x$ would satisfy $\Area_{\tilde d_t}(D)<0.2<\pi$. Gauss--Bonnet on $D$ would then give $\alpha_1+\alpha_2\le\Area_{\tilde d_t}(D)<0.2<\pi$, so both corner angles $\alpha_1,\alpha_2$ are less than $\pi$. This makes $D$ locally $\CAT(1)$ with no closed local geodesic, since its area is less than $\pi$, and hence globally $\CAT(1)$, contradicting the existence of two distinct local geodesics of length less than $\pi$ joining the same endpoints. Thus every local geodesic of length less than $r_{\mathrm{loc}}$ in $(\widetilde{S_g},\tilde d_t)$ is minimizing. Repeating the small-disk Gauss--Bonnet argument and Arzel\`a--Ascoli extraction from Lemma~\ref{lem:conv}(4) then proves $\liminf\sysc(d_t)\ge\sysc(d)>2\pi$, so $\sysc(d_t)>2\pi$ holds uniformly along the entire surgery for small $\Delta$ and large $m$.
\end{proof}

\subsection{Removing cone points from coarse edges}\label{sec:surgery-clear}
By Corollary~\ref{cor:edge-excess}, for large $m$ the realized triangulation $\mathcal{T}$ on $\widetilde{d}_m^{\mathrm{pull}}$ may still contain cone points of small total excess $A^*_{\mathrm{edge}}(m)\to 0$ on open coarse edges $\Int(\psi_m(e))$. Before applying Theorem~\ref{thm:boomerang} on each triangle, we clear all cone points off $\bigcup_{e\in E(\mathcal{T})}\Int(\psi_m(e))$ using a two-phase boomerang deformation that neither splits vertices nor displaces the edge laterally.

\begin{proposition}\label{prop:edge-clear}
Let $\mathcal{T}$ be a fixed strictly short triangulation from Proposition~\ref{prop:triang} with $E:=|E(\mathcal{T})|$ edges, all of length at most $0.95\Delta$ where $\Delta<\frac{1}{8}$, realized on $d_0:=\widetilde{d}_m^{\mathrm{pull}}\in D_{sc}(V_0)$. Assume that $m$ is large enough that all corner angles of $\mathcal{T}$ in $d_0$ satisfy $\lambda_{\min}\ge 19^\circ$, $d_0$ is uniformly close to $d$ with $|\cdot|_{d_0}\rightharpoonup|\cdot|_d$, and the open-edge excess satisfies $2^E A^*_{\mathrm{edge}}(m)<\min(\frac{1}{16},\frac{\cos(2\Delta)}{4\Delta})$ and $\frac{2}{3}\sin(2\Delta)\cdot 2^E A^*_{\mathrm{edge}}(m)<0.05\Delta$. Then there is a finite sequence of piecewise-$C^1$ boomerang deformations from $d_0$ to a metric $d_0^{\mathrm{cl}}\in D_{sc}(V_0^{\mathrm{cl}})$ with $V(\mathcal{T})\subseteq V_0^{\mathrm{cl}}$ such that:
\begin{enumerate}[label=(\arabic*)]
\item every edge $e\in E(\mathcal{T})$ is a smooth geodesic segment in $d_0^{\mathrm{cl}}$ with no interior cone points, $|l_e(d_0^{\mathrm{cl}})-l_e(d_0)|\le C_0\Delta\cdot 2^E A^*_{\mathrm{edge}}(m)$ (uniform $C_0$), $A^*(T,d_0^{\mathrm{cl}})\le A^*(T,d_0)+2^E A^*_{\mathrm{edge}}(m)$, and $\diam(T,d_0^{\mathrm{cl}})\le 2\Delta+C_0\Delta\cdot 2^E A^*_{\mathrm{edge}}(m)$;
\item all intermediate metrics stay in $D_{sc}$ with $\sysc>2\pi$, and for any transport of convex Fuchsian dual cone-manifolds in either direction ($d_0\to d_0^{\mathrm{cl}}$ or $d_0^{\mathrm{cl}}\to d_0$) with coarse vertex heights in $[h_{\min,0},H_{\max}]$, the support function satisfies $\max u,\|\nabla_{S^2} u\|\le M_u^{\mathrm{cl}}:=\frac{4\cosh H_{\max}}{3\cos\Delta\cos(2\Delta)}$ uniformly, and the change in $F$ satisfies
\[
\Delta F_{\mathrm{clear}} \ge -C(h_{\min,0},H_{\max})\,\Delta\cdot 2^E A^*_{\mathrm{edge}}(m) - \eps_{\mathrm{ins}}.
\]
\end{enumerate}
\end{proposition}

\begin{proof}
Order the edges $E(\mathcal{T})=\{e_1,\dots,e_E\}$. For each $j=1,\dots,E$ in turn, let $e_j=[A_a,A_b]$ separate triangles $T^+$ (with opposite corner $A_c^+$) and $T^-$ (with opposite corner $A_c^-$), and list all cone points $p_1,\dots,p_r\in\Int(e_j)$ in order from $A_a$ to $A_b$. Clear $p_1,\dots,p_r$ sequentially from left to right; at step $\ell$, the open segment $(A_a,p_\ell)$ is already cone-free, $p_\ell$ has interior angle $\pi+\alpha^+$ on the $T^+$ side and $\pi+\alpha^-$ on the $T^-$ side ($\alpha^+,\alpha^-\ge 0$, $\alpha^++\alpha^-=A^*_{p_\ell}>0$), and $p_{\ell+1}\in(p_\ell,A_b]$ denotes the next cone point (with $p_{r+1}:=A_b$).

Consider the shortest path $[p_\ell,A_c^+]$ in the globally $\CAT(1)$ triangle $T^+$. As verified by the edge-length change bound $\le\frac{2}{3}\sin(2\Delta)\cdot 2^E A^*_{\mathrm{edge}}(m)<0.05\Delta$ below, all edge lengths remain at most $\Delta<\frac{1}{8}$ throughout the clearing. By $\CAT(1)$ comparison against the model $S^2$ triangle $T^+_0$ and strict convexity of spherical balls of radius less than $\pi/2$, we have $d(p_\ell,A_c^+)<\max(l(A_a A_c^+),l(A_b A_c^+))\le\Delta$, and hence $r_3:=d(p_\ell,w_3)\le d(p_\ell,A_c^+)<\Delta$ (and symmetrically $r_4<\Delta$). Thus the comparison triangle $\bar\triangle=\bar\triangle(\bar A_a,\bar p_\ell,\bar A_c^+)\subset S^2$ has all sides at most $\Delta$ and area $\Area_{S^2}(\bar\triangle)<\frac{1}{2}\Delta^2<2\Delta^2<0.04$. Since all corner angles satisfy $\lambda_{\min}\ge 19^\circ>0.33\text{ rad}$, and corner angles are non-decreasing during clearing, $\CAT(1)$ comparison on $\triangle(A_a,p_\ell,A_c^+)$ inside $T^+$ gives
\begin{align*}
\phi_{13} := \angle_{T^+}(A_c^+,p_\ell,A_a) &\le \bar\angle(A_c^+,p_\ell,A_a) \\
&= \pi + \Area_{S^2}(\bar\triangle) - \bar\angle(A_a) - \bar\angle(A_c^+) < \pi + 2\Delta^2 - \lambda_{\min} < \pi - 0.2,
\end{align*}
and symmetrically $\phi_{32}:=\angle_{T^+}(A_c^+,p_\ell,p_{\ell+1})<\pi-0.2$. Since $\phi_{13}+\phi_{32}=\pi+\alpha^+\ge\pi$, this forces $\phi_{13},\phi_{32}\in(0.2,\pi-0.2)$, and similarly $\phi_{24},\phi_{41}\in(0.2,\pi-0.2)$ on $T^-$. Consequently $[p_\ell,A_c^\pm]$ leaves $e_j$ transversely into $\Int(T^\pm)$ and never meets $e_j$ again. Let $w_3$ be the first cone point along $[p_\ell,A_c^+]\subset T^+$ (possibly $A_c^+$) and $w_4$ the first cone point along $[p_\ell,A_c^-]\subset T^-$ (possibly $A_c^-$). Because every already-cleared edge $e_{j'}$ ($j'<j$) has no interior cone points, $w_3$ and $w_4$ lie in $\Int(T^\pm)\cup\{A_c^\pm\}\cup\bigcup_{j'>j}\Int(e_{j'})$.

In Phase~1 (skipped if $\alpha^+=0$ or $\alpha^-=0$), we apply a symmetric $4$-spoke truncated boomerang for $t\in[0,t_*]$. Let $r_1,r_2,r_3,r_4<\Delta$ be the lengths of $[p_\ell,A_a]$, $[p_\ell,p_{\ell+1}]$, $[p_\ell,w_3]$, $[p_\ell,w_4]$; as in Theorem~\ref{thm:boomerang}, we have $r_k+t<1.1\Delta<2\Delta$ throughout the step. Because all four sector angles $\phi_{13},\phi_{32},\phi_{24},\phi_{41}$ lie in $(0.2,\pi-0.2)\subset(0,\pi)$, inflating four spherical boomerangs simultaneously along $r_1,r_3,r_2,r_4$ at common rate $+1$ satisfies the $4$-spoke identity
\[
\sin(r_1+t)\dot\Theta_{A_a} + \sin(r_2+t)\dot\Theta_{p_{\ell+1}} = \sin(r_3+t)\dot\Theta_{w_3} + \sin(r_4+t)\dot\Theta_{w_4} = \sum_{k=1}^4\tan\!\left(\frac{\phi_k'(t)}{2}\right),
\]
so the total cost in Phase~1 equals $2(\sin(r_3+t)\dot\Theta_{w_3}+\sin(r_4+t)\dot\Theta_{w_4})$, controlled solely by the two off-edge spokes $w_3,w_4$. Stop at the first time $t_*$ where one side of $e_j$ reaches angle $\pi$, say with $\phi_{13}'(t_*)+\phi_{32}'(t_*)=\pi$ on $T^+$ and $\phi_{24}'(t_*)+\phi_{41}'(t_*)=\pi+\beta\ge\pi$ on $T^-$. If $\beta=0$, $p_\ell'(t_*)$ is already flat and deleted via Lemma~\ref{lem:flat-del}.

In Phase~2, we apply a boomerang deformation inside $T^-$ alone, parameterized by $s=\sigma^2\in[0,\tau_-]$. Now $p_\ell'(t_*)$ has angle $\pi$ on $T^+$ and $\pi+\beta>\pi$ on $T^-$, with smooth geodesic boundary $[A_a,p_{\ell+1}]$ of length $R_1+R_2:=(r_1+t_*)+(r_2+t_*)$. This is the limiting $\phi_{\mathrm{out}}(0)=\pi$ case of the $3$-spoke boomerang of Section~\ref{sec:surgery-clear-lem}. For $s>0$, form the spherical triangle $\triangle_{\mathrm{out}}(s)\subset S^2$ on the fixed straight base $[A_a,p_{\ell+1}]$ of length $R_1+R_2$ with sides $R_1+s$ and $R_2+s$ meeting at apex $p_\ell''(s)$ at angle $\phi_{\mathrm{out}}'(s)<\pi$. Glue $\triangle_{\mathrm{out}}(s)$ along its straight base onto the straight $T^+$ boundary while gluing two standard spherical boomerangs along $[p_\ell',A_a],[p_\ell',w_4],[p_\ell',p_{\ell+1}]$ inside $T^-$ around $p_\ell''(s)$. All three copies of the old point $p_\ell'(t_*)$ immediately become smooth ($2\pi$): angle $\pi+\pi=2\pi$ along the straight $T^+$ side, and $\phi_{41}'+(2\pi-\phi_{41}')=2\pi$, $\phi_{24}'+(2\pi-\phi_{24}')=2\pi$ inside $T^-$.

At $s=0$, $\theta_{p_\ell''}(0)=\pi+(\pi+\beta)=2\pi+\beta>2\pi$, so $d_s\in D_{sc}(V)$ for all $s\in[0,\tau_-)$ including $s=0$. For every $s>0$, the old point $p_\ell'(t_*)$ has angle $2\pi$ without splitting, and the coarse edge $[A_a,p_{\ell+1}]$ remains a geodesic segment with unchanged position and length, while $p_\ell''(s)\in\Int(T^-)$ flattens strictly monotonically to $2\pi$ at $s=\tau_-$ and is deleted via Lemma~\ref{lem:flat-del} (with reverse insertion via Lemma~\ref{lem:eta-chip}). By the spherical half-angle law on $\triangle_{\mathrm{out}}(s)$,
\[
\cos^2\!\left(\frac{\phi_{\mathrm{out}}'(s)}{2}\right) = \frac{\sin s\sin(R_1+R_2+s)}{\sin(R_1+s)\sin(R_2+s)}.
\]
Reparameterizing by $s=\sigma^2$ ($\sigma\in[0,\sqrt{\tau_-}]$), the apex $p_\ell''(\sigma)$ detaches transversely into $T^-$ at finite nonzero speed
\[
\frac{ds/d\sigma}{\cos(\phi_{\mathrm{out}}'/2)} = \frac{2\sigma}{\cos(\phi_{\mathrm{out}}'/2)} \xrightarrow{\sigma\to 0^+} 2\sqrt{\frac{\sin R_1\sin R_2}{\sin(R_1+R_2)}} \in (0,\infty),
\]
with finite real-analytic angular rates
\[
\frac{d\alpha_{\mathrm{out}}}{d\sigma} \to 2\sqrt{\frac{\sin R_2}{\sin R_1\sin(R_1+R_2)}}, \qquad \frac{d\beta_{\mathrm{out}}}{d\sigma} \to 2\sqrt{\frac{\sin R_1}{\sin R_2\sin(R_1+R_2)}}
\]
as $\sigma\to 0^+$, so all edge lengths $\alpha_e(\sigma)$ are real-analytic down to $\sigma=0$. Moreover,
\[
\int_0^{\tau_-}\tan\!\left(\frac{\phi_{\mathrm{out}}'}{2}\right)\,ds = \int_0^{\tau_-}\sin(R_1+s)\dot\alpha_{\mathrm{out}}\,ds \le \sin(2\Delta)\Delta\alpha_{\mathrm{out}} < \infty,
\]
and the $3$-spoke dominance~\eqref{eq:two-leg-dom} gives $\sin(R_2+s)\dot\Theta_{p_{\ell+1}}<\sin(R_1+s)\dot\Theta_{A_a}+\sin(r_4+t_*+s)\dot\Theta_{w_4}$, bounding the entire cost in Phase~2 by $\Delta\Theta_{A_a}+\Delta\Theta_{w_4}$.

Let $A^*_{\mathrm{edge},j}$ be the total excess on $\Int(e_j)$ upon starting edge $e_j$, and for each $\ell=1,\dots,r$ let $X_\ell:=A^{*,\mathrm{init}}_{p_\ell}+\Delta\Theta_{p_\ell}^{(\ell-1)}$ (with $\Delta\Theta_{p_1}^{(0)}=0$) be the excess at $p_\ell$ when step~$\ell$ begins. Gauss--Bonnet on the boomerangs inserted during step~$\ell$ gives
\[
\Delta\Theta_{A_a}^{(\ell)} + \Delta\Theta_{w_3}^{(\ell)} + \Delta\Theta_{w_4}^{(\ell)} + \Delta\Theta_{p_{\ell+1}}^{(\ell)} = X_\ell + \Delta\Area^{(\ell)}.
\]
Summing over $\ell=1,\dots,r$ cancels $\sum_{\ell=1}^{r-1}\Delta\Theta_{p_{\ell+1}}^{(\ell)}$ identically, yielding
\[
\sum_{\ell=1}^r\Bigl(\Delta\Theta_{A_a}^{(\ell)}+\Delta\Theta_{w_3}^{(\ell)}+\Delta\Theta_{w_4}^{(\ell)}\Bigr) + \Delta\Theta_{A_b}^{(r)} = A^*_{\mathrm{edge},j} + \sum_{\ell=1}^r \Delta\Area^{(\ell)}.
\]
By the $4$-spoke identity of Phase~1 and the $3$-spoke dominance estimate of Phase~2, every step satisfies
\[
\Delta\Area^{(\ell)} \le 2\tan(\Delta)\sin(2\Delta)\Bigl(\Delta\Theta_{A_a}^{(\ell)}+\Delta\Theta_{w_3}^{(\ell)}+\Delta\Theta_{w_4}^{(\ell)}\Bigr),
\]
independently of $\dot\Theta_{p_{\ell+1}}$; since $2\tan(\Delta)\sin(2\Delta)<1/4$, we obtain
\[
\sum_{\ell=1}^r\Bigl(\Delta\Theta_{A_a}^{(\ell)}+\Delta\Theta_{w_3}^{(\ell)}+\Delta\Theta_{w_4}^{(\ell)}\Bigr) + \Delta\Theta_{A_b}^{(r)} \le \frac{4}{3} A^*_{\mathrm{edge},j}.
\]
Consequently, the total weighted cost along $e_j$ is at most $\frac{8}{3}\sin(2\Delta)A^*_{\mathrm{edge},j}$, the total edge-length change $\sum_{\ell=1}^r 2t_*^{(\ell)}$ is at most $\frac{2}{3}\sin(2\Delta)A^*_{\mathrm{edge},j}$, and after each step $\ell$ the remaining excess on $\Int(e_j)$ strictly decreases, because $\Delta\Theta_{p_{\ell+1}}^{(\ell)}<X_\ell$ by the same $\tan(\frac{x}{2})\tan(y)<1$ estimate as in Theorem~\ref{thm:boomerang}.

Letting $S_j$ be the total remaining excess on $\bigcup_{j'\ge j}\Int(e_{j'})$ upon starting edge $e_j$, we have $S_{j+1}\le S_j+\frac{1}{3}A^*_{\mathrm{edge},j}\le\frac{4}{3}S_j$, whence $\sum_{j=1}^E A^*_{\mathrm{edge},j}\le\sum_{j=0}^{E-1}(\frac{4}{3})^j A^*_{\mathrm{edge}}(m)<3(\frac{4}{3})^E A^*_{\mathrm{edge}}(m)<2^E A^*_{\mathrm{edge}}(m)$, since $E\ge 3(2g-2)+3\ge 9$ for every triangulation of $S_g$ ($g\ge 2$). In particular, all edge lengths remain at most $0.95\Delta+\frac{2}{3}\sin(2\Delta)\cdot 2^E A^*_{\mathrm{edge}}(m)<\Delta$ throughout clearing, and every coarse edge carries excess at most $2^E A^*_{\mathrm{edge}}(m)<\frac{\cos(2\Delta)}{4\Delta}$, so Lemma~\ref{lem:cone-edge-max} gives $\max u,\|\nabla_{S^2} u\|\le M_u^{\mathrm{cl}}=\frac{4\cosh H_{\max}}{3\cos\Delta\cos(2\Delta)}$ uniformly. Moreover, the total weighted cost across all $E$ edges is $O(\Delta\cdot 2^E A^*_{\mathrm{edge}}(m))$ and the total added area is $O(\Delta^2\cdot 2^E A^*_{\mathrm{edge}}(m))$. For $m$ sufficiently large, $d_0$ is uniformly close to $d$ and $2^E A^*_{\mathrm{edge}}(m)$ is arbitrarily small, so every intermediate metric stays uniformly close to $d$ with uniformly small local areas; hence the argument in the proof of Theorem~\ref{thm:boomerang}(3) shows that $\sysc>2\pi$ throughout. Lemmas~\ref{lem:cont} and~\ref{lem:perim} then yield the stated lower bound on $\Delta F_{\mathrm{clear}}$.
\end{proof}

\subsection{Coarse transport}\label{sec:surgery-coarse}
Applying Proposition~\ref{prop:edge-clear} and Theorem~\ref{thm:boomerang} deforms both metrics $\widetilde{d}^1_m,\widetilde{d}^2_m$ to coarse metrics $\overline{d}_1,\overline{d}_2\in D_{sc}(V(\mathcal{T}),\mathcal{T})$ whose triangles are model $S^2$ triangles determined solely by the coarse edge-length vectors $\vec l(\overline{d}_i)\in(0,\pi/4)^{E(\mathcal{T})}$, with no interior cone points. As $m\to\infty$, $\vec l(\overline{d}_1),\vec l(\overline{d}_2)\to\vec l(\overline{d})$, where $\overline{d}$ is the piecewise-spherical metric on $(V(\mathcal{T}),\mathcal{T})$ with edge lengths $l_e(d)$. Because $\overline{d}$ may lie on $\partial D_{sc}(V(\mathcal{T}),\mathcal{T})$, since a coarse vertex $A\in V(\mathcal{T})$ inside a flat region of $(S_g,d)$ can have $\theta_A(\overline{d})=2\pi$, we construct an explicit three-segment path inside $D_{sc}(V(\mathcal{T}),\mathcal{T})$ using the following self-contained proof of~\cite[Lemma~5.7]{Pro25}.

\begin{lemma}[cf.~{\cite[Lemma~5.7]{Pro25}}]\label{lem:scale-mono}
For any non-degenerate spherical triangle with side lengths $a,b,c\in(0,\pi/2)$ and opposite angles $A,B,C$, scaling $(a(\lambda),b(\lambda),c(\lambda))=(e^\lambda a,e^\lambda b,e^\lambda c)$ strictly increases all three angles: $\left.\frac{dA}{d\lambda}\right|_{\lambda=0}>0$, $\left.\frac{dB}{d\lambda}\right|_{\lambda=0}>0$, and $\left.\frac{dC}{d\lambda}\right|_{\lambda=0}>0$.
\end{lemma}

\begin{proof}
Differentiating $\cos a=\cos b\cos c+\sin b\sin c\cos A$ at $(\dot a,\dot b,\dot c)=(a,b,c)$ and substituting $\cos b\sin c-\sin b\cos c\cos A=\sin a\cos B$ and $\sin b\cos c-\cos b\sin c\cos A=\sin a\cos C$ gives
\[
\sin b\sin c\sin A\,\dot A = \sin a\bigl(a-b\cos C-c\cos B\bigr).
\]
Drop the spherical altitude $h\in(0,\pi/2)$ from $A$ to the great circle $BC$ at foot $H$, dividing $BC$ into signed arcs $x_B,x_C\in(-\pi/2,\pi/2)$ with $x_B+x_C=a>0$. By Napier's rules on the right spherical triangles $\triangle AHC$ and $\triangle AHB$, $\cos b=\cos h\cos x_C$, $\cos C=\frac{\tan x_C}{\tan b}$, $\cos c=\cos h\cos x_B$, and $\cos B=\frac{\tan x_B}{\tan c}$. Hence
\[
a - b\cos C - c\cos B = \Phi_h(x_C) + \Phi_h(x_B), \qquad \text{where } \Phi_h(x) := x - \frac{r(x)}{\tan r(x)}\tan x
\]
and $r(x):=\arccos(\cos h\cos x)\in[h,\pi/2)$. Note that $\Phi_h$ is odd with $\Phi_h(0)=0$. For $x\in(0,\pi/2)$, differentiating $\cos r=\cos h\cos x$ gives $r'(x)=\frac{\tan x}{\tan r}$, and differentiating $\Phi_h(x)$ using $\sec^2 x=1+\tan^2 x$ yields
\[
\Phi_h'(x) = \left(1-\frac{r}{\tan r}\right) + \tan^2 x\left(-\frac{r}{\tan r}+\frac{r-\sin r\cos r}{\sin^2 r\tan r}\right) = \left(1-\frac{r}{\tan r}\right)\left(1-\frac{\tan^2 x}{\tan^2 r}\right) > 0,
\]
because $r>x$ implies $\tan r>\tan x$, and $\tan r>r$ on $(0,\pi/2)$. Thus $\Phi_h$ is strictly increasing and odd on $(-\pi/2,\pi/2)$. Since $x_B+x_C=a>0$, either $x_B,x_C\ge 0$ (not both $0$) or one is negative and strictly smaller in magnitude than the other; in the latter case, assuming $x_C>|x_B|>0$, we have $\Phi_h(x_C)+\Phi_h(x_B)=\Phi_h(x_C)-\Phi_h(|x_B|)>0$. Hence $\dot A>0$, and symmetrically $\dot B,\dot C>0$.
\end{proof}

\begin{proposition}\label{prop:coarse}
Let $\mathcal{T}$ be a fixed coarse triangulation from Proposition~\ref{prop:triang}, with $\Delta<\frac{1}{4}$ small enough that $\sysc(\overline{d})>2\pi$ by Theorem~\ref{thm:boomerang}(3), and fix $0<h_{\min,0}<H_{\max}$. Then there exist $\sigma_0>0$ and constants $C_1,C_2>0$ depending only on $(\overline{d},\mathcal{T},h_{\min,0},H_{\max})$ such that for any two metrics $\overline{d}_1,\overline{d}_2\in D_{sc}(V(\mathcal{T}),\mathcal{T})$ with $\sigma:=\|\vec l(\overline{d}_1)-\vec l(\overline{d}_2)\|_\infty$ and $\|\vec l(\overline{d}_i)-\vec l(\overline{d})\|_\infty<\sigma_0$, and any $\overline{h}_2\in\mathcal{H}(\overline{d}_2,V(\mathcal{T}))\cap[h_{\min,0},H_{\max}]^{V(\mathcal{T})}$, there exists $\overline{h}_{12}\in\mathcal{H}(\overline{d}_1,V(\mathcal{T}))$ satisfying:
\begin{enumerate}[label=(\arabic*)]
\item $h_{\min,0}\le\overline{h}_{12,v}\le\overline{h}_{2,v}\le H_{\max}$ for all $v\in V(\mathcal{T})$;
\item $F(\overline{d}_1,\overline{h}_{12})\ge F(\overline{d}_2,\overline{h}_2)-C_1 C_2\,\sigma$.
\end{enumerate}
\end{proposition}

\begin{proof}
Because Proposition~\ref{prop:triang} constructs $\mathcal{T}$ with all edge lengths at most $2.04r<0.51\Delta<\Delta$, we may choose $\sigma_1>0$ small enough that on the compact $\ell_\infty$-ball $U_0:=\overline{B_{\ell_\infty}(\overline{d},\sigma_1)}\subset(0,\pi/4)^{E(\mathcal{T})}$, every metric $\tilde d\in U_0$ realizes $\mathcal{T}$ with non-degenerate model $S^2$ triangles of all edge lengths less than $\Delta$. Every such $\tilde d$ has $V(\mathcal{T})$ as a $\Delta$-net and satisfies $\sysc(\tilde d)>2\pi$, since $\vec l$-convergence on a fixed triangulation implies Lipschitz convergence~\cite[Corollary~2.8]{Pro25}. For $\lambda\ge 0$, write $\lambda*_{\mathcal{T}}\tilde d$ for the metric in $(0,\pi/4)^{E(\mathcal{T})}$ with scaled edge lengths $e^\lambda l_e(\tilde d)$. By Lemma~\ref{lem:scale-mono} and compactness of $U_0$, there exist $c_*>0$ and $L_*<\infty$ such that for every $\tilde d\in U_0$ and every $A\in V(\mathcal{T})$,
\[
\left.\frac{d}{d\lambda}\right|_{\lambda=0}\theta_A(\lambda*_{\mathcal{T}}\tilde d) \ge c_* > 0, \qquad \|\nabla_{\vec l}\,\theta_A(\tilde d)\|_1 \le L_*.
\]
Choose $\sigma_0\in(0,\sigma_1/4)$ small enough that for $\Lambda:=\frac{2L_*}{c_*}\sigma$ ($\sigma<2\sigma_0$), both scaled metrics $\overline{d}_i^+:=\Lambda*_{\mathcal{T}}\overline{d}_i$ ($i=1,2$) lie in $U_0$ with $(e^\Lambda-1)\le 2\Lambda$ and $\theta_A(\overline{d}_i^+)\ge\theta_A(\overline{d}_i)+\frac{3}{2}L_*\sigma>2\pi+\frac{3}{2}L_*\sigma$, while $\|\vec l(\overline{d}_1^+)-\vec l(\overline{d}_2^+)\|_\infty=e^\Lambda\sigma\le\frac{5}{4}\sigma$.

Define a three-segment piecewise-$C^\infty$ path $\gamma\colon[0,3]\to U_0$ as follows. On the first segment ($s\in[0,1]$), set $d_s:=(s\Lambda)*_{\mathcal{T}}\overline{d}_2$, connecting $\overline{d}_2$ to $\overline{d}_2^+$. On the second segment ($s\in[1,2]$), interpolate linearly by $\vec l(d_s):=(2-s)\vec l(\overline{d}_2^+)+(s-1)\vec l(\overline{d}_1^+)$ from $\overline{d}_2^+$ to $\overline{d}_1^+$. On the third segment ($s\in[2,3]$), set $d_s:=((3-s)\Lambda)*_{\mathcal{T}}\overline{d}_1$, connecting $\overline{d}_1^+$ to $\overline{d}_1$. On the first and third segments, $\theta_A(d_s)\ge\theta_A(\overline{d}_i)>2\pi$ by Lemma~\ref{lem:scale-mono}. On the second segment, since $|\nabla_{\vec l}\,\theta_A\cdot v|\le\|\nabla_{\vec l}\,\theta_A\|_1\|v\|_\infty\le L_*\|v\|_\infty$, integrating along the segment gives, for every $A\in V(\mathcal{T})$,
\[
\theta_A(d_s) \ge \theta_A(\overline{d}_2^+) - L_*\|\vec l(d_s)-\vec l(\overline{d}_2^+)\|_\infty > 2\pi + \frac{3}{2}L_*\sigma - \frac{5}{4}L_*\sigma = 2\pi + \frac{1}{4}L_*\sigma > 2\pi.
\]
Thus $\gamma([0,3])\subset U_0\cap D_{sc}(V(\mathcal{T}),\mathcal{T})$, and its total $\ell_\infty$-length is bounded by
\[
\int_0^3\|\dot{\vec l}(d_s)\|_\infty\,ds \le 2\cdot\frac{\pi}{4}(e^\Lambda-1) + e^\Lambda\sigma \le \left(2+\frac{2\pi L_*}{c_*}\right)\sigma =: C_1\sigma.
\]

Now consider the compact subset $U_0^+:=\{\tilde d\in U_0:\theta_A(\tilde d)\ge 2\pi\ \forall A\in V(\mathcal{T})\}=U_0\cap D_c(V(\mathcal{T}),\mathcal{T})$, which contains both $\overline{d}$ and the entire three-segment path $\gamma([0,3])$, and set $\mathcal{K}:=\{(\tilde d,h):\tilde d\in U_0^+,\ h\in\mathcal{H}(\tilde d,V(\mathcal{T}))\cap[h_{\min,0},H_{\max}]^{V(\mathcal{T})}\}$. By Lemma~\ref{lem:net-grad}(2)--(3), every $(\tilde d,h)\in\mathcal{K}$ satisfies $\max u,\|\nabla_{S^2}u\|\le M_u:=\frac{\cosh H_{\max}}{\cos\Delta}$, and every edge $e$ of every compatible triangulation $\mathcal{T}_h$ has length at most $2\arccos(\cosh h_{\min,0}/M_u)<\pi$. Each such edge therefore develops across one of finitely many chains of coarse triangles of $\mathcal{T}$, so only finitely many combinatorial triangulations $\mathcal{T}_h$ appear over $\mathcal{K}$. On each compatible triangulation, the edge lengths $\alpha_e(\tilde d)$ are smooth functions of $\vec l(\tilde d)$ with uniformly bounded gradients $\|\nabla_{\vec l}\alpha_e\|_1\le C_2'$ on compact $U_0^+$, and $\sum_e\ell_e\le\frac{1}{2}\sum_v\Perim(F_v)$ is uniformly bounded by Lemma~\ref{lem:perim}(3). Therefore there exists a finite constant $C_2=C_2(\overline{d},\mathcal{T},h_{\min,0},H_{\max})$ such that $\sum_{e\in E(\mathcal{T}_h)}\ell_e|\dot\alpha_e(d_s)|\le C_2\|\dot{\vec l}(d_s)\|_\infty$ everywhere on $\mathcal{K}$. Applying Lemma~\ref{lem:cont} along $\gamma$ produces $\overline{h}_{12}\in\mathcal{H}(\overline{d}_1,V(\mathcal{T}))$ with $h_{\min,0}\le\overline{h}_{12,v}\le\overline{h}_{2,v}\le H_{\max}$ and $F(\overline{d}_1,\overline{h}_{12})\ge F(\overline{d}_2,\overline{h}_2)-C_1 C_2\,\sigma$.
\end{proof}
\section{Proof of Theorem~1}\label{sec:assembly}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $M_1=(K_1\cap\overline{H^+_{P_0}})/\Gamma_1$ and $M_2=(K_2\cap\overline{H^+_{P_0}})/\Gamma_2$ be two marked compact Fuchsian hyperbolic $3$-manifolds with convex boundary realizing the same $\CAT(1)$ dual metric $(S_g,d)$ ($g\ge 2$, $\sysc(d)>2\pi$) via marking-preserving isometries $\psi_i\colon(\Sigma^+(K_i)/\Gamma_i,d_{K_i})\to(S_g,d)$. Without loss of generality both $\Gamma_1$ and $\Gamma_2$ preserve $P_0=\{x_3=0\}$ and $H^+_{P_0}$, with common slab constants $0<\eps_0\le H_0<\infty$ so that $h_1,h_2\colon S_g\to[\eps_0,H_0]$.

Suppose for contradiction that $M_1$ and $M_2$ are not isometric via a marking-preserving isometry. By Propositions~\ref{prop:height-det} and~\ref{prop:flat-uniq}, $h_1$ and $h_2$ cannot agree on all of $\supp(\mu_d)$. Swapping $K_1$ and $K_2$ if necessary, fix a non-flat point $x_0\in\supp(\mu_d)$ with
\[
h_2(x_0) < h_1(x_0), \qquad D_0 := u_1(x_0)-u_2(x_0) = \cosh h_1(x_0)-\cosh h_2(x_0) > 0.
\]

\emph{Step 1.} Fix global constants depending only on $K_1,K_2,d$. Set
\begin{gather*}
h_{\min,0} := \frac{\eps_0}{2} > 0, \qquad H_{\max} := H_0+1, \qquad r_1 := \frac{1}{2}\!\left(\arccos\!\left(\frac{1}{\cosh H_{\max}}\right)+\frac{\pi}{2}\right)\in\left(0,\frac{\pi}{2}\right), \\
M_u := \frac{\cosh H_{\max}}{\cos r_1}, \qquad M_0 := 2M_u, \qquad A^*_{\max} := 2\Area(S_g,d)+4\pi(g-1).
\end{gather*}
For every $\Delta\in(0,\frac{1}{8})$, the bound of Lemma~\ref{lem:cone-edge-max} satisfies $M_u^{\mathrm{cl}}=\frac{4\cosh H_{\max}}{3\cos\Delta\cos(2\Delta)}<1.5\cosh H_{\max}<M_0$, and $M_u=\frac{1}{2}M_0<M_0$. Define the stability constants of Theorem~\ref{thm:stab}:
\[
\cosh R := \frac{\sqrt{2M_u^2-1}}{\sinh h_{\min,0}}, \qquad C_1 := \frac{2\cosh^{-3}(R)}{\sinh^2 H_{\max}} > 0, \qquad \tilde C_2 := \max\!\left(\frac{1}{\sinh^2 h_{\min,0}},\ \frac{2C_1 A^*_{\max}}{\pi}\right).
\]

\emph{Step 2.} Choose $r_U\in(0,\frac{1}{4}\sysess(d))$ small enough that $2M_0 r_U<\frac{D_0}{4}$. Because $x_0\in\supp(\mu_d)$ and $U:=B_d(x_0,r_U)$ is open,
\[
2\nu := \mu_d(U) > 0.
\]
Define
\[
\tau_0 := \ln\frac{u_2(x_0)+\frac{5}{8}D_0}{u_2(x_0)+\frac{3}{8}D_0} > 0, \qquad \eps := \frac{1}{5}\cdot\frac{C_1}{\tilde C_2}\,\nu\left(\tau_0 - \frac{1-e^{-\tilde C_2\tau_0}}{\tilde C_2}\right) > 0.
\]
Every constant in Steps~1--2 depends solely on $(K_1,K_2,d,x_0)$, independently of $\Delta,\mathcal{T},m$.

\emph{Step 3.} Choose a coarse mesh $\Delta\in\bigl(0,\min(\frac{1}{8},\frac{1}{4}\sysess(d),\Delta_0(d))\bigr)$ small enough that, by Theorem~\ref{thm:boomerang}(3), every intermediate metric along the surgery of Theorem~\ref{thm:boomerang} satisfies $\sysc(d_t)>2\pi$ for all metrics sufficiently close to $d$ with weak area convergence, and that the uniform bound on the decrease in $F$ from Theorem~\ref{thm:boomerang}(4) satisfies
\[
\frac{8(2+2\Delta+3\pi)\,M_0}{3\sinh h_{\min,0}}\,\sin(2\Delta)\,A^*_{\max} < \frac{\eps}{4}.
\]

\emph{Step 4.} Apply Proposition~\ref{prop:triang} to $(S_g,d)$ with $x_0\in S_g$, mesh $0.9\Delta$, and $\delta:=10^{-3}$ ($\approx 0.057^\circ$) to fix a strictly short geodesic triangulation $\mathcal{T}$ of $(S_g,d)$ such that $x_0\in V(\mathcal{T})$, every edge $e\in E(\mathcal{T})$ has $l_e(d)\le 0.9\Delta$ and $\mu_d(\Int(e))=0$, and every triangle $T\in\mathcal{T}$ has $\diam(T,d)\le 1.8\Delta$, all corner angles in $[19.5^\circ,134.5^\circ]$, and $A^*(T,d)<10^{-3}$. This fixes $E:=|E(\mathcal{T})|$, $V(\mathcal{T})$, the piecewise-spherical coarse limit metric $\overline{d}$, and the constants $(\sigma_0,C_1^{\mathrm{co}},C_2^{\mathrm{co}})$ of Proposition~\ref{prop:coarse}.

\emph{Step 5.} Apply Proposition~\ref{prop:shaving} to $K_1$ and $K_2$ with the fixed finite vertex set $V(\mathcal{T})$, and pull both polyhedral dual metrics back to the same marked surface $S_g$ via the foot-matching homeomorphisms $\Phi^i_m=q_{\widetilde{K}^i_m}^{-1}\circ q_{K_i}$ ($i=1,2$). Setting $\widetilde{d}^i_m:=(\Phi^i_m)^* d_{\widetilde{K}^i_m}$ and $u^i_m:=\cosh(h_{\widetilde{K}^i_m}\circ\Phi^i_m)$, we have $\widetilde{d}^i_m\to d$ uniformly, $\mu_{\widetilde{d}^i_m}\rightharpoonup\mu_d$ weakly, and $u^i_m\to u_i$ uniformly on $S_g$, while every $A\in V(\mathcal{T})$ is stationary and strictly conical in both $\widetilde{d}^1_m$ and $\widetilde{d}^2_m$. Let $P^i:=P(\widetilde{d}^i_m,V(\widetilde{d}^i_m),h^i_m)$ ($i=1,2$) be the corresponding genuine convex Fuchsian polyhedra.

Take $m$ sufficiently large so that $h_{\min,0}\le h^i_m(v)\le H_{\max}$ for all $v\in V(\widetilde{d}^i_m)$, $A^*(S_g,\widetilde{d}^i_m)<A^*_{\max}$ (as $A^*(S_g,\widetilde{d}^i_m)\to\Area(S_g,d)+4\pi(g-1)<A^*_{\max}$), and $V(\widetilde{d}^i_m)$ is an $r_1$-net in $(S_g,\widetilde{d}^i_m)$ by Lemma~\ref{lem:net-grad}(1). Enlarging $m$ if needed, we also ensure that $|u^i_m(x)-u_i(x)|<\frac{D_0}{16}$ for all $x\in S_g$ ($i=1,2$), that $\widetilde{d}^1_m(x_0,w)<2r_U$ for every $w\in U=B_d(x_0,r_U)$, and---by the Portmanteau theorem on the open ball $U$ for $\mu_{\widetilde{d}^1_m}\rightharpoonup\mu_d$---that $W:=V(\widetilde{d}^1_m)\cap U$ satisfies
\[
A^*_W := \sum_{w\in W} A^*_w(\widetilde{d}^1_m) = \mu_{\widetilde{d}^1_m}(U) > \nu > 0.
\]

By Corollary~\ref{cor:edge-excess}, for large $m$ both $\widetilde{d}^1_m$ and $\widetilde{d}^2_m$ realize $\mathcal{T}$ with all edge lengths at most $0.95\Delta$, all triangle diameters at most $1.9\Delta$, $A^*_{\mathrm{edge},i}(m)\to 0$, and $\limsup_m A^*(T,\widetilde{d}^i_m)\le A^*(T,d)<10^{-3}$ on every $T\in\mathcal{T}$. At every corner $A$ of every $T\in\mathcal{T}$, the model $S^2$ triangle $T_0$ has angle $\lambda_A^0(d)\ge\angle_d(T,A)\ge 19.5^\circ$ and area $\Area(T_0)<\frac{1}{2}(0.9\Delta)^2<0.0064$ (less than $0.37^\circ$ when converted to angular excess) since $\Delta<1/8$. Both Corollary~\ref{cor:edge-excess}, which gives $\liminf_m\angle_{\widetilde{d}^i_m}(T,A)\ge\angle_d(T,A)\ge 19.5^\circ$, and the triangle Gauss--Bonnet lower bound
\[
\lambda_A(\widetilde{d}^i_m) \ge \lambda_A^0(\widetilde{d}^i_m) - \Area\bigl(T_0(\widetilde{d}^i_m)\bigr) - A^*(T,\widetilde{d}^i_m) - A^*_{\mathrm{edge},i}(m),
\]
whose $\liminf$ is at least $19.5^\circ-0.37^\circ-0.06^\circ=19.07^\circ>19^\circ$, imply that all corner angles of $\mathcal{T}$ in $\widetilde{d}^1_m$ and $\widetilde{d}^2_m$ are at least $19^\circ$. We also take $m$ large enough that $A^*(T,\widetilde{d}^i_m)+2^E A^*_{\mathrm{edge},i}(m)<\frac{1}{4}$ on every $T\in\mathcal{T}$, $2^E A^*_{\mathrm{edge},i}(m)<\min(\frac{1}{16},\frac{\cos(2\Delta)}{4\Delta})$, and $\frac{2}{3}\sin(2\Delta)\cdot 2^E A^*_{\mathrm{edge},i}(m)<0.05\Delta$. Applying the clearing deformation of Proposition~\ref{prop:edge-clear} yields cleared metrics $(\widetilde{d}^i_m)^{\mathrm{cl}}$ with $l_e((\widetilde{d}^i_m)^{\mathrm{cl}})\le\Delta<\frac{3}{8}\sysess((\widetilde{d}^i_m)^{\mathrm{cl}})$ and $\diam(T,(\widetilde{d}^i_m)^{\mathrm{cl}})\le 2\Delta$. Because that deformation adds area $O(\Delta^2\cdot 2^E A^*_{\mathrm{edge},i}(m))\to 0$, we have $A^*(S_g,(\widetilde{d}^i_m)^{\mathrm{cl}})\le A^*_{\max}$, so the bound of Step~3 applies to $(\widetilde{d}^i_m)^{\mathrm{cl}}$; moreover, it decreases $F$ by less than $\frac{\eps}{4}$ in both directions. Every $A\in V(\mathcal{T})$ starts with $\theta_A(\widetilde{d}^i_m)>2\pi$ by Proposition~\ref{prop:shaving}(2), and cone angles at $V(\mathcal{T})$ are non-decreasing during the deformations of Proposition~\ref{prop:edge-clear} and Theorem~\ref{thm:boomerang}; thus the resulting coarse metrics $\overline{d}_1,\overline{d}_2$ lie in $D_{sc}(V(\mathcal{T}),\mathcal{T})$. Since $l_e(\overline{d}_i)=l_e((\widetilde{d}^i_m)^{\mathrm{cl}})\to l_e(d)=l_e(\overline{d})$, taking $m$ large ensures $\|\vec l(\overline{d}_i)-\vec l(\overline{d})\|_\infty<\sigma_0$ and $C_1^{\mathrm{co}}C_2^{\mathrm{co}}\|\vec l(\overline{d}_1)-\vec l(\overline{d}_2)\|_\infty<\frac{\eps}{2}$ (Proposition~\ref{prop:coarse}), and ensures that all intermediate metrics along the deformation in Step~6 satisfy $\sysc>2\pi$.

\emph{Step 6.} Starting from the polyhedron $P^2=P(\widetilde{d}^2_m,V(\widetilde{d}^2_m),h^2_m)$, we construct a cone-manifold $P^{12}=P(\widetilde{d}^1_m,V(\widetilde{d}^1_m),h^{12})$ along the path $\widetilde{d}^2_m\to(\widetilde{d}^2_m)^{\mathrm{cl}}\to\overline{d}_2\to\overline{d}_1\to(\widetilde{d}^1_m)^{\mathrm{cl}}\to\widetilde{d}^1_m$.

Passing from $\widetilde{d}^2_m$ through $(\widetilde{d}^2_m)^{\mathrm{cl}}$ to $\overline{d}_2$, we apply the deformations of Proposition~\ref{prop:edge-clear} and Theorem~\ref{thm:boomerang}, each decreasing $F$ by less than $\frac{\eps}{4}$. By Lemmas~\ref{lem:flat-del}, \ref{lem:obs-rem}, and~\ref{lem:cont}, every coarse vertex $v\in V(\mathcal{T})$ satisfies $h_{\min,0}\le\overline{h}^2_v\le h^2_{m,v}\le H_{\max}$.

From $\overline{d}_2$ to $\overline{d}_1$, the path of Proposition~\ref{prop:coarse} yields $\overline{h}^{12}\in\mathcal{H}(\overline{d}_1,V(\mathcal{T}))$ with $h_{\min,0}\le\overline{h}^{12}_v\le\overline{h}^2_v\le H_{\max}$ for all $v\in V(\mathcal{T})$ while decreasing $F$ by less than $\frac{\eps}{2}$.

Returning from $\overline{d}_1$ through $(\widetilde{d}^1_m)^{\mathrm{cl}}$ to $\widetilde{d}^1_m$, we traverse the deformations of Theorem~\ref{thm:boomerang} and Proposition~\ref{prop:edge-clear} in reverse; each decreases $F$ by less than $\frac{\eps}{4}$ apart from the flat-vertex perturbations of Lemma~\ref{lem:eta-chip}, whose parameters $\eta$ across all reverse insertions we choose so that their cumulative contribution satisfies $\eps_{\mathrm{ins}}^{\mathrm{tot}}<\frac{\eps}{4}$. Since each vertex insertion via Lemma~\ref{lem:eta-chip} adds only a non-coarse vertex $v'\notin V(\mathcal{T})$ without altering coarse heights, and each step via Lemmas~\ref{lem:obs-rem} and~\ref{lem:cont} only lowers heights while preserving $\min h\ge h_{\min,0}$, the resulting cone-manifold $P^{12}=P(\widetilde{d}^1_m,V(\widetilde{d}^1_m),h^{12})$ satisfies
\[
h_{\min,0} \le h^{12}_v \quad (\forall v\in V(\widetilde{d}^1_m)), \qquad h^{12}_v \le \overline{h}^{12}_v \le \overline{h}^2_v \le h^2_{m,v} \le H_{\max} \quad (\forall v\in V(\mathcal{T})),
\]
with total decrease in $F$ bounded by
\[
F(P^2) - F(P^{12}) < \frac{\eps}{4} + \frac{\eps}{4} + \frac{\eps}{2} + \frac{\eps}{4} + \frac{\eps}{4} + \frac{\eps}{4} = \frac{7}{4}\eps < 2\eps.
\]
By the symmetric transport starting from $P^1$ along $\widetilde{d}^1_m\to\overline{d}_1\to\overline{d}_2\to\widetilde{d}^2_m$, we obtain $P^{21}=P(\widetilde{d}^2_m,V(\widetilde{d}^2_m),h^{21})$ satisfying
\[
F(P^1) - F(P^{21}) < 2\eps.
\]

\emph{Step 7.} Since $x_0\in V(\mathcal{T})$, Step~6 gives $u^{12}(x_0)=\cosh h^{12}_{x_0}\le u^2_m(x_0)<u_2(x_0)+\frac{D_0}{16}$. Because $h^{12}_v\le H_{\max}$ on $V(\mathcal{T})$ and the excess on coarse edges is less than $2^E A^*_{\mathrm{edge},1}(m)$, Lemma~\ref{lem:cone-edge-max} implies that the support function $u^{12}$ of $P^{12}$ satisfies $\|\nabla_{S^2}u^{12}\|\le M_u^{\mathrm{cl}}<M_0$ on $(S_g,\widetilde{d}^1_m)$. Meanwhile, $u^1_m$ satisfies $\|\nabla_{S^2}u^1_m\|\le M_u=\frac{1}{2}M_0$ by Lemma~\ref{lem:net-grad}(2). Therefore, for every vertex $w\in W=V(\widetilde{d}^1_m)\cap U$, since $\widetilde{d}^1_m(x_0,w)<2r_U$, we have
\begin{align*}
u^{12}(w) &\le u^{12}(x_0)+M_0\cdot(2r_U) < u_2(x_0)+\frac{D_0}{16}+\frac{D_0}{4} = u_2(x_0)+\frac{5}{16}D_0 < u_2(x_0)+\frac{3}{8}D_0, \\
u^1_m(w) &\ge u^1_m(x_0)-M_u\cdot(2r_U) > u_1(x_0)-\frac{D_0}{16}-\frac{D_0}{8} = u_2(x_0)+\frac{13}{16}D_0 > u_2(x_0)+\frac{5}{8}D_0.
\end{align*}
Hence for every $w\in W$,
\[
h_{\min,0} \le h^{12}_w < h^1_{m,w} \le H_{\max}, \qquad \ln\frac{\cosh h^1_{m,w}}{\cosh h^{12}_w} = \ln\frac{u^1_m(w)}{u^{12}(w)} > \ln\frac{u_2(x_0)+\frac{5}{8}D_0}{u_2(x_0)+\frac{3}{8}D_0} = \tau_0 > 0.
\]
Applying Theorem~\ref{thm:stab} to $P^1$ and $P^{12}$ on $(\widetilde{d}^1_m,V(\widetilde{d}^1_m))$ with $W$, where $A^*_W>\nu$, yields
\[
F(P^1) - F(P^{12}) \ge \frac{C_1}{\tilde C_2}\,A^*_W\left(\tau_0 - \frac{1-e^{-\tilde C_2\tau_0}}{\tilde C_2}\right) > 5\eps.
\]
On the other hand, since $P^2$ is the genuine convex Fuchsian polyhedron realizing $\widetilde{d}^2_m$, Theorem~\ref{thm:var} implies that $P^2$ is the global maximizer of $F(\widetilde{d}^2_m,\cdot)$ on $\mathcal{H}(\widetilde{d}^2_m)$, so $F(P^2)-F(P^{21})\ge 0$. Combining these inequalities in the mixed identity yields
\begin{align*}
4\eps &> \bigl(F(P^2)-F(P^{12})\bigr) + \bigl(F(P^1)-F(P^{21})\bigr) \\
&= \bigl(F(P^2)-F(P^{21})\bigr) + \bigl(F(P^1)-F(P^{12})\bigr) > 0 + 5\eps = 5\eps,
\end{align*}
a contradiction.

Therefore $h_1=h_2$ on $\supp(\mu_d)$, hence $h_1\equiv h_2$ on $S_g$ by Proposition~\ref{prop:flat-uniq}, and hence $M_1$ and $M_2$ are isometric via an orientation-preserving isometry respecting the markings by Proposition~\ref{prop:height-det}.
\end{proof}

\section*{Acknowledgements}
Generative AI tools were used to write code, run analyses and draft text; the author directed the work and takes full responsibility for its content.

\bibliographystyle{amsplain}
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}